\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Hilbert's (1900) Sixth Problem: Reversible 3D Hard Spheres Yield Small-Variation Planar Euler Shocks},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Planar Euler Shocks from 3D Hard Spheres]{Hilbert's (1900) Sixth Problem: Reversible 3D Hard Spheres Yield Small-Variation Planar Euler Shocks}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.4\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25736539}{December 29, 2026, 03:15 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GQHGZ.NHFRC}{mathpreprints.org/GQHGZ.NHFRC}
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
We derive compressible Euler flows with shocks from deterministic three-dimensional Newtonian hard spheres in the planar regime, separately even in $v_2$ and $v_3$, of small variation near a constant state. In a doubly-exponentially coupled Boltzmann--Grad and vanishing Knudsen number limit, random grand-canonical initial configurations produce entropy solutions of the one-dimensional full compressible Euler equations. These limiting flows capture shocks forming from smooth compressions, interacting shocks and contact discontinuities, localized Riemann problems, and periodic wrap-around shock collisions.

For perturbations supported in $[-R,R]$ of fixed small $L^\infty+\mathrm{TV}$ and weighted kinetic size $\delta_0$, the limit holds on periodic boxes $\mathbb{T}^3_L$ whenever $L\ge C_*(T+R+1)$, for fixed $T,L$ or for slowly growing $T,L$ inside the scaling window with $T^{3/4}\varepsilon^{1/4}+\ell\to 0$ ($\ell=0$ in the unmollified case) for fixed-time volume-normalized observables. On the fixed unit torus $\mathbb{T}^3$, it holds up to any finite horizon $T$ provided the initial equilibrium deviation, total variation, and kinetic norms for non-equilibrium data are at most $\delta_0/(C_*(1+T))$. We handle local Maxwellian traces $M_{\phi_\ell * U_0}$ (with $U_0$ spatially mollified at scale $\ell\in[\ell_0\varepsilon,1]$, $\ell\to 0$, or unmollified $M_{U_0}$ for fixed $U_0\in W^{1,\infty}$ with gradient-to-TV scale $r$ entering the scaling window) and nonnegative non-equilibrium data $F_0\ge 0$ spatially mollified at scale $\ell\in[\ell_0\varepsilon,1]$ ($\ell\to 0$) with $F_0-\mu$ small in $H_{3\varrho/2}$-BV and in the pointwise Gaussian norm $e^{q|v-\bar u e_1|^2}$ ($q\in(\frac{1}{4\bar\theta},\frac{1}{4\bar\theta}+\min(\frac{3\varrho}{2},\frac{1}{4\bar\theta}))$). In each case, we prove propagation of chaos across shocks and fixed-time convergence in probability of the untruncated empirical fluid fields against bounded measurable test functions.

Even though the microscopic dynamics are time-reversible, on fixed periodic spacetime domains $[0,T]\times\Omega_x$ ($\Omega_x=\mathbb{T}^1_L$ or $\mathbb{T}^1$) both the distributional entropy balance (tested against $C_c^1([0,T)\times\Omega_x)$) and a regularized collision dissipation recover the exact Euler shock entropy measure plus a time-zero relaxation atom, with no extra defect measure. Both observables are evaluated on a spike-immune (height-truncated or mesoscopically coarse-grained) transversely averaged one-particle density, using explicit regularization scales for the height-truncated density under a uniform Gaussian lower bound on the initial trace, and data-dependent diagonal scales (including a separate smoothing scale for the coarse-grained density) with subordinate sphere diameter for general nonnegative data or coarse-graining. Our proof bridges the long-time hard-sphere theorem of Deng, Hani, and Ma (2025) on $\mathbb{T}^3$ and the whole-line small-BV Boltzmann-to-Euler theory of Chen and Kim (2026) through a finite-time planar periodic Boltzmann theory with pointwise Gaussian bounds.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/GQHGZ.NHFRC}{mathpreprints.org/GQHGZ.NHFRC} and \href{https://github.com/david44hello/paper_hard_spheres_euler_shocks/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 03:17 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25736539}{doi:10.5281/zenodo.25736539} (latest \href{https://doi.org/10.5281/zenodo.25736537}{25736537}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_spheres_euler_shocks/tree/v1}{GitHub v1}
\item \textbf{2026-12-29, 09:45 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25747536}{doi:10.5281/zenodo.25747536} \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_spheres_euler_shocks/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\scriptsize \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\fontsize{6.8}{8.2}\selectfont}Lean source link (when available): \url{https://github.com/david44hello/paper_hard_spheres_euler_shocks/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}
\suppressfloats[t]
\begin{figure}[t]
\centering
\includegraphics[width=\textwidth,height=0.72\textheight,keepaspectratio]{fig1_phase_diagram.pdf}
\caption{Overview of the hard-sphere-to-Euler phase plane in time $t/t_{\mathrm{sh}}$ (relative to shock onset $t_{\mathrm{sh}}$) and initial spatial total variation $\mathrm{TV}_x(U_0)$. Panel~(a) shows the prior pre-shock smooth window of Deng, Hani, and Ma~\cite{DHM2025} and the open region beyond shock formation. Panel~(b) shows what this paper proves across all $t\in[0,T]$ (including $t\le t_{\mathrm{sh}}$ and $t_{\mathrm{sh}}=0$ jump data): planar small-BV Euler shocks on expanding boxes $\mathbb{T}^3_L$ (fixed $\delta_0$ independent of $T$, Theorems~\ref{thm:large-box} and~\ref{thm:micro-entropy}) and on the fixed unit torus $\mathbb{T}^3$ (schematic boundary, not to scale in $C_*$, for $\|U_0-\bar U\|_\infty+\mathrm{TV}_{\mathbb{T}^1}(U_0)\le\delta_0/(C_*(1+T))$, Theorem~\ref{thm:unit-torus}), alongside the remaining open multi-dimensional, large-BV, and uniform-in-$T$ fixed-torus frontiers.}
\label{fig:phase-diagram}
\end{figure}

At the 1900 International Congress of Mathematicians in Paris, David Hilbert posed his Sixth Problem: to derive the continuum equations of fluid motion rigorously from atomistic Newtonian mechanics through Boltzmann's kinetic theory~\cite{Boltzmann1872,Hilbert1902}. For compressible gases, smooth flows steepen into shock waves where classical derivatives blow up and irreversible macroscopic entropy is produced despite time-reversible microscopic collisions. Extending the derivation past shock formation has been singled out as a central open barrier by C\'edric Villani~\cite{Villani2002}, Fran\c{c}ois Golse~\cite{Golse2005}, Laure Saint-Raymond~\cite{SR2009}, Isabelle Gallagher~\cite{Gallagher2019}, and in the 2022 ICM plenary lecture of Bodineau, Gallagher, Saint-Raymond, and Simonella~\cite{BGSRS2023}. While Deng, Hani, and Ma~\cite{DHM2025} derived compressible Euler flows from three-dimensional hard spheres on intervals of smooth evolution before the first shock, carrying that particle-to-fluid derivation past shock formation remained open.

In this paper, we cross that barrier for planar flows of small variation near a constant state. From deterministic three-dimensional hard spheres with random grand-canonical initial data, we derive entropy solutions of the one-dimensional full compressible Euler equations. Along the way, we establish propagation of chaos and fixed-time convergence in probability of the empirical mass, momentum, and energy across shocks (Theorems~\ref{thm:large-box} and~\ref{thm:unit-torus}). On fixed compact spacetime domains, we also recover both the exact Euler shock entropy measure and the initial kinetic relaxation atom from the regularized one-particle density (Theorem~\ref{thm:micro-entropy}).

Our theorems do not settle all of Hilbert's sixth problem, so we state their exact scope up front. They resolve the passage past shock formation for transversely even planar flows, meaning one-dimensional in space and three-dimensional in velocity, with small total variation near a global Maxwellian. The proof builds directly on the long-time hard-sphere theorem of Deng, Hani, and Ma~\cite{DHM2025} on $\mathbb{T}^3$ and the whole-line small-BV Boltzmann-to-Euler theory of Chen and Kim~\cite{CK2026}. Five broader questions remain open and are discussed in Section~\ref{sec:discussion}: genuinely multidimensional shocks, large-variation data, uniform-in-time fixed-torus variation without $1/(1+T)$ shrinkage, general finite-range pair potentials, and unregularized empirical binary-collision dissipation.

\subsection{Background and the Structural Obstacles}\label{subsec:intro-bg}

Deriving compressible Euler flows from hard spheres requires joining two singular limits. First, in the Boltzmann--Grad limit $\varepsilon_{\mathrm{HS}}\downarrow 0$, Lanford~\cite{Lanford1975} proved convergence to the Boltzmann equation on short kinetic times. Later work~\cite{BGSR2016,DHM2024,GSRT2014,PS2017} sharpened this theory, and Deng, Hani, and Ma~\cite{DHM2025} extended it to arbitrary kinetic times on the unit torus $\mathbb{T}^3 = (\mathbb{R}/\mathbb{Z})^3$ inside the scaling window
\begin{equation}\label{eq:dhm-window-intro}
\max(1,\alpha)\,\max(1,A)\,\max(1,\tilde t_{\mathrm{fin}}) \ll \bigl(\log|\log \varepsilon_{\mathrm{HS}}|\bigr)^{1/2}.
\end{equation}
Their theorem requires the Boltzmann solution to obey both the pointwise Gaussian bound $\|e^{2\beta_{\mathrm{DHM}}|v|^2} n(\tilde t)\|_{L^\infty_{\tilde x,v}}\le A$ and the initial gradient bound $\|e^{2\beta_{\mathrm{DHM}}|v|^2}\nabla_{\tilde x} n_0\|_{L^\infty_{\tilde x,v}}\le A$ (\cite[Theorem~1]{DHM2025}).

Second, in the hydrodynamic limit $\varepsilon\downarrow 0$, the abstract Cauchy--Kova\-lev\-skaya theorem~\cite{Nishida1978} and Hilbert expansions~\cite{Caflisch1980,GJJ2009,SR2009} justify the Euler limit while the fluid stays smooth, while Yu~\cite{Yu2005} treated prescribed piecewise-smooth shock profiles. Building on the small-BV hyperbolic theory of~\cite{BB2005,Glimm1965}, Chen and Kim~\cite{CK2026} proved the global whole-line hydrodynamic limit from the planar hard-sphere Boltzmann equation on $x\in\mathbb{R}$ to small-BV compressible Euler entropy solutions. Their limit captures shocks forming from smooth compressions and interacting waves. It also yields the exact Rankine--Hugoniot shock entropy production $\mathcal{P}$, separates the initial kinetic layer $H_0(x)\,dx\,\delta_0(dt)$, and proves the Lagrangian mass-path jump law. Figure~\ref{fig:phase-diagram} and Table~\ref{tab:comparison} place our results alongside these prior theorems.

\begin{table}[t]
\centering
\caption{Comparison of prior hard-sphere and Boltzmann-to-Euler derivations with the present paper.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Result & Model & Domain & Shocks / horizon & Shock entropy \\
\midrule
Lanford (1975)~\cite{Lanford1975} & 3D hard spheres & $\mathbb{R}^3$ & Short kinetic time $T_0$ & Boltzmann limit only \\
Yu (2005)~\cite{Yu2005} & Boltzmann eqn. & $\mathbb{R}$ & Prescribed shocks & Not from particles \\
Deng--Hani--Ma (2025)~\cite{DHM2025} & 3D hard spheres & $\mathbb{T}^3$ & Smooth Euler ($t < t_{\mathrm{sh}}$) & Zero production \\
Chen--Kim (2026)~\cite{CK2026} & Boltzmann eqn. & $\mathbb{R}$ ($\infty$ mass) & Global planar small-BV & Exact $\mathcal{P} + H_0\delta_0$ \\
\textbf{This paper} & \textbf{3D hard spheres} & \textbf{$\mathbb{T}^3_L$, $\mathbb{T}^3$} & \textbf{Small-BV (past $t_{\mathrm{sh}}$)} & \textbf{Exact $\mathcal{P}+H_0\delta_0$ (reg.\ $f_1$)} \\
\bottomrule
\end{tabular}
\end{table}

One cannot simply concatenate~\cite{DHM2025} and~\cite{CK2026}. Four concrete obstacles stand in the way. First, the domains and mass budgets do not match. Any small perturbation of a constant Maxwellian $\mu$ on $\mathbb{R}$ has infinite mass on $\mathbb{R}\times\mathbb{T}^2$, whereas~\cite{DHM2025} requires a finite-volume torus $\mathbb{T}^3$ with unit total mass $\int_{\mathbb{T}^3\times\mathbb{R}^3} n_0 = 1$. On the other hand, any nonconstant periodic state has infinite total variation on $\mathbb{R}$, so the whole-line theorem of~\cite{CK2026} does not apply directly on a torus.

Second, for general non-equilibrium data with $H_0>0$, \cite[Theorem~2.1]{CK2026} bounds the solution only in the velocity-$L^2$ space $L^\infty_{t,x} H_{3\varrho/2}$. Yet~\cite[Theorem~1]{DHM2025} needs a pointwise Gaussian bound in $L^\infty_{\tilde x,v}$. We therefore have to upgrade general non-equilibrium solutions into $L^\infty_{t,x,v}(w_{q,\bar u})$ whenever the initial trace satisfies a pointwise Gaussian bound.

Third, periodizing or gluing whole-line Boltzmann solutions introduces a nonlinear cross-image error. Even if that defect is exponentially small in $L^\infty_{x,v}(w_{q,\bar u})$ with $q<\frac{1}{2\bar\theta}$, the inverse weight $w_{q,\bar u}(v)^{-1}$ decays more slowly than $\mu(v)$ as $|v|\to\infty$. As a result, smallness in $L^\infty_{x,v}(w_{q,\bar u})$ does not guarantee $F^{\varepsilon,\mathrm{per}}\ge 0$, which we need to define the grand-canonical hard-sphere measure.

Fourth, the $N$-particle Liouville flow conserves the full $N$-particle Gibbs entropy for all time, and~\cite{DHM2025} controls the correlation functions $\tilde f_s$ only in unweighted $L^1$ up to error $\varepsilon_{\mathrm{HS}}^\theta$. Unweighted $L^1$ convergence does not bound the kinetic energy moment $|v|^2 f_1$. Nor does it rule out tall spikes of mass $\varepsilon_{\mathrm{HS}}^\theta$ that still contribute $O(1)$ excess to $\int f_1\log f_1$. To extract shock entropy production from the reversible particle dynamics, we need both exact microscopic energy conservation and a spike-immune (height-truncated or mesoscopically coarse-grained) one-particle entropy observable.

We resolve these four obstacles in order. In Section~\ref{sec:decay}, we prove pointwise Gaussian exterior decay outside a kinetic comparison cone and establish a Carleman $L^\infty_{t,x,v}(w_{q,\bar u})$ upgrade for non-equilibrium data. In Section~\ref{sec:periodic}, we close a periodic-slab contraction and a fixed-unit-torus gluing theorem that keep both nonnegativity and Gaussian bounds intact. Finally, in Section~\ref{sec:micro}, we upgrade the microscopic moments and transfer the shock entropy production from the hard-sphere system.

\subsection{Setup, Normalization, and Reference States}\label{subsec:setup}

\paragraph{Planar full compressible Euler system.}
For a monatomic ideal gas in planar (one-dimensional in $x_1\in\mathbb{R}$ or $\mathbb{T}^1_L$, three-dimensional in velocity $v\in\mathbb{R}^3$) symmetry, the conserved macroscopic state is $U=(\rho,m,E)^{\mathsf{T}}\in(0,\infty)\times\mathbb{R}\times(0,\infty)$ with $2\rho E > m^2$, bulk longitudinal velocity $u=m/\rho$, temperature $\theta=(2\rho E-m^2)/(3\rho^2)$, and pressure $\pi=\rho\theta$. The one-dimensional full compressible Euler equations read
\begin{equation}\label{eq:euler}
\partial_t U + \partial_x \mathcal{F}(U) = 0, \qquad \mathcal{F}(U) = \bigl(m,\, m u + \rho\theta,\, (E + \rho\theta)u\bigr)^{\mathsf{T}}.
\end{equation}
Given a state $U$ with $\rho,\theta>0$, the associated planar local Maxwellian is
\begin{equation}\label{eq:local-maxw}
M_U(v) := \frac{\rho}{(2\pi\theta)^{3/2}}\exp\!\left(-\frac{|v - u e_1|^2}{2\theta}\right), \qquad e_1=(1,0,0)\in\mathbb{R}^3,
\end{equation}
whose conserved moments $\mathcal{M} F := \int_{\mathbb{R}^3} (1,v_1,\frac{1}{2}|v|^2)^{\mathsf{T}} F(v)\,dv$ satisfy $\mathcal{M} M_U = U$ and $\mathcal{M}(v_1 M_U) = \mathcal{F}(U)$. Fix a constant background state $\bar U = (\bar\rho,\bar m,\bar E)^{\mathsf{T}}$ with $\bar\rho>0$, $\bar\theta>0$, reference velocity $\bar u=\bar m/\bar\rho$, reference sound speed $\bar c=\sqrt{5\bar\theta/3}$, and reference global Maxwellian $\mu := M_{\bar U}$. The strictly convex physical mathematical entropy--flux pair associated with Boltzmann's $H$-functional is
\begin{equation}\label{eq:euler-entropy}
\eta(U) := \int_{\mathbb{R}^3} M_U(v)\log M_U(v)\,dv = \rho\log\frac{\rho}{(2\pi\theta)^{3/2}} - \frac{3}{2}\rho = -\rho s_{\mathrm{ph}}(U), \qquad q(U) := u\,\eta(U),
\end{equation}
where $s_{\mathrm{ph}}(U) = \frac{3}{2}\log\theta - \log\rho + C_{\mathrm{gas}}$ is the physical specific entropy ($C_{\mathrm{gas}} = \frac{3}{2}(1+\log(2\pi))$). An entropy solution of~\eqref{eq:euler} satisfies~\eqref{eq:euler} and $\partial_t\eta(U)+\partial_x q(U)\le 0$ in the sense of distributions; its nonnegative \emph{Euler entropy production measure} is
\begin{equation}\label{eq:euler-prod}
\mathcal{P} := -\partial_t\eta(U) - \partial_x q(U) \ge 0,
\end{equation}
extended to $\{t=0\}$ by zero.

On $\mathbb{R}$, we measure small-BV states relative to $\bar U$ by $D_0(U_0) := \|U_0 - \bar U\|_{L^\infty(\mathbb{R})} + \mathrm{TV}_x(U_0)$. More generally, for a Banach space $X$, $\mathrm{TV}_x(\cdot;X)$ denotes total variation on $\mathbb{R}$, and $\mathrm{TV}_{\mathbb{T}^1}(\cdot;X)$ (or $\mathrm{TV}_{\mathbb{T}^1}(U_0) := |DU_0|(\mathbb{T}^1)$ for $X=\mathbb{R}^3$) denotes circle total variation on $\mathbb{T}^1$ including any jump across $\pm\frac{1}{2}$. We write spatial coordinates on $\mathbb{T}^3_L$ as $x=(x_1,x_\perp)\in\mathbb{T}^1_L\times\mathbb{T}^2_L$. For kinetic distributions we use the weighted Hilbert spaces $H_\beta := L^2(e^{2\beta|v|^2}\mu(v)^{-1}\,dv)$ ($\beta\ge 0$, $H:=H_0$) and pointwise Gaussian weights
\begin{equation}\label{eq:wq-def}
w_{q,\bar u}(v) := e^{q|v - \bar u e_1|^2}, \qquad w_q(v) := e^{q|v|^2}, \qquad q = \frac{1}{4\bar\theta} + \beta, \qquad \beta\in\Bigl(0,\frac{1}{4\bar\theta}\Bigr),
\end{equation}
where $\varrho>0$ denotes the small fixed velocity exponent in~\cite{CK2026}. Throughout the paper, \emph{transversely even} means even in $v_2$ and in $v_3$ \emph{separately} (invariant under $(v_2,v_3)\mapsto(-v_2,v_3)$ and $(v_2,v_3)\mapsto(v_2,-v_3)$). Note that $w_{q,\bar u} = w_q$ when $\bar u = 0$. The Galilean boost $v\mapsto v-\bar u e_1$, $x_1\mapsto x_1-\bar u t$ preserves hard-sphere collisions, separate transverse evenness, $w_{q,\bar u}$, and the unweighted Hilbert norms $H,V,V'$ isometrically; when $\bar u\neq 0$, we apply laboratory-frame $H_{3\varrho/2}$ bounds from~\cite{CK2026} before boosting $H,V,V'$ and enlarge the comparison cone speed $\Lambda$ by $|\bar u|$ so fixed laboratory strips $[-L/2,L/2]$ remain valid directly (Sections~\ref{sec:prelim}--\ref{sec:periodic}).

\paragraph{Planar hard-sphere Boltzmann equation with exact microscopic normalization.}
On $\Omega_x\times\mathbb{R}^3$ (where $\Omega_x = \mathbb{R}$, $\mathbb{T}^1_L := \mathbb{R}/(L\mathbb{Z})$, or $\mathbb{T}^1 := \mathbb{R}/\mathbb{Z}$), the planar hard-sphere Boltzmann equation at Knudsen number $\varepsilon\in(0,1]$ is
\begin{equation}\label{eq:boltz}
\partial_t F^\varepsilon + v_1 \partial_{x_1} F^\varepsilon = \varepsilon^{-1} Q(F^\varepsilon, F^\varepsilon),
\end{equation}
with symmetric bilinear hard-sphere collision operator
\begin{equation}\label{eq:Q-def}
Q(F,G)(v) := \frac{1}{4}\int_{\mathbb{R}^3\times\mathbb{S}^2} |(v-v_*)\cdot\omega|\,\bigl(F' G_*' + G' F_*' - F G_* - G F_*\bigr)\,d\omega\,dv_*,
\end{equation}
where $v' = v - ((v-v_*)\cdot\omega)\omega$, $v_*' = v_* + ((v-v_*)\cdot\omega)\omega$, and $d\omega$ is the standard unnormalized surface measure on $\mathbb{S}^2$ (total area $4\pi$). This corresponds to choosing $c_* = 1/2$ in~\cite[eq.~(2.2)]{CK2026}; since $(v',v_*')$ is invariant under $\omega\mapsto-\omega$ and $a_+ + (-a)_+ = |a|$, on the diagonal $G=F$ we have identically
\begin{equation}\label{eq:Q-match}
Q(F,F)(v) = \int_{\mathbb{R}^3\times\mathbb{S}^2} \bigl((v-v_*)\cdot\omega\bigr)_+\,\bigl(F' F_*' - F F_*\bigr)\,d\omega\,dv_*,
\end{equation}
which matches the hard-sphere collision operator in~\cite[Definition~1.4, eq.~(1.15)]{DHM2025} \emph{exactly}, with no extraneous constant factor. A nonnegative measurable function $F^\varepsilon\ge 0$ on $I\times\Omega_x\times\mathbb{R}^3$ is a \emph{mild solution} of~\eqref{eq:boltz} if, at each $t\in I$ and for a.e.\ $(x_1,v)$, $F^\varepsilon(t,x_1,v) = F^\varepsilon(0,x_1-t v_1,v) + \varepsilon^{-1}\int_0^t Q(F^\varepsilon,F^\varepsilon)(s,x_1-(t-s)v_1,v)\,ds$ (\cite[eq.~(2.6)]{CK2026}); we reserve \emph{signed integral solution} for the same identity without assuming nonnegativity. We fix a smooth nonnegative mollifier $\phi\in C_c^\infty(\mathbb{R})$ with $\operatorname{supp}\phi\subset[-1,1]$, $\int_{\mathbb{R}}\phi = 1$, and write $\phi_\ell(x) := \ell^{-1}\phi(x/\ell)$ for $\ell>0$.

\paragraph{Deterministic three-dimensional hard-sphere system on $\mathbb{T}^3_L$ and $\mathbb{T}^3$.}
Given $L>0$ and a nonnegative planar periodic initial kinetic trace $F_0^{\mathrm{tr}}(x_1,v)$ on $\mathbb{T}^1_L\times\mathbb{R}^3$ (viewed as independent of $(x_2,x_3)$ on the cubic torus $\mathbb{T}^3_L := (\mathbb{R}/L\mathbb{Z})^3$; denoted $F_0^{\mathrm{per}}$ on $\mathbb{T}^1_L$ in Section~\ref{sec:periodic}), let
\begin{equation}\label{eq:mean-mass}
\bar M := \frac{1}{L}\int_{\mathbb{T}^1_L\times\mathbb{R}^3} F_0^{\mathrm{tr}}(x_1,v)\,dv\,dx_1 > 0
\end{equation}
be its mean spatial density, and define the unit-mass rescaled density on the unit torus $\mathbb{T}^3 = (\mathbb{R}/\mathbb{Z})^3$ by
\begin{equation}\label{eq:n0-rescale}
n_0(\tilde x, v) := \frac{1}{\bar M}\, F_0^{\mathrm{tr}}(L\tilde x_1, v), \qquad \int_{\mathbb{T}^3\times\mathbb{R}^3} n_0(\tilde x, v)\,d\tilde x\,dv = 1.
\end{equation}
For $\varepsilon_{\mathrm{HS}}\in(0,1/2)$ and $\alpha := \bar M L/\varepsilon > 0$, we consider the deterministic three-dimensional hard-sphere dynamics of spheres of diameter $\varepsilon_{\mathrm{HS}}$ on $\mathbb{T}^3$ (equivalently, spheres of diameter $a_{\mathrm{HS}} = L\varepsilon_{\mathrm{HS}}$ on $\mathbb{T}^3_L$ under the isotropic space--time rescaling $x = L\tilde x$, $t = L\tilde t$), with random initial configuration $\mathbf{z}^0 = (\tilde x_j^0, v_j^0)_{j=1}^N \in \mathcal{D}_N$ drawn from the grand canonical ensemble of~\cite[Definition~1.3, eqs.~(1.8)--(1.10)]{DHM2025} associated with $(\varepsilon_{\mathrm{HS}}, \alpha, n_0)$ and activity $\bar N := \alpha\varepsilon_{\mathrm{HS}}^{-2} = \bar M L\varepsilon^{-1}\varepsilon_{\mathrm{HS}}^{-2}$. Writing $\rho_{n_0}(\tilde x) := \int_{\mathbb{R}^3} n_0(\tilde x, v)\,dv$, the grand-canonical formulas~\cite[eqs.~(1.9)--(1.13)]{DHM2025} imply the insertion identity $\tilde f_1(0,\tilde z) = n_0(\tilde z)\,\mathbb{P}_0(\text{no existing particle center lies within }\varepsilon_{\mathrm{HS}}\text{ of }\tilde x)$; by the union bound and the initial dominance $\tilde f_1(0)\le n_0$ (proved in Proposition~\ref{prop:moment-upgrade}), whenever $\rho_{n_0}\in L^\infty(\mathbb{T}^3)$ (in particular $\|\rho_{n_0}\|_{L^\infty}\le 2$ under our small-data hypotheses) we have
\[
0 \le 1 - \frac{\mathbb{E}[N]}{\bar N} \le \bar N\iint_{|\tilde x - \tilde y|_{\mathbb{T}} < \varepsilon_{\mathrm{HS}}} \rho_{n_0}(\tilde x)\rho_{n_0}(\tilde y)\,d\tilde x\,d\tilde y \le \frac{4\pi}{3}\|\rho_{n_0}\|_{L^\infty(\mathbb{T}^3)}\,\bar N\varepsilon_{\mathrm{HS}}^3 = \frac{4\pi}{3}\|\rho_{n_0}\|_{L^\infty(\mathbb{T}^3)}\,\alpha\varepsilon_{\mathrm{HS}},
\]
so the average particle number satisfies the Boltzmann--Grad scaling
\begin{equation}\label{eq:bg-scaling}
\mathbb{E}[N]\,\varepsilon_{\mathrm{HS}}^2 = \alpha + O(\|\rho_{n_0}\|_\infty \alpha^2\varepsilon_{\mathrm{HS}}) = \frac{\bar M L}{\varepsilon}\bigl(1 + O(\|\rho_{n_0}\|_\infty \alpha\varepsilon_{\mathrm{HS}})\bigr),
\end{equation}
where $\alpha\varepsilon_{\mathrm{HS}}\to 0$ rapidly inside our scaling window, so $\varepsilon/\bar M$ sets the density-based characteristic mean-free-path scale in physical $\mathbb{T}^3_L$ coordinates (all proofs below use the activity $\bar N$ directly). Let $\tilde f_s(\tilde t, \tilde z_s)$ be the $s$-particle rescaled correlation function on $\mathbb{T}^{3s}\times\mathbb{R}^{3s}$ defined in~\cite[eq.~(1.13)]{DHM2025}, let $\mathcal{D}_s$ be the set of those $\tilde z_s$ with $|\tilde x_i-\tilde x_j|_{\mathbb{T}}\ge\varepsilon_{\mathrm{HS}}$ for all $i\neq j$ (no two spheres overlap), and define the corresponding physical-coordinate correlation function on $\mathbb{T}^{3s}_L\times\mathbb{R}^{3s}$ by
\begin{equation}\label{eq:fs-phys}
f_s^{\mathrm{phys}}(t, z_s) := \bar M^s\,\tilde f_s\bigl(t/L,\, (x_1/L, v_1), \dots, (x_s/L, v_s)\bigr), \qquad z_j = (x_j, v_j)\in\mathbb{T}^3_L\times\mathbb{R}^3.
\end{equation}
Similarly, for the physical trajectories $x_j(t) := L\tilde x_j(t/L)\in\mathbb{T}^3_L$ and $v_j(t) := \tilde v_j(t/L)\in\mathbb{R}^3$, we define the empirical mass, longitudinal momentum, and energy measures on $\mathbb{T}^3_L$ against any bounded measurable test function $\psi : \mathbb{T}^3_L\to\mathbb{R}$ (writing $\|\psi\|_\infty := \sup_{x\in\mathbb{T}^3_L}|\psi(x)|$) by
\begin{equation}\label{eq:emp-fields}
\begin{aligned}
\rho_{\mathrm{em}}(t)[\psi] &:= \frac{\bar M}{\bar N}\sum_{j=1}^N \psi(x_j(t)), \qquad m_{\mathrm{em}}(t)[\psi] := \frac{\bar M}{\bar N}\sum_{j=1}^N \psi(x_j(t))\,v_{j,1}(t),\\
E_{\mathrm{em}}(t)[\psi] &:= \frac{\bar M}{\bar N}\sum_{j=1}^N \psi(x_j(t))\,\frac{1}{2}|v_j(t)|^2,
\end{aligned}
\end{equation}
and write $U_{\mathrm{em}}(t)[\psi] := (\rho_{\mathrm{em}}(t)[\psi], m_{\mathrm{em}}(t)[\psi], E_{\mathrm{em}}(t)[\psi])^{\mathsf{T}}$ (note that because exact microscopic kinetic energy conservation yields uniform control of $|v|^2 f_1$ and $|v_1|^2|v_2|^2 f_2$, no velocity truncation is required in~\eqref{eq:emp-fields}).

\subsection{Main Results}\label{subsec:main-results}

Let $K_t U_0$ denote the unique small-BV compressible Euler entropy semigroup on $\mathbb{R}$ constructed in~\cite[Theorem~2.2]{CK2026}, and let $\theta\in(0,1]$ denote the universal $d=3$ exponent in~\cite[Theorem~1, eq.~(1.18)]{DHM2025} (replacing $\theta$ by $\min(\theta,1)$ if necessary). Three standard symbols from the kinetic and hyperbolic literatures carry distinct roles that are always clear from their arguments: the exponent $\theta$ versus the gas temperature $\theta(U)$ and background temperature $\bar\theta$; the Euler entropy flux $q(U)=u\eta(U)$ versus the Gaussian weight exponent $q=\frac{1}{4\bar\theta}+\beta$; and the Euler entropy density $\eta(U)$ versus the mesoscopic scale $\eta=\varepsilon_{\mathrm{HS}}^{\theta/12}$.

\begin{theorem}[Compressible Euler flows with shocks on large periodic boxes $\mathbb{T}^3_L$]\label{thm:large-box}
Fix a constant background state $\bar U$ with $\bar\rho,\bar\theta>0$, a parameter $\ell_0\in(0,1]$, and a small exponent $\beta\in(0,\min(\frac{3\varrho}{2},\frac{1}{4\bar\theta}))$. There exist constants $\delta_0>0$, $C_*>0$, and $c_{\mathrm{dhm}}>0$ (depending only on $\bar U$, $\phi$, $\ell_0$, and $\beta$) such that the following holds.

Let $R>0$ and let the raw whole-line datum $F_0\ge 0$ on $\mathbb{R}\times\mathbb{R}^3$ be even in $v_2$ and in $v_3$ separately with $\operatorname{supp}_x(F_0-\mu)\subset[-R,R]$, satisfying either:
\begin{enumerate}
\item[\textup{(a)}] \emph{Prepared Maxwellian data:} $U_0\in L^\infty(\mathbb{R};\mathbb{R}^3)$ satisfies $\operatorname{supp}(U_0-\bar U)\subset[-R,R]$ and $D_0(U_0)\le \delta_0$, with raw datum $F_0 := M_{U_0}$ and $L$-periodic initial trace $F_0^{\mathrm{tr}}(x_1,v) := M_{(\phi_\ell * U_0)(x_1)}(v)$ on $[-L/2,L/2]$ extended $L$-periodically (allowing compactly supported jump discontinuities, localized Riemann problems, shock formation, and shock--shock or shock--contact interactions). If $U_0\in W^{1,\infty}(\mathbb{R})$ obeys $\|\partial_x U_0\|_{L^\infty}\le r^{-1}\mathrm{TV}_x(U_0)$ for a fixed scale $r\in(0,1]$ (absorbing any kernel constant into $r$, covering the smooth compressive profiles of~\cite[\S2.7, Corollary~20.2]{CK2026}), one may also take the \emph{exact unmollified} trace $F_0^{\mathrm{tr}} := M_{U_0}$ (setting $\ell=0$ and replacing $\ell$ by $r$ in~\eqref{eq:param-window-large}).
\item[\textup{(b)}] \emph{General non-equilibrium data:} $F_0\ge 0$ satisfies
\[\|F_0-\mu\|_{L^\infty_x H_{3\varrho/2}} + \mathrm{TV}_x(F_0;H_{3\varrho/2}) + \|w_{q,\bar u}(F_0-\mu)\|_{L^\infty_{x,v}}\le\delta_0\]
(where $q=\frac{1}{4\bar\theta}+\beta$), with macroscopic moments $U_0 := \mathcal{M} F_0$ and microscopic part $g_0 := F_0 - M_{U_0}$ (so $\mathcal{M} g_0 = 0$), and actual $L$-periodic initial trace $F_0^{\mathrm{tr}} := \phi_\ell * F_0$ on $[-L/2,L/2]$ extended $L$-periodically.
\end{enumerate}

Let $T>0$, $L\ge C_*(T+R+1)$, $\varepsilon\in(0,1]$, $\ell\in[\ell_0\varepsilon, 1]$ (or $\ell=0$ with fixed $r\in(0,1]$ in the exact smooth subcase of~\textup{(a)}), and $\varepsilon_{\mathrm{HS}}>0$ satisfy the simultaneous Boltzmann--Grad and hydrodynamic scaling window
\begin{equation}\label{eq:param-window-large}
\frac{L^2}{\varepsilon\,\ell_{\mathrm{eff}}} \le c_{\mathrm{dhm}}\,\bigl(\log|\log\varepsilon_{\mathrm{HS}}|\bigr)^{1/2},
\qquad \ell_{\mathrm{eff}} := \begin{cases} \ell & \text{if }\ell>0,\\ r & \text{if }\ell=0 \text{ (exact smooth subcase)}, \end{cases}
\end{equation}
with $\varepsilon_{\mathrm{HS}}$ sufficiently small. Consider the deterministic three-dimensional hard-sphere system on $\mathbb{T}^3_L$ (via~\eqref{eq:mean-mass}--\eqref{eq:bg-scaling}) with grand canonical initial data $n_0$ constructed from the actual trace $F_0^{\mathrm{tr}}$. Let $K_0(s,x_1,\cdot):=f(s)-M_{U_0(x_1)}$ be the homogeneous initial-layer relaxation of $F_0$, where $\partial_s f=Q(f,f)$ and $f(0)=F_0(x_1,\cdot)$ (\cite[eq.~(2.10)]{CK2026}; $K_0\equiv 0$ in case~\textup{(a)}). Then:
\begin{enumerate}
\item[\textup{(i)}] \emph{Propagation of chaos across shocks.} Uniformly in $t\in[0,T]$ and $1\le s\le|\log\varepsilon_{\mathrm{HS}}|$,
\begin{equation}\label{eq:chaos-large}
\Bigl\| \tilde f_s(t/L,\cdot) - \bigl(\bar M^{-1} F^{\varepsilon,\mathrm{per}}(t,L\cdot)\bigr)^{\otimes s}\mathbf{1}_{\mathcal{D}_s} \Bigr\|_{L^1(\mathbb{T}^{3s}\times\mathbb{R}^{3s})} \le \varepsilon_{\mathrm{HS}}^\theta,
\end{equation}
where $F^{\varepsilon,\mathrm{per}}\ge 0$ is the unique small-class $L$-periodic Boltzmann solution of Theorem~\ref{thm:kinetic-bridge}. Consequently, for every fixed $s\ge 1$, as $(\varepsilon_{\mathrm{HS}},\varepsilon,\ell)\to 0$ (or $(\varepsilon_{\mathrm{HS}},\varepsilon)\to 0$ at fixed $r$ when $\ell=0$) inside~\eqref{eq:param-window-large}---with $T,L$ fixed or growing slowly so that~\eqref{eq:param-window-large} holds and $\omega_T(\varepsilon)+\ell\to 0$, where $\omega_T(\varepsilon):=\min\{T,T^{3/4}\varepsilon^{1/4}\}$:
\begin{equation}\label{eq:chaos-euler}
\sup_{t\in[0,T]}\;\frac{1}{L^{3s}}\Bigl\| f_s^{\mathrm{phys}}(t,\cdot) - \bigl(M_{K_t U_0} + K_0(t/\varepsilon)\bigr)^{\otimes s} \Bigr\|_{L^1(([-L/2,L/2]\times\mathbb{T}^2_L\times\mathbb{R}^3)^s)} \longrightarrow 0,
\end{equation}
and hence at every fixed $L$ the unnormalized $L^1$ norm on $([-L/2,L/2]\times\mathbb{T}^2_L\times\mathbb{R}^3)^s$ tends to zero as well (and for every $\tau>0$ the initial layer $K_0(t/\varepsilon)$ drops out uniformly on $[\tau,T]$, and down to $t=0$ in case~\textup{(a)}).

\item[\textup{(ii)}] \emph{Conserved moments and empirical fluid fields.} Uniformly in $t\in[0,T]$,
\begin{equation}\label{eq:moment-large}
\bigl\|(1+|v|^2)\bigl(f_1^{\mathrm{phys}}(t) - F^{\varepsilon,\mathrm{per}}(t)\bigr)\bigr\|_{L^1(\mathbb{T}^3_L\times\mathbb{R}^3)} \le C L^3\,|\log\varepsilon_{\mathrm{HS}}|\,\varepsilon_{\mathrm{HS}}^\theta,
\end{equation}
and under the same simultaneous limit (with $\omega_T(\varepsilon)+\ell\to 0$, and $\ell=0$ in the exact smooth case), the transversely averaged one-particle moments satisfy
\begin{equation}\label{eq:transverse-moment-large}
\sup_{t\in[0,T]}\;\Bigl\| \frac{1}{L^2}\int_{\mathbb{T}^2_L}\mathcal{M} f_1^{\mathrm{phys}}(t,\cdot,x_\perp)\,dx_\perp - K_t U_0 \Bigr\|_{L^1([-L/2,L/2])} \longrightarrow 0
\end{equation}
(hence $\mathcal{M} f_1^{\mathrm{phys}}(t,x)\to K_t U_0(x_1)$ in $L^\infty([0,T];L^1([-L/2,L/2]\times\mathbb{T}^2_L))$ at every fixed $L$). Furthermore, taking the supremum over bounded measurable functions $\psi : \mathbb{T}^3_L\to\mathbb{R}$ with $\|\psi\|_\infty = \sup_x|\psi(x)|\le 1$, for every tolerance $\zeta > 0$,
\begin{equation}\label{eq:emp-conv-large}
\sup_{t\in[0,T]}\;\sup_{\|\psi\|_\infty\le 1}\;
\mathbb{P}\!\left(\Bigl|U_{\mathrm{em}}(t)[\psi] - \frac{1}{L^3}\int_{[-L/2,L/2]\times\mathbb{T}^2_L} \psi(x)\,K_t U_0(x_1)\,dx\Bigr| > \zeta\right) \longrightarrow 0.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Slowly growing time horizons for fixed-time statistics]\label{rem:growing-T}
Because the small-BV threshold $\delta_0$ in Theorem~\ref{thm:large-box} is independent of $T$ and $L$, one may choose simultaneously $T(\varepsilon_{\mathrm{HS}})\to\infty$, $L(\varepsilon_{\mathrm{HS}}) = C_*(T+R+1)\to\infty$, and $\varepsilon(\varepsilon_{\mathrm{HS}}),\ell(\varepsilon_{\mathrm{HS}})\to 0$ satisfying~\eqref{eq:param-window-large} together with $\omega_T(\varepsilon)+\ell\to 0$ (for example, letting $\Lambda_{\mathrm{HS}} := \log|\log\varepsilon_{\mathrm{HS}}|$, taking $T\asymp \Lambda_{\mathrm{HS}}^{1/40}$, $L=C_*(T+R+1)$, and $\varepsilon=\ell\asymp \Lambda_{\mathrm{HS}}^{-1/5}$ gives $L^2/(\varepsilon\ell)\asymp \Lambda_{\mathrm{HS}}^{9/20}\ll \Lambda_{\mathrm{HS}}^{1/2}$ and even $T(\omega_T(\varepsilon)+\ell)\asymp \Lambda_{\mathrm{HS}}^{-1/160}\to 0$). Thus the fixed-time normalized statements of Theorem~\ref{thm:large-box} extend to diverging time horizons at fixed small-BV amplitude $\delta_0$. By contrast, the spacetime-integrated and weak-measure entropy convergence of Theorem~\ref{thm:micro-entropy} below is formulated on fixed compact domains $[0,T]\times\Omega_x$ (for fixed $T,L$): indeed, for a compact stationary contact discontinuity with $T\ell\not\to 0$, initial mollification alone produces an $\Omega(T\ell)$ spacetime-integrated $L^1$ discrepancy even when $\omega_T(\varepsilon)+\ell\to 0$.
\end{remark}

Our second main theorem removes the expanding box and works directly on the fixed unit three-torus $\mathbb{T}^3 = (\mathbb{R}/\mathbb{Z})^3$ over any prescribed finite time horizon $[0,T]$, accommodating periodic wrap-around shock collisions across $x_1\equiv 0\pmod 1$.

\begin{theorem}[Fixed unit torus $\mathbb{T}^3$ and periodic wrap-around shocks]\label{thm:unit-torus}
Let $\bar U,\ell_0,\beta,q,\delta_0,C_*,c_{\mathrm{dhm}}$ be as in Theorem~\ref{thm:large-box}, let $T>0$ be arbitrary and fixed, and let $K_0$ be defined from the datum $F_0^{\mathrm{per}}$ below as in Theorem~\ref{thm:large-box}. Let the raw $1$-periodic datum $F_0^{\mathrm{per}}\ge 0$ on $\mathbb{T}^1\times\mathbb{R}^3$ be even in $v_2$ and in $v_3$ separately, satisfying either:
\begin{enumerate}
\item[\textup{(a)}] \emph{Prepared Maxwellian data:} $U_0\in L^\infty(\mathbb{T}^1;\mathbb{R}^3)$ satisfies
\begin{equation}\label{eq:tv-unit-torus}
\|U_0 - \bar U\|_{L^\infty(\mathbb{T}^1)} + \mathrm{TV}_{\mathbb{T}^1}(U_0) \le \frac{\delta_0}{C_*(1 + T)},
\end{equation}
with raw datum $F_0^{\mathrm{per}} := M_{U_0}$ and actual $1$-periodic initial trace $F_0^{\mathrm{tr}} := M_{\phi_\ell * U_0}$ on $\mathbb{T}^1\times\mathbb{R}^3$ (or exact unmollified trace $F_0^{\mathrm{tr}} := M_{U_0}$ with $\ell=0$ if $U_0\in W^{1,\infty}(\mathbb{T}^1)$ obeys $\|\partial_x U_0\|_\infty\le r^{-1}\mathrm{TV}_{\mathbb{T}^1}(U_0)$ for fixed $r\in(0,1]$); or
\item[\textup{(b)}] \emph{General non-equilibrium data:} $F_0^{\mathrm{per}}\ge 0$ satisfies
\[\|F_0^{\mathrm{per}}-\mu\|_{L^\infty(\mathbb{T}^1;H_{3\varrho/2})} + \mathrm{TV}_{\mathbb{T}^1}(F_0^{\mathrm{per}};H_{3\varrho/2}) + \|w_{q,\bar u}(F_0^{\mathrm{per}}-\mu)\|_{L^\infty(\mathbb{T}^1\times\mathbb{R}^3)} \le \frac{\delta_0}{C_*(1+T)},\]
with macroscopic moments $U_0 := \mathcal{M} F_0^{\mathrm{per}}$ and microscopic part $g_0 := F_0^{\mathrm{per}} - M_{U_0}$ (so $\mathcal{M} g_0 = 0$), and actual $1$-periodic initial trace $F_0^{\mathrm{tr}} := \phi_\ell * F_0^{\mathrm{per}}$.
\end{enumerate}
Then there exists a unique $1$-periodic small-BV entropy solution $U_{\mathrm{per}} = K_t^{\mathbb{T}^1} U_0 \in C([0,T];L^1(\mathbb{T}^1))$ of~\eqref{eq:euler} on $[0,T]\times\mathbb{T}^1$ in the periodic local small-BV semigroup class of Theorem~\ref{thm:unit-gluing}\textup{(ii)} with variation at most $\delta_0/4$ (accommodating genuine periodic wrap-around shock collisions across $x_1\equiv 0\pmod 1$ on finite horizons $T \gtrsim 1/\bar c$ for periodic Riemann data, and for smooth periodic compressions whose ramp width satisfies $r_{\mathrm{phys}} \lesssim \delta_0/C_*$ so that shock onset precedes $T$). Moreover, for the deterministic three-dimensional hard-sphere system directly on the \emph{fixed unit torus} $\mathbb{T}^3$ (i.e.\ $L=1$, $\alpha = \bar M/\varepsilon$, with $n_0$ constructed from the actual trace $F_0^{\mathrm{tr}}$ via~\eqref{eq:mean-mass}--\eqref{eq:n0-rescale}) under the scaling window
\begin{equation}\label{eq:param-window-unit}
\frac{\max(1,T)}{\varepsilon\,\ell_{\mathrm{eff}}} \le c_{\mathrm{dhm}}\,\bigl(\log|\log\varepsilon_{\mathrm{HS}}|\bigr)^{1/2}
\end{equation}
(with $\ell_{\mathrm{eff}} = \ell\in[\ell_0\varepsilon,1]$ when $\ell>0$, and $\ell_{\mathrm{eff}} = r\in(0,1]$ when $\ell=0$), as $(\varepsilon_{\mathrm{HS}},\varepsilon,\ell)\to 0$ (or $(\varepsilon_{\mathrm{HS}},\varepsilon)\to 0$ at fixed $r$ when $\ell=0$) inside~\eqref{eq:param-window-unit}:
\begin{enumerate}
\item[\textup{(i)}] Propagation of chaos holds across all periodic wrap-around shocks: for every fixed $s\ge 1$,
\begin{equation}\label{eq:chaos-unit}
\sup_{t\in[0,T]}\;\Bigl\| f_s^{\mathrm{phys}}(t,\cdot) - \bigl(M_{K_t^{\mathbb{T}^1} U_0} + K_0(t/\varepsilon)\bigr)^{\otimes s} \Bigr\|_{L^1((\mathbb{T}^3\times\mathbb{R}^3)^s)} \longrightarrow 0.
\end{equation}
\item[\textup{(ii)}] Let $F^{\varepsilon,\mathbb{T}^1}$ be the $1$-periodic Boltzmann solution of Theorem~\ref{thm:kinetic-bridge}\textup{(iii)}. Uniformly in $t\in[0,T]$, $\|(1+|v|^2)(f_1^{\mathrm{phys}}(t) - F^{\varepsilon,\mathbb{T}^1}(t))\|_{L^1(\mathbb{T}^3\times\mathbb{R}^3)} \le C|\log\varepsilon_{\mathrm{HS}}|\,\varepsilon_{\mathrm{HS}}^\theta$, and the conserved one-particle moments $\mathcal{M} f_1^{\mathrm{phys}}(t)$ converge uniformly on $[0,T]$ in $L^1(\mathbb{T}^3)$ to $K_t^{\mathbb{T}^1} U_0$; moreover, for every fixed $t\in[0,T]$ and bounded measurable $\psi : \mathbb{T}^3\to\mathbb{R}$, the empirical fluid fields converge in probability:
\begin{equation}\label{eq:emp-conv-unit}
U_{\mathrm{em}}(t)[\psi] \;\xrightarrow{\;\mathbb{P}\;}\; \int_{\mathbb{T}^3} \psi(x)\,K_t^{\mathbb{T}^1} U_0(x_1)\,dx.
\end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:micro-entropy} below transfers the shock entropy production and initial-layer separation of~\cite{CK2026} to the time-reversible hard-sphere dynamics on fixed compact spacetime domains $[0,T]\times\Omega_x$. Because~\cite{DHM2025} controls $f_1^{\mathrm{phys}}$ only in $L^1$, a spike of negligible $L^1$ mass could in principle distort $\int f_1^{\mathrm{phys}}\log f_1^{\mathrm{phys}}\,dv$. We rule this out without assuming an unproved microscopic $L^\infty$ bound by using two spike-immune observables:
\begin{enumerate}
\item \emph{Height-truncated one-particle density:} fix any threshold $M_{\mathrm{tr}} > 2\|\mu\|_{L^\infty}$ and set
\begin{equation}\label{eq:trunc-f1}
\bar f_1^{(M_{\mathrm{tr}})}(t,x_1,v) := \min\!\left(\frac{1}{L^2}\int_{\mathbb{T}^2_L} f_1^{\mathrm{phys}}(t,x_1,x_\perp,v)\,dx_\perp,\; M_{\mathrm{tr}}\right)
\end{equation}
(choosing $\delta_0$ small enough that $F^{\varepsilon,\mathrm{per}}(t,x_1,v) \le \frac{3}{2}\|\mu\|_{L^\infty}$ for every $t\in[0,T]$ and a.e.\ $(x_1,v)$, so the truncation never alters the Boltzmann or Maxwellian profiles).
\item \emph{Mesoscopically coarse-grained one-particle density:} define the nonnegative phase-space mollifier $\Phi_\eta(x_1,v) := \eta^{-4}\phi(x_1/\eta)\prod_{i=1}^3 \phi(v_i/\eta)$ at mesoscopic scale $\eta := \varepsilon_{\mathrm{HS}}^{\theta/12}$ (so $\eta\le 1/\sqrt{3}$ and $\eta \ll \varepsilon^{10}$ automatically for small $\varepsilon_{\mathrm{HS}}$ inside~\eqref{eq:param-window-large}--\eqref{eq:param-window-unit}), and set
\begin{equation}\label{eq:coarse-f1}
f_{1,\eta}(t,x_1,v) := \Phi_\eta *_{x_1,v}\!\left(\frac{1}{L^2}\int_{\mathbb{T}^2_L} f_1^{\mathrm{phys}}(t,\cdot,x_\perp,\cdot)\,dx_\perp\right)(x_1,v),
\end{equation}
with periodic convolution in $x_1\in\Omega_x$. This requires no truncation and satisfies $\|f_{1,\eta}(t)\|_{L^\infty}\le 2\|\mu\|_{L^\infty}$ automatically for small $\varepsilon_{\mathrm{HS}}$ because $F^{\varepsilon,\mathrm{per}} \le \frac{3}{2}\|\mu\|_{L^\infty}$ a.e.\ leaves a positive margin below $2\|\mu\|_{L^\infty}$.
\end{enumerate}
For either $\widehat f_1 \in \{\bar f_1^{(M_{\mathrm{tr}})}, f_{1,\eta}\}$, define the microscopic one-particle Boltzmann entropy density and flux on $[0,T]\times\Omega_x$ ($\Omega_x = \mathbb{T}^1_L$ or $\mathbb{T}^1$) by
\begin{equation}\label{eq:micro-H-flux}
\begin{aligned}
\mathcal{H}_1[\widehat f_1](t,x_1) &:= \int_{\mathbb{R}^3} \widehat f_1(t,x_1,v)\log \widehat f_1(t,x_1,v)\,dv,\\
\mathcal{J}_1[\widehat f_1](t,x_1) &:= \int_{\mathbb{R}^3} v_1\,\widehat f_1(t,x_1,v)\log \widehat f_1(t,x_1,v)\,dv,
\end{aligned}
\end{equation}
with $0\log 0 = 0$. In addition, for a velocity cutoff $R_{\mathrm{cut}} > 0$ and regularization floor $\lambda \ge 0$, define the nonnegative regularized collision dissipation functional evaluated on an averaged one-particle density $f\ge 0$ (with prefactor $c_*/4 = 1/8$ matching~\cite[eq.~(13.6)]{CK2026} at $c_*=1/2$, and using the convention of~\cite[eq.~(13.4)]{CK2026} at zeros when $\lambda=0$):
\begin{equation}\label{eq:reg-DH}
D_{H,R_{\mathrm{cut}}}^{(\lambda)}(f)(t,x_1) := \frac{1}{8}\iint_{|v|,|v_*|\le R_{\mathrm{cut}}}\!\int_{\mathbb{S}^2} |(v-v_*)\cdot\omega|\,\bigl(f' f_*' - f f_*\bigr)\log\frac{f' f_*' + \lambda}{f f_* + \lambda}\,d\omega\,dv_*\,dv \ge 0.
\end{equation}
For general non-equilibrium data $F_0 = M_{U_0}+g_0\ge 0$ with $U_0 = \mathcal{M} F_0$ (hence $\mathcal{M} g_0 = 0$), let
\[
H_0(x_1) := \int_{\mathbb{R}^3} F_0(x_1,v)\log\frac{F_0(x_1,v)}{M_{U_0(x_1)}(v)}\,dv \ge 0
\]
be the nonnegative initial relative entropy density ($H_0\equiv 0$ in case~\textup{(a)}).

We also record two objects appearing in Theorem~\ref{thm:micro-entropy}\textup{(iii)}. First, on a fixed large box $\mathbb{T}^3_L$ in the rest frame $\bar u=0$, we define the transversely averaged one-particle spatial density and its microscopic mass coordinate on $[0,T]\times[-L/2,L/2]$ by
\begin{equation}\label{eq:intro-Y1}
\begin{aligned}
\rho_1(t,x_1) &:= \frac{1}{L^2}\int_{\mathbb{T}^2_L\times\mathbb{R}^3} f_1^{\mathrm{phys}}(t,x_1,x_\perp,v)\,dv\,dx_\perp, \\
Y_1(t,x_1) &:= -\int_{-L/2}^0 \rho_1(0,z)\,dz + \int_{-L/2}^{x_1} \rho_1(t,z)\,dz.
\end{aligned}
\end{equation}
Second, in the smooth shock-formation statement, we take the smooth compressive constant-temperature initial Maxwellians of~\cite[\S2.7, Theorem~20.1, Corollary~20.2]{CK2026} in the rest frame $\bar u=0$, with constants $a_0,c_1,c_2,C_0>0$, fixed Euler comparison speed $\Lambda_{\mathrm{Eu}}$, profile half-length $L_0>0$, physical smoothing length $0<r_{\mathrm{phys}}<L_0/4$, and amplitude $0<a<a_0$ shrunk to fit our small-BV radius. Writing $C_\psi>0$ for a constant with $\|\partial_x U_0\|_\infty\le C_\psi r_{\mathrm{phys}}^{-1}\mathrm{TV}_x(U_0)$ and setting $r_{\mathrm{eff}} := \min(1, r_{\mathrm{phys}}/C_\psi)$ in~\eqref{eq:param-window-large} with exact unmollified trace $\ell=0$, we consider an observation horizon $C_0 r_{\mathrm{phys}}/a \le T < L_0/(2\Lambda_{\mathrm{Eu}})$ (assuming $C_0 r_{\mathrm{phys}}/a < L_0/(2\Lambda_{\mathrm{Eu}})$) inside a fixed large periodic box $L\ge C_*(T + \frac{5}{4}L_0 + 1)$ covering the support $[-L_0-r_{\mathrm{phys}}, L_0+r_{\mathrm{phys}}]$.

\begin{theorem}[Microscopic-to-macroscopic emergence of shock entropy production and initial-layer separation]\label{thm:micro-entropy}
Fix $T>0$ and $L\ge C_*(T+R+1)$ under the hypotheses of Theorem~\ref{thm:large-box} (on the fixed domain $\Omega_x = \mathbb{T}^1_L$, where $U = K_t U_0$ equals $\bar U$ near $\pm L/2$ and thus extends $L$-periodically to $\mathbb{T}^1_L$), or fix $T>0$ and $L=1$ under the hypotheses of Theorem~\ref{thm:unit-torus} (on $\Omega_x = \mathbb{T}^1$ with $U = K_t^{\mathbb{T}^1} U_0$). Let $\mathcal{P} = -\partial_t\eta(U) - \partial_x q(U)$ be the nonnegative Euler entropy production measure on $(0,T]\times\Omega_x$, extended to $t=0$ by zero. Then, as $(\varepsilon_{\mathrm{HS}},\varepsilon,\ell)\to 0$ (or $(\varepsilon_{\mathrm{HS}},\varepsilon)\to 0$ at fixed $r$ when $\ell=0$) inside the scaling window~\eqref{eq:param-window-large} (respectively~\eqref{eq:param-window-unit}):
\begin{enumerate}
\item[\textup{(i)}] \emph{Convergence of one-particle entropy density and flux.} For both $\widehat f_1 = \bar f_1^{(M_{\mathrm{tr}})}$ and $\widehat f_1 = f_{1,\eta}$ ($\eta = \varepsilon_{\mathrm{HS}}^{\theta/12}$),
\begin{equation}\label{eq:H-J-L1}
\bigl(\mathcal{H}_1[\widehat f_1],\,\mathcal{J}_1[\widehat f_1]\bigr) \longrightarrow \bigl(\eta(U),\,q(U)\bigr) \qquad \text{in } L^1\bigl([0,T]\times\Omega_x\bigr).
\end{equation}
Consequently, for every test function $\chi\in C_c^1((0,T)\times\Omega_x)$, the distributional one-particle entropy balance of the time-reversible hard-sphere flow (a distributional pairing with no asserted prelimit sign) converges to the exact Euler shock entropy measure:
\begin{equation}\label{eq:micro-ent-dist}
\int_0^T\!\!\int_{\Omega_x} \bigl(\partial_t\chi\,\mathcal{H}_1[\widehat f_1] + \partial_{x_1}\chi\,\mathcal{J}_1[\widehat f_1]\bigr)\,dx_1\,dt \longrightarrow \int_{(0,T)\times\Omega_x} \chi\,d\mathcal{P},
\end{equation}
and for every $\chi\in C_c^1([0,T)\times\Omega_x)$ (in both case~\textup{(a)}, where $H_0\equiv 0$, and general non-equilibrium case~\textup{(b)}),
\begin{equation}\label{eq:micro-ent-init}
\begin{aligned}
\int_{\Omega_x} \chi(0,x_1)\,\mathcal{H}_1[\widehat f_1](0,x_1)\,dx_1
&+ \int_0^T\!\!\int_{\Omega_x} \bigl(\partial_t\chi\,\mathcal{H}_1[\widehat f_1] + \partial_{x_1}\chi\,\mathcal{J}_1[\widehat f_1]\bigr)\,dx_1\,dt \\
&\longrightarrow \int_{\Omega_x} \chi(0,x_1)\,H_0(x_1)\,dx_1 + \int_{[0,T]\times\Omega_x} \chi\,d\mathcal{P}.
\end{aligned}
\end{equation}

\item[\textup{(ii)}] \emph{Regularized collision dissipation of the averaged one-particle law.} Let $q' := \frac{3}{4}q \in (\frac{q}{2},q)$ (so $e^{q'|v|^2} \le C(\bar U,q)\,w_{q,\bar u}(v)$ for arbitrary $\bar u\in\mathbb{R}$).
\begin{itemize}
\item Whenever the initial trace $F_0^{\mathrm{tr}}$ obeys a uniform Gaussian lower bound $F_0^{\mathrm{tr}}(x_1,v)\ge c_{\mathrm{lb}} e^{-C_{\mathrm{lb}}|v|^2}$ a.e.\ (in particular for all prepared Maxwellian and smooth compressive data in case~\textup{(a)}), there exists a constant $C_1 = C_1(\bar U,\beta,c_{\mathrm{lb}},C_{\mathrm{lb}})>0$ (independent of $\varepsilon,\ell,L,T$; established in Lemma~\ref{lem:gauss-lower}) such that, choosing explicitly $R_{\mathrm{cut}} := \sqrt{\frac{4}{q'}|\log\varepsilon|}$ (for $\varepsilon<1$) and $\lambda := \varepsilon^{\frac{8 C_1}{q'}+2}$, the nonnegative regularized collision dissipation measure of $\bar f_1^{(M_{\mathrm{tr}})}$ converges weakly on $[0,T]\times\Omega_x$ against every $\chi\in C_b([0,T]\times\Omega_x)$ directly inside the scaling window~\eqref{eq:param-window-large} (respectively~\eqref{eq:param-window-unit}):
\begin{equation}\label{eq:micro-DH-weak}
\varepsilon^{-1} D_{H,R_{\mathrm{cut}}}^{(\lambda)}(\bar f_1^{(M_{\mathrm{tr}})})\,dx_1\,dt \;\rightharpoonup\; H_0(x_1)\,dx_1\,\delta_0(dt) + \mathcal{P}.
\end{equation}
\item For general nonnegative data in case~\textup{(b)} (possibly with zeros) and for the untruncated coarse-grained density $f_{1,\tilde\eta}$ (at a separate smoothing scale $\tilde\eta$), there exist diagonal scales $\lambda = \lambda(\varepsilon,\ell,F_0,T,L)\to 0$, $R_{\mathrm{cut}} = R_{\mathrm{cut}}(\varepsilon,\ell,F_0,T,L)\to\infty$, and $\tilde\eta = \tilde\eta(\varepsilon,\ell,F_0,T,L)\to 0$ such that~\eqref{eq:micro-DH-weak} holds for both $\widehat f_1 = \bar f_1^{(M_{\mathrm{tr}})}$ and $\widehat f_1 = f_{1,\tilde\eta}$ as $(\varepsilon_{\mathrm{HS}},\varepsilon,\ell)\to 0$ inside the scaling window whenever $\varepsilon_{\mathrm{HS}}$ is taken sufficiently small relative to $(\varepsilon,\ell,\lambda,R_{\mathrm{cut}},\tilde\eta,F_0,T,L)$.
\end{itemize}
In all cases, no extra defect measure appears (and the projected mesoscopically coarse-grained empirical fluid entropy balance---a separate macroscopic functional with no kinetic initial atom---likewise converges to $\mathcal{P}$ in $L^1(\mathbb{P})$; see Proposition~\ref{prop:emp-fields}\textup{(ii)}).

\item[\textup{(iii)}] \emph{Exact Rankine--Hugoniot shock law (with cubic leading behavior), finite-time onset from smooth data, and Lagrangian mass paths.} By~\cite[Theorem~2.3(ii),(iv), Theorem~20.1, Corollary~20.2, and Theorems~21.1--21.2]{CK2026}, the limiting measure $\mathcal{P}$ obtained in~\textup{(i)}--\textup{(ii)} is carried by the set of compressive acoustic shocks $J_{\mathrm{sh}}(t)$ (which is countable on almost every time slice $t\in(0,T)$), with
\begin{equation}\label{eq:rh-cubic}
d\mathcal{P}(t,x_1) = dt\sum_{y\in J_{\mathrm{sh}}(t)} |j(t,y)|\,d(R(t,y))\,\delta_y(dx_1), \qquad d(R) = \frac{3}{2}\log R - \frac{5}{2}\log\frac{4R+1}{R+4} = \frac{16}{25}z^3 + O(z^5),
\end{equation}
where $\rho^\pm,u^\pm,\pi^\pm$ are the one-sided limits at a shock, $[\pi]=\pi^+-\pi^-$, $j = \rho^\pm(u^\pm - \sigma)$ is the mass flux across a shock of speed $\sigma$, $R=\pi_{\mathrm{out}}/\pi_{\mathrm{in}}>1$ is the ratio of the pressures downstream and upstream of the shock, and $z = |[\pi]|/(\pi^+ + \pi^-)$. In particular:
\begin{itemize}
\item Contact discontinuities and the diffuse part of $\partial_{x_1}U$ contribute zero entropy production.
\item For the smooth compressive constant-temperature initial Maxwellians set up above (from~\cite[\S2.7, Theorem~20.1, Corollary~20.2]{CK2026}), the limiting entropy production satisfies $\mathcal{P}([0,t]\times\Omega_x)=0$ for all $0\le t\le c_1 r_{\mathrm{phys}}/a$ and $\mathcal{P}([T/2,T]\times\Omega_x)\ge c_2 T a^3 > 0$, so the shock onset time $t_{\mathrm{sh}} := \inf\{t>0:\mathcal{P}([0,t]\times\Omega_x)>0\}$ satisfies $c_1 r_{\mathrm{phys}}/a \le t_{\mathrm{sh}} \le C_0 r_{\mathrm{phys}}/a$.
\item Along almost every Eulerian-to-Lagrangian mass path $X(t,y)$ (defined on the whole line---and on the universal cover $\mathbb{R}$ in the unit-torus setting---by $Y_{x_1}=\rho$, $Y_t=-m$, $Y(0,0)=0$, $X(t,\cdot)=Y(t,\cdot)^{-1}$), the specific entropy $s_L(t,y)=s_{\mathrm{ph}}(U(t,X(t,y)))$ is purely a countable sum of shock jumps on $(0,T)$,
\[
\partial_t s_L(\cdot,y) = \sum_{\tau\in\mathcal{T}_y} d\bigl(R(\tau,X(\tau,y))\bigr)\,\delta_\tau,
\]
with zero continuous part, where $\mathcal{T}_y$ is the countable set of times at which the path $X(\cdot,y)$ crosses a shock. Moreover, on a fixed large periodic box $\mathbb{T}^3_L$ in the rest frame $\bar u=0$ (where the exterior cut $x_1=-L/2$ carries zero mass flux), for every closed interval $I\subset(Y(0,-L/2),Y(0,L/2))$ compactly inside the box's mass range, the regularized collision dissipation~\eqref{eq:micro-DH-weak} integrated over the microscopic mass-label tube $\{Y_1(t,x_1)\in I\}$ from~\eqref{eq:intro-Y1} (with $\rho_0$ denoting the density component of $U_0$) converges to $\int_I \bigl(\frac{H_0(X(0,y))}{\rho_0(X(0,y))} + s_L(T,y) - s_L(0,y)\bigr)\,dy$.
\end{itemize}
\end{enumerate}
\end{theorem}

The analytical core of the paper is a finite-time deterministic periodic theory for the planar hard-sphere Boltzmann equation~\eqref{eq:boltz}. Write $F_\ell^\varepsilon[U_0]$ and $G^\varepsilon[\,\cdot\,]$ for the global whole-line mild solutions of~\cite{CK2026} corresponding to prepared local Maxwellian data and general non-equilibrium data, respectively (recalled in Section~\ref{subsec:recalled}). Theorem~\ref{thm:kinetic-bridge} transfers these solutions to large periodic slabs $\mathbb{T}^1_L$ and to the fixed unit torus $\mathbb{T}^1$ while maintaining uniform pointwise Gaussian bounds and nonnegativity.

\begin{theorem}[Deterministic periodic-slab and fixed-torus Boltzmann bridge]\label{thm:kinetic-bridge}
Under the notation and hypotheses of Theorems~\ref{thm:large-box} and~\ref{thm:unit-torus} (with $\beta\in(0,\min(\frac{3\varrho}{2},\frac{1}{4\bar\theta}))$, $q=\frac{1}{4\bar\theta}+\beta$, and $w_{q,\bar u}(v)=e^{q|v-\bar u e_1|^2}$), there exist constants $\delta_0,\delta_*,\kappa,\Lambda,\gamma,c_{\mathrm{box}},C,C_*>0$ depending only on $\bar U,\phi,\ell_0,\beta$ such that:
\begin{enumerate}
\item[\textup{(i)}] \emph{Exterior decay and non-equilibrium Gaussian upgrade.} For both prepared Maxwellian data $F_\ell^\varepsilon[U_0]$ (including $\ell=0$ in the smooth subcase) and general non-equilibrium data $G_\ell^\varepsilon = G^\varepsilon[\phi_\ell * F_0]$ on $\mathbb{R}$ with $\operatorname{supp}_x(F_0-\mu)\subset[-R,R]$, the global whole-line mild solution $F^{\varepsilon,\mathbb{R}}=\mu+g\ge 0$ satisfies $\sup_{t\ge 0}\|w_{q,\bar u} g(t)\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)}\le C\delta_0$ and, for each $T>0$ and $R_0 := R+\ell$, exponential exterior decay outside the kinetic comparison cone $|x_1| > R_0 + \Lambda t$:
\begin{equation}\label{eq:ext-decay-intro}
\sup_{0\le t\le T}\;\operatorname*{ess\,sup}_{(x_1,v)\in\mathbb{R}\times\mathbb{R}^3} e^{\frac{\kappa(|x_1|-R_0-\Lambda t)_+}{\varepsilon}}\,w_{q,\bar u}(v)\,\bigl|F^{\varepsilon,\mathbb{R}}(t,x_1,v) - \mu(v)\bigr| \le C\delta_0.
\end{equation}
\item[\textup{(ii)}] \emph{Large periodic slab $\mathbb{T}^1_L$.} Whenever $L\ge C_*(T+R_0+1)$, the Boltzmann equation~\eqref{eq:boltz} on $[0,T]\times\mathbb{T}^1_L\times\mathbb{R}^3$ with initial trace $F_0^{\mathrm{tr}}$ admits a unique mild solution $F^{\varepsilon,\mathrm{per}}$ in the small Gaussian class $\sup_{0\le t\le T}\|w_{q,\bar u}(F(t)-\mu)\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)}\le\delta_*$; it is nonnegative ($F^{\varepsilon,\mathrm{per}}(t,x_1,v)\ge 0$ for each $t\in[0,T]$ and a.e.\ $(x_1,v)$) and satisfies
\begin{equation}\label{eq:slab-defect-intro}
\sup_{0\le t\le T}\bigl\|w_{q,\bar u}\bigl(F^{\varepsilon,\mathrm{per}}(t) - \widetilde{F}^\varepsilon(t)\bigr)\bigr\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)} \le C\delta_0^2\,e^{-\frac{\gamma T + c_{\mathrm{box}} L + 1}{\varepsilon}},
\end{equation}
where $\widetilde{F}^\varepsilon := \mu + \sum_{k\in\mathbb{Z}} g(t,x_1-kL,v)$ is the periodized whole-line solution. In particular, $\sup_{0\le t\le T}\|w_{q,\bar u}(F^{\varepsilon,\mathrm{per}}(t)-\mu)\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)}\le C\delta_0$.
\item[\textup{(iii)}] \emph{Fixed unit torus $\mathbb{T}^1$.} Under~\eqref{eq:tv-unit-torus} (or its non-equilibrium counterpart in Theorem~\ref{thm:unit-torus}\textup{(b)}), let $M := \lceil(\Lambda + 2\gamma/\kappa)T + 2/\kappa + 4\rceil$ and let $F^{\varepsilon,(M)}$ be the whole-line solution prepared from the $(2M+1)$-period truncation of the raw datum $F_0^{\mathrm{per}}$ (namely $M_{\phi_\ell * U_0^{(M)}}$ or $M_{U_0^{(M)}}$ at $\ell=0$ in case~\textup{(a)}, and $\phi_\ell * F_0^{(M)}$ in case~\textup{(b)}). Then~\eqref{eq:boltz} on $[0,T]\times\mathbb{T}^1\times\mathbb{R}^3$ with initial trace $F_0^{\mathrm{tr}}$ admits a unique $1$-periodic mild solution $F^{\varepsilon,\mathbb{T}^1}$ in the small Gaussian class $\sup_{0\le t\le T}\|w_{q,\bar u}(F(t)-\mu)\|_{L^\infty(\mathbb{T}^1\times\mathbb{R}^3)}\le\delta_*$; it is nonnegative for each $t\in[0,T]$ and a.e.\ $(x_1,v)$ and satisfies $\sup_{0\le t\le T}\|w_{q,\bar u}(F^{\varepsilon,\mathbb{T}^1}(t)-\mu)\|_{L^\infty(\mathbb{T}^1\times\mathbb{R}^3)}\le C\delta_0$ together with
\begin{equation}\label{eq:unit-defect-intro}
\sup_{0\le t\le T}\bigl\|w_{q,\bar u}\bigl(F^{\varepsilon,\mathbb{T}^1}(t) - F^{\varepsilon,(M)}(t)\bigr)\bigr\|_{L^\infty([-1/2,1/2]\times\mathbb{R}^3)} \le C\delta_0\,e^{-\frac{\gamma T + 1}{\varepsilon}}.
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{Organization of the Paper}\label{subsec:architecture}

We keep the main text focused on the core arguments and defer auxiliary kinetic estimates and routine technical proofs to four appendices. In Section~\ref{sec:prelim}, we fix the exact collision-kernel normalization ($c_*=1/2$), set up the Galilean boost reduction, and recall the external theorems from~\cite{DHM2025} and~\cite{CK2026}. We also state the weighted Carleman--Grad, bilinear, and $L^\infty_{t,x} V$ uniqueness lemmas, whose proofs appear in Appendix~\ref{app:carleman}.

In Section~\ref{sec:decay}, we prove Theorem~\ref{thm:kinetic-bridge}\textup{(i)}. We first obtain pointwise Gaussian exterior decay outside the comparison cone $|x_1|>R_0+\Lambda t$ via a single-step frozen-$A$ contraction (Lemma~\ref{lem:ext-decay}), and then deduce interior-cone localization for differences of solutions (Corollary~\ref{cor:int-cone}). We also state the Carleman $L^\infty_{t,x,v}(w_{q,\bar u})$ upgrade for general non-equilibrium data (Proposition~\ref{prop:noneq-gauss}); its proof and the case analysis of Theorem~\ref{thm:kinetic-bridge}\textup{(i)} are given in Appendix~\ref{app:noneq}.

Section~\ref{sec:periodic} is devoted to Theorem~\ref{thm:kinetic-bridge}\textup{(ii)}--\textup{(iii)}. On large periodic slabs $\mathbb{T}^1_L$, we close the nonlinear defect equation in an exponentially weighted essential-supremum space with no $\varepsilon^{-1}$ loss (Theorem~\ref{thm:slab-contraction}). On the fixed unit torus $\mathbb{T}^1$, we glue a $(2M+1)$-period whole-line solution using a smooth $1$-periodic partition of unity and an exact algebraic commutator identity for $Q$ (Theorem~\ref{thm:unit-gluing}). We also state nonnegativity (Proposition~\ref{prop:nonneg}), the uniform Gaussian lower bound (Lemma~\ref{lem:gauss-lower}), and the exponential transfer of Boltzmann collision dissipation (Corollary~\ref{cor:DH-transfer}), leaving their proofs to Appendix~\ref{app:nonneg}.

In Section~\ref{sec:micro}, we derive Theorems~\ref{thm:large-box}--\ref{thm:micro-entropy} from the periodic Boltzmann solutions. We rescale into~\cite[Theorem~1]{DHM2025} (Proposition~\ref{prop:dhm-bridge}), and then pair exact conservation of $H_N$ and $\widetilde H_N^2 = (N+H_N)^2$ with Scheff\'e tail splitting to control $(1+|v|^2)$ moments and untruncated empirical fluid fields (Propositions~\ref{prop:moment-upgrade} and~\ref{prop:emp-fields}\textup{(i)}). We then outline the spike-immune transfer of shock entropy production for Theorem~\ref{thm:micro-entropy}. Appendix~\ref{app:micro} contains the fixed-scale regularity approximation (Remark~\ref{rem:dhm-reg}), the proof of projected empirical fluid entropy convergence (Proposition~\ref{prop:emp-fields}\textup{(ii)}), the entropy stability lemma (Lemma~\ref{lem:xlogx-stab}), and the full proof of Theorem~\ref{thm:micro-entropy}. Finally, in Section~\ref{sec:discussion}, we review the boundaries of our method and state two conjectures and two open questions.

\section{Preliminaries, the Two Results Used, and Weighted Carleman--Grad Estimates}\label{sec:prelim}

Throughout Sections~\ref{sec:prelim} and~\ref{sec:decay}, we work with the planar hard-sphere Boltzmann equation~\eqref{eq:boltz} on $\mathbb{R}\times\mathbb{R}^3$ (with longitudinal position $x_1\in\mathbb{R}$ and three-dimensional velocity $v\in\mathbb{R}^3$) at Knudsen number $\varepsilon\in(0,1]$. For brevity we write $x=x_1\in\mathbb{R}$ whenever no transverse spatial variable appears, and denote $\langle v\rangle := (1+|v|^2)^{1/2}$. The velocity variables $(v,v_*,\omega)$ correspond to $(\xi,\xi_*,n)$ in~\cite{CK2026} and to $(v,v_1,\omega)$ in~\cite{DHM2025}.

\subsection{Collision Kernel Normalization and Galilean Boost Reduction}\label{subsec:norm-galilean}

\paragraph{Exact match of the hard-sphere collision operators.}
In Chen--Kim~\cite[eq.~(2.2)]{CK2026}, the symmetric bilinear hard-sphere collision operator is parameterized by an arbitrary fixed constant $c_*>0$:
\[
Q_{\mathrm{CK}}(F,G)(v) = \frac{c_*}{2}\int_{\mathbb{R}^3\times\mathbb{S}^2} |(v-v_*)\cdot\omega|\,\bigl(F' G_*' + G' F_*' - F G_* - G F_*\bigr)\,d\omega\,dv_*,
\]
with post-collisional velocities $v' = v - ((v-v_*)\cdot\omega)\omega$ and $v_*' = v_* + ((v-v_*)\cdot\omega)\omega$, and with decomposition $Q_{\mathrm{CK}} = Q_{\mathrm{CK}}^+ - Q_{\mathrm{CK}}^-$, $Q_{\mathrm{CK}}^-(F,G) = \frac{1}{2}(\nu_G F + \nu_F G)$, where $\nu_F(v) = 2\pi c_*\int_{\mathbb{R}^3} |v-v_*| F(v_*)\,dv_*$ (since $\int_{\mathbb{S}^2} |(v-v_*)\cdot\omega|\,d\omega = 2\pi|v-v_*|$).

On the other hand, Deng--Hani--Ma~\cite[Definition~1.4, eq.~(1.15)]{DHM2025} use the hard-sphere collision operator
\[
Q_{\mathrm{DHM}}(n,n)(v) = \int_{\mathbb{R}^3\times\mathbb{S}^2} \bigl((v-v_*)\cdot\omega\bigr)_+\,\bigl(n' n_*' - n n_*\bigr)\,d\omega\,dv_*.
\]
Since $(v',v_*')$ is invariant under the antipodal reflection $\omega\mapsto -\omega$ and $a_+ + (-a)_+ = |a|$ for all $a\in\mathbb{R}$, symmetrizing the $\mathbb{S}^2$ integral gives
\[
Q_{\mathrm{DHM}}(n,n)(v) = \frac{1}{2}\int_{\mathbb{R}^3\times\mathbb{S}^2} |(v-v_*)\cdot\omega|\,\bigl(n' n_*' - n n_*\bigr)\,d\omega\,dv_*.
\]
Setting $c_* := 1/2$ in~\cite[eq.~(2.2)]{CK2026} yields~\eqref{eq:Q-def} and enforces $Q(F,F) \equiv Q_{\mathrm{DHM}}(F,F)$ identically as in~\eqref{eq:Q-match}, with collision frequency
\begin{equation}\label{eq:nu-def}
\nu_F(v) := \pi\int_{\mathbb{R}^3} |v-v_*|\,F(v_*)\,dv_*, \qquad \nu(v) := \nu_\mu(v) = \pi\int_{\mathbb{R}^3} |v-v_*|\,\mu(v_*)\,dv_*.
\end{equation}
We fix $c_* = 1/2$ throughout the paper.

\paragraph{Exact Galilean boost reduction to $\bar u = 0$.}
Let $\bar U = (\bar\rho,\bar m,\bar E)^{\mathsf{T}}$ with $\bar\rho>0$, $\bar u = \bar m/\bar\rho\in\mathbb{R}$, $\bar\theta = (2\bar\rho\bar E-\bar m^2)/(3\bar\rho^2)>0$, and $\mu(v) = M_{\bar U}(v) = \bar\rho(2\pi\bar\theta)^{-3/2}e^{-|v-\bar u e_1|^2/(2\bar\theta)}$. Given any function $F^\varepsilon(t,x,v)$, define its Galilean-boosted counterpart
\begin{equation}\label{eq:galilean-boost}
\widetilde{F}^\varepsilon(t,\tilde x,\tilde v) := F^\varepsilon(t,\tilde x + \bar u t,\tilde v + \bar u e_1), \qquad \tilde x = x - \bar u t,\quad \tilde v = v - \bar u e_1.
\end{equation}
Then $(\partial_t + \tilde v_1\partial_{\tilde x})\widetilde{F}^\varepsilon(t,\tilde x,\tilde v) = (\partial_t + v_1\partial_x)F^\varepsilon(t,x,v)$, and because $(v-v_*)\cdot\omega = (\tilde v-\tilde v_*)\cdot\omega$ and $v' - \bar u e_1 = \tilde v'$, $v_*' - \bar u e_1 = \tilde v_*'$, we have $Q(\widetilde{F}^\varepsilon,\widetilde{G}^\varepsilon)(\tilde v) = Q(F^\varepsilon,G^\varepsilon)(v)$ identically. In particular:
\begin{enumerate}
\item $\widetilde{F}^\varepsilon$ solves~\eqref{eq:boltz} (in mild and distributional senses) if and only if $F^\varepsilon$ does, with boosted reference Maxwellian $\tilde\mu(\tilde v) := \mu(\tilde v + \bar u e_1) = \bar\rho(2\pi\bar\theta)^{-3/2} e^{-|\tilde v|^2/(2\bar\theta)}$ of zero bulk velocity, and identical initial support $\operatorname{supp}_{\tilde x}(\widetilde{F}^\varepsilon(0)-\tilde\mu) = \operatorname{supp}_x(F^\varepsilon(0)-\mu)$.
\item Separate transverse evenness in $v_2$ and in $v_3$ is preserved identically, since $\bar u e_1$ has vanishing transverse components.
\item The collision frequency $\nu(v) = \tilde\nu(\tilde v)$ together with the Hilbert spaces $H = L^2(\mu^{-1}dv)$, $V = L^2(\nu\mu^{-1}dv)$, and $V' = L^2(\nu^{-1}\mu^{-1}dv)$ are \emph{isometrically invariant} under~\eqref{eq:galilean-boost}. By contrast, the auxiliary Chen--Kim space $H_{3\varrho/2} = L^2(e^{3\varrho|v|^2}\mu(v)^{-1}dv)$ carries an unshifted extra exponential $e^{3\varrho|v|^2}$ and is \emph{not} boost-isometric when $\bar u\neq 0$. Whenever~\cite[Theorem~2.1]{CK2026} is invoked at general $\bar u\in\mathbb{R}$, we first apply its laboratory-frame $H_{3\varrho/2}$ bound to control the laboratory $H$- and $V$-norms, noting $\|g\|_H\le\|g\|_{H_{3\varrho/2}}$ and $\|g\|_V\le C_{\varrho,\bar U}\|g\|_{H_{3\varrho/2}}$ (since $\nu(v)\le C_{\bar U}\langle v\rangle\le C_{\varrho,\bar U}e^{3\varrho|v|^2}$), and then transfer the boost-invariant $H$- and $V$-norms to the rest frame $\bar u = 0$.
\item For any exponent $q\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$ with $\beta := q - \frac{1}{4\bar\theta}\in(0,\frac{1}{4\bar\theta})$, the shifted Gaussian weight
\begin{equation}\label{eq:wqu-def}
w_{q,\bar u}(v) := e^{q|v-\bar u e_1|^2} = \bar\rho^{1/2}(2\pi\bar\theta)^{-3/4}\,e^{\beta|v-\bar u e_1|^2}\,\mu(v)^{-1/2}
\end{equation}
satisfies $w_{q,\bar u}(v) = w_q(\tilde v)$ (where $w_q(\tilde v) := e^{q|\tilde v|^2}$) and is strictly multiplicative under collisions by conservation of momentum and kinetic energy:
\begin{equation}\label{eq:wq-inv}
w_{q,\bar u}(v')\,w_{q,\bar u}(v_*') = w_{q,\bar u}(v)\,w_{q,\bar u}(v_*),
\end{equation}
since $|v'-\bar u e_1|^2 + |v_*'-\bar u e_1|^2 = |v'|^2 + |v_*'|^2 - 2\bar u(v_1'+v_{*,1}') + 2\bar u^2 = |v-\bar u e_1|^2 + |v_*-\bar u e_1|^2$.
\item Moreover, for every $q'\in(0,q)$ and every $q''\in(q,\frac{1}{2\bar\theta})$, Young's inequality gives
\begin{equation}\label{eq:wq-equiv}
c_{q',q,\bar u}\,e^{q'|v|^2} \le w_{q,\bar u}(v) \le C_{q,q'',\bar u}\,e^{q''|v|^2} \qquad \forall v\in\mathbb{R}^3,
\end{equation}
and similarly
\[
c\,e^{(\frac{1}{4\bar\theta}+\beta_1)|v-\bar u e_1|^2} \le e^{\beta|v|^2}\mu(v)^{-1/2} \le C\,e^{(\frac{1}{4\bar\theta}+\beta_2)|v-\bar u e_1|^2}
\]
whenever $0<\beta_1<\beta<\beta_2<\frac{1}{4\bar\theta}$. In particular, taking $q' = 2\beta_{\mathrm{DHM}} = \frac{1}{4\bar\theta} < q$ (or any intermediate unshifted exponent $q'\in(\frac{1}{4\bar\theta},q)$) always controls the unshifted Gaussian weight $e^{q'|v|^2}$ via $w_{q,\bar u}(v)$, and conversely any bound in the boost-invariant norms $H, V, w_q$ at $\bar u = 0$ transfers directly to arbitrary $\bar u\in\mathbb{R}$ via~\eqref{eq:galilean-boost}.
\end{enumerate}

\subsection{The Two Results Used}\label{subsec:recalled}

For clarity of attribution and exact hypothesis verification, we record the two external results on which this paper rests.

\paragraph{Input 1: Long-time Boltzmann--Grad limit on $\mathbb{T}^3$ (Deng--Hani--Ma~\cite{DHM2025}).}
Under Definitions~1.1, 1.3, and~1.4 of~\cite{DHM2025} in dimension $d=3$, fix $\beta_{\mathrm{DHM}}>0$ and let $(\alpha,A,\tilde t_{\mathrm{fin}})$ satisfy~\eqref{eq:dhm-window-intro} (namely, $\max(1,\alpha)\max(1,A)\max(1,\tilde t_{\mathrm{fin}})\ll (\log|\log\varepsilon_{\mathrm{HS}}|)^{1/2}$, with implicit constant depending only on $\beta_{\mathrm{DHM}}$). Let $n_0\ge 0$ on $\mathbb{T}^3\times\mathbb{R}^3$ satisfy $\int_{\mathbb{T}^3\times\mathbb{R}^3} n_0 = 1$, and suppose the Boltzmann equation $(\partial_{\tilde t} + v\cdot\nabla_{\tilde x})n = \alpha Q_{\mathrm{DHM}}(n,n)$ admits a nonnegative solution $n$ on $[0,\tilde t_{\mathrm{fin}}]\times\mathbb{T}^3\times\mathbb{R}^3$ satisfying
\begin{equation}\label{eq:dhm-hyp}
\sup_{\tilde t\in[0,\tilde t_{\mathrm{fin}}]} \bigl\|e^{2\beta_{\mathrm{DHM}}|v|^2} n(\tilde t)\bigr\|_{L^\infty(\mathbb{T}^3\times\mathbb{R}^3)} \le A, \qquad \bigl\|e^{2\beta_{\mathrm{DHM}}|v|^2} \nabla_{\tilde x} n_0\bigr\|_{L^\infty(\mathbb{T}^3\times\mathbb{R}^3)} \le A.
\end{equation}
Then~\cite[Theorem~1, eq.~(1.18)]{DHM2025} guarantees an absolute constant $\theta\in(0,1]$ (for $d=3$, replacing $\theta$ by $\min(\theta,1)$ if necessary) such that for all sufficiently small $\varepsilon_{\mathrm{HS}}>0$, uniformly in $\tilde t\in[0,\tilde t_{\mathrm{fin}}]$ and $1\le s\le |\log\varepsilon_{\mathrm{HS}}|$, the rescaled $s$-particle correlation functions $\tilde f_s$ of the grand canonical hard-sphere system obey
\begin{equation}\label{eq:dhm-L1}
\Bigl\|\tilde f_s(\tilde t,\cdot) - n(\tilde t)^{\otimes s}\mathbf{1}_{\mathcal{D}_s}\Bigr\|_{L^1(\mathbb{T}^{3s}\times\mathbb{R}^{3s})} \le \varepsilon_{\mathrm{HS}}^\theta.
\end{equation}

\paragraph{Input 2: Global whole-line small-BV hydrodynamic limit and entropy production (Chen--Kim~\cite{CK2026}).}
Fix $\bar U$ with $\bar\rho,\bar\theta>0$, $c_*=1/2$, small velocity exponent $\varrho>0$ (chosen as in~\cite[\S3.1]{CK2026} so that $\langle v\rangle^2 e^{2\varrho|v|^2} D^m M_U$ is bounded in $H$ for $0\le m\le 4$ on a small ball about $\bar U$, decreasing $\varrho$ if necessary so that $4\varrho < \frac{1}{4\bar\theta}$), and $\phi\in C_c^\infty(\mathbb{R})$ nonnegative with $\operatorname{supp}\phi\subset[-1,1]$ and $\int_{\mathbb{R}}\phi = 1$. Following~\cite[eq.~(2.6)]{CK2026}, a \emph{mild solution} $F^\varepsilon\ge 0$ of~\eqref{eq:boltz} on an interval $I\subset[0,\infty)$ is a nonnegative measurable function satisfying, at each $t\in I$ and for a.e.\ $(x,v)$,
\begin{equation}\label{eq:mild-std}
F^\varepsilon(t,x,v) = F^\varepsilon(0,x-t v_1,v) + \frac{1}{\varepsilon}\int_0^t Q(F^\varepsilon,F^\varepsilon)\bigl(s,x-(t-s)v_1,v\bigr)\,ds.
\end{equation}
For intermediate Banach fixed points constructed before establishing nonnegativity (such as $\widetilde{F}=\mu+h$ in Proposition~\ref{prop:noneq-gauss} and the periodic defect iterates in Section~\ref{sec:periodic}), we call a not-necessarily-nonnegative measurable function satisfying~\eqref{eq:mild-std} (or its restarted form~\eqref{eq:mild-restart}) at each $t\in I$ and for a.e.\ $(x,v)$ a \emph{signed integral solution} of~\eqref{eq:boltz}. We import the following results from~\cite{CK2026}:
\begin{enumerate}
\item \emph{Global non-equilibrium evolution (\cite[Theorem~2.1]{CK2026}):} For any $F_0\ge 0$ even in $v_2$ and in $v_3$ separately with $U_0 := \mathcal{M} F_0$ (so $g_0 := F_0 - M_{U_0}$ satisfies $\mathcal{M} g_0 = 0$) and $\|F_0-\mu\|_{L^\infty_x H_{3\varrho/2}} + \mathrm{TV}_x(F_0;H_{3\varrho/2})\le\delta$ ($\delta$ small) and $\varepsilon\in(0,1]$, \eqref{eq:boltz} with initial trace $F_0$ admits a global nonnegative mild solution $G^\varepsilon = G^\varepsilon[F_0]$ with $\sup_{t\ge 0}\|G^\varepsilon(t)-\mu\|_{L^\infty_x H_{3\varrho/2}}\le C_0\delta$, unique among distributional solutions with trace $F_0$ and sufficiently small $\|G^\varepsilon-\mu\|_{L^\infty_{t,x} H_{3\varrho/2}}$. Moreover, the homogeneous initial-layer relaxation $\partial_s f_\ell = Q(f_\ell,f_\ell)$, $f_\ell(0)=F_0^\ell := \phi_\ell * F_0$ ($\ell\ge 0$, with $F_0^0 := F_0$), has microscopic part $K_\ell := f_\ell - M_{\mathcal{M} F_0^\ell}$ obeying $\mathcal{M} K_\ell = 0$ and $\|K_\ell(s,x)\|_{H_{3\varrho/2}}\le C e^{-cs}\|F_0^\ell(x) - M_{\mathcal{M} F_0^\ell(x)}\|_{H_{3\varrho/2}}$.
\item \emph{Euler semigroup and hydrodynamic limit (\cite[Theorem~2.2, Proposition~15.2]{CK2026}):} There exists a unique small-BV compressible Euler entropy semigroup $K_t U_0$ on $\mathbb{R}$ with finite propagation speed $\Lambda_\delta = |\bar u| + \bar c + C_{\mathrm{CK}}\delta$ satisfying the Lipschitz stability estimate $\|K_t U_0 - K_t \widetilde{U}_0\|_{L^1(I(t))}\le C\|U_0 - \widetilde{U}_0\|_{L^1(I)}$. For $G^\varepsilon = G^\varepsilon[F_0]$ as above (with $U_0 = \mathcal{M} F_0$) and every $t\ge 0$,
\begin{equation}\label{eq:ck-quant-limit}
\bigl\|G^\varepsilon(t) - K_0(t/\varepsilon) - M_{K_t U_0}\bigr\|_{L^1_x H} \le C\min\{t,t^{3/4}\varepsilon^{1/4}\}\,\mathrm{TV}_x(U_0) + C\min\{t,\varepsilon\}\,\mathrm{TV}_x(F_0;H_{3\varrho/2}).
\end{equation}
For averaged non-equilibrium data $F_0^\ell = \phi_\ell * F_0$ ($\ell>0$), \cite[\S2.6, eq.~(2.44)]{CK2026} bounds $\|G_\ell^\varepsilon(t) - K_\ell(t/\varepsilon) - M_{K_t U_0}\|_{L^1_x H}$ by the right-hand side of~\eqref{eq:ck-quant-limit} plus $C\ell\,\mathrm{TV}_x(U_0)$; replacing $K_\ell(t/\varepsilon)$ by $K_0(t/\varepsilon)$ adds at most $C\ell e^{-ct/\varepsilon}\mathrm{TV}_x(F_0;H_{3\varrho/2})$.
\item \emph{Prepared Maxwellian data and global pointwise Gaussian bounds (\cite[Supplementary Theorem~2.5 and Theorem~10.3]{CK2026}):} Fix $\ell_0>0$ and $\beta\in(0,\frac{1}{4\bar\theta})$. For sufficiently small $\delta>0$ (depending on $\bar U,\phi,\ell_0,\beta$), $D_0(U_0)\le\delta$, $\varepsilon\in(0,1]$, and $\ell\ge\ell_0\varepsilon$, the prepared trace $F^\varepsilon(0,x,v) = M_{(\phi_\ell * U_0)(x)}(v)$ generates a unique global nonnegative mild solution $F_\ell^\varepsilon[U_0]$ in the Gaussian class satisfying
\begin{equation}\label{eq:ck-thm10-3}
\sup_{t\ge 0} \bigl\|e^{\beta|v|^2}\mu^{-1/2}\bigl(F_\ell^\varepsilon[U_0](t) - \mu\bigr)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le C_\beta D_0(U_0),
\end{equation}
together with $\sup_{0\le t\le T}\|F_\ell^\varepsilon[U_0](t) - M_{K_t U_0}\|_{L^1_x H} \le C(\omega_T(\varepsilon)+\ell)\mathrm{TV}_x(U_0)$ (where $\omega_T(\varepsilon) := \min\{T,T^{3/4}\varepsilon^{1/4}\}$).
\item \emph{Entropy production, Rankine--Hugoniot shock law, initial-layer separation, smooth shock onset, and mass paths (\cite[Theorem~2.3, Theorems~17.4, 18.2, 19.1, 20.1, 21.1, 21.2, and Corollaries~19.7, 20.2]{CK2026}):} Under~\cite[Theorem~2.3(i)]{CK2026}, assuming $g_0 = F_0 - M_{U_0}\in L^2_x H_{3\varrho/2}$ (automatic for our compactly supported perturbations of $\mu$), the collision dissipation $\varepsilon^{-1}D_H(G^\varepsilon)\,dx\,dt$ converges weakly on $[0,T]\times\mathbb{R}$ against all bounded continuous tests to $H_0(x)\,dx\,\delta_0(dt) + \mathcal{P}$; by the continuation of Theorem~2.3 on~\cite[p.~13]{CK2026} and~\cite[Corollary~19.7]{CK2026}, the same weak convergence holds for the averaged nonnegative traces $\phi_\ell * F_0$ and $M_{\phi_\ell * U_0} + \phi_\ell * g_0$ as $\varepsilon,\ell\to 0$ independently (while~\cite[Theorem~19.1]{CK2026} provides the quantitative separated-layer estimate when in addition $g_0\in L^1_x H_{3\varrho/2}$ and $\ell\ge\ell_0\varepsilon$). By~\cite[Theorems~18.2, 21.1, and~21.2]{CK2026}, $\mathcal{P}$ obeys the exact Rankine--Hugoniot shock law~\eqref{eq:rh-cubic} (with cubic leading behavior), the whole-line Lagrangian mass-path jump formula, and whole-line kinetic mass-interval recovery. For prepared data $F_\ell^\varepsilon[U_0]$ ($\ell\ge\ell_0\varepsilon$), \cite[Theorem~17.4, eq.~(17.10)]{CK2026} gives quantitative convergence on $[s,t]\times\mathbb{R}$ against bounded Lipschitz tests $\chi$ with error $C\bigl(\|\chi\|_\infty + (t-s)\operatorname{Lip}(\chi)\bigr)(\omega_T(\varepsilon)+\ell)\mathrm{TV}_x(U_0)^2$, and establishes that $\mathcal{P}$ charges no time slice. For the smooth compressive constant-temperature profiles $M_{U_0^{a,r_{\mathrm{phys}}}}$ of~\cite[eq.~(20.1)]{CK2026} (at $\bar u = 0$, with amplitude $0<a<a_0$, profile half-length $L_0$, physical smoothing length $0<r_{\mathrm{phys}}<L_0/4$, and horizon $C_0 r_{\mathrm{phys}}/a \le T < L_0/(2\Lambda_{\mathrm{Eu}})$), \cite[Theorem~20.1 and Corollary~20.2]{CK2026} give exact zero initial microscopic part and collision dissipation ($\ell=0$), zero limiting production on $[0,c_1 r_{\mathrm{phys}}/a]$, and the strictly positive cubic integral lower bound $\mathcal{P}^{a,r_{\mathrm{phys}}}([T/2,T]\times\mathbb{R})\ge c_2 T a^3$.
\end{enumerate}

\begin{remark}[Why~\cite{CK2026} Proposition~15.2 and Theorem~10.3 do not suffice directly]\label{rem:ck-gap}
In~\cite[Proposition~15.2, eq.~(15.11)]{CK2026}, an interior agreement estimate on a shrinking interval (at speed near the Euler sound speed, which also yields exterior decay by localization) is proved in $L^2_x H$ (and $L^1_x H$) for prepared solutions at $\ell=\varepsilon$. Transferring to periodic boxes $\mathbb{T}^1_L$ and $\mathbb{T}^1$ while preserving the pointwise Gaussian hypothesis~\eqref{eq:dhm-hyp} of~\cite{DHM2025} requires exterior decay outside the kinetic comparison cone $|x_1| > R_0 + \Lambda t$ and interior-cone localization in the \emph{pointwise Gaussian norm} $L^\infty_{x,v}(w_{q,\bar u})$, and covering general non-equilibrium data requires upgrading~\cite[Theorem~2.1]{CK2026} from $L^\infty_{t,x} H_{3\varrho/2}$ to $L^\infty_{t,x,v}(w_{q,\bar u})$. Both gaps are closed in Sections~\ref{subsec:carleman} and~\ref{sec:decay} (with the weighted kinetic estimates proved in Appendix~\ref{app:carleman}).
\end{remark}

\subsection{Weighted Carleman--Grad, Bilinear, and Uniqueness Estimates}\label{subsec:carleman}

Throughout this subsection we reduce to $\bar u = 0$ via~\eqref{eq:galilean-boost}, so
\[
\mu(v) = \bar\rho(2\pi\bar\theta)^{-3/2}e^{-|v|^2/(2\bar\theta)} \qquad\text{and}\qquad w_q(v) = e^{q|v|^2}.
\]
Linearizing $Q(\mu+g,\mu+g) = 2Q(\mu,g) + Q(g,g)$ yields
\begin{equation}\label{eq:lin-decomp}
2Q(\mu,g) = -\nu g + K_\mu g, \qquad K_\mu g := 2Q^+(\mu,g) - \nu_g\,\mu,
\end{equation}
where $\nu$ and $\nu_g$ are given by~\eqref{eq:nu-def}.

To keep the main narrative focused on the periodic bridge, we state the five weighted kinetic estimates needed in Sections~\ref{sec:decay} and~\ref{sec:periodic} here and give their complete proofs in Appendix~\ref{app:carleman}.

\begin{lemma}[Collision frequency bounds]\label{lem:nu-bounds}
At $\bar u = 0$, the collision frequency $\nu(v) = \pi\int_{\mathbb{R}^3}|v-v_*|\mu(v_*)\,dv_*$ satisfies
\begin{equation}\label{eq:nu-bounds}
\nu_0\langle v\rangle \le \nu(v) \le \nu_1\langle v\rangle \qquad \forall v\in\mathbb{R}^3,
\end{equation}
with explicit constants
\[
\nu_0 := \frac{\pi}{2}\bar\rho\min\!\left(1,\; 2\sqrt{\frac{2\bar\theta}{\pi}}\right) > 0, \qquad \nu_1 := \pi\bar\rho\left(1 + 2\sqrt{\frac{2\bar\theta}{\pi}}\right).
\]
\end{lemma}

At general bulk velocity $\bar u\in\mathbb{R}$, boost invariance $\nu(v) = \tilde\nu(v-\bar u e_1)$ immediately gives $\nu_0\langle v-\bar u e_1\rangle \le \nu(v) \le \nu_1\langle v-\bar u e_1\rangle$ and hence $|v_1| \le (1+|\bar u|)\langle v-\bar u e_1\rangle \le \nu_0^{-1}(1+|\bar u|)\nu(v)$ for all $v\in\mathbb{R}^3$.

\begin{lemma}[Weighted Carleman--Grad bounds for $K_\mu$]\label{lem:carleman-K}
Fix $\bar u = 0$ and any exponent $q\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$, and write $\beta := q - \frac{1}{4\bar\theta}\in(0,\frac{1}{4\bar\theta})$ and $c_q := \frac{1}{2\bar\theta} - q = \frac{1}{4\bar\theta} - \beta > 0$. There exist constants $C_K, C_K', C_q > 0$ depending only on $\bar\rho,\bar\theta,q$ (and $C_{q,K}>0$ depending also on $K\ge 1$) such that for every measurable $g:\mathbb{R}^3\to\mathbb{R}$ for which the corresponding right-hand side is finite:
\begin{enumerate}
\item[\textup{(i)}] \emph{Weighted Carleman integral bound:}
\begin{equation}\label{eq:carleman-int}
w_q(v)\bigl|2Q^+(\mu,g)(v)\bigr| \le \frac{\pi\bar\rho}{(2\pi\bar\theta)^{3/2}c_q}\int_{\mathbb{R}^3} \frac{e^{-\frac{c_q}{2}|v-\zeta|^2}}{|v-\zeta|}\,w_q(\zeta)\,|g(\zeta)|\,d\zeta \qquad \forall v\in\mathbb{R}^3.
\end{equation}
The same inequality holds with $w_q$ replaced by $\mu^{-1/2}$ (corresponding to $q = \frac{1}{4\bar\theta}$, $c_q = \frac{1}{4\bar\theta}$).
\item[\textup{(ii)}] \emph{Pointwise decay bound:}
\begin{equation}\label{eq:K-decay}
w_q(v)\Bigl(\bigl|2Q^+(\mu,g)(v)\bigr| + \bigl|K_\mu g(v)\bigr|\Bigr) \le C_K\,\langle v\rangle^{-1}\,\|w_q g\|_{L^\infty_v} \qquad \forall v\in\mathbb{R}^3.
\end{equation}
\item[\textup{(iii)}] \emph{Split Carleman bound (all $q\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$):} For every $K\ge 1$,
\begin{equation}\label{eq:K-split}
\bigl\|\nu^{-1} w_q K_\mu g\bigr\|_{L^\infty_v} \le C_{q,K}\,\|g\|_H + C_K'\,K^{-2}\,\|w_q g\|_{L^\infty_v}.
\end{equation}
\item[\textup{(iv)}] \emph{Direct one-step $H_{3\varrho/2}\to L^\infty_q$ upgrade (when $\beta\le\frac{3\varrho}{2}$):} If $0 < \beta \le \min(\frac{3\varrho}{2}, \frac{1}{4\bar\theta})$ (with $\beta < \frac{1}{4\bar\theta}$), then
\begin{equation}\label{eq:K-onestep}
\bigl\|w_q K_\mu g\bigr\|_{L^\infty_v} \le C_q\,\|g\|_{H_{3\varrho/2}}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{lemma}[Quadratic Gaussian and bilinear $V'$ collision bounds]\label{lem:Q-bounds}
At $\bar u = 0$, for every $q\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$ there exists $C_Q = C_Q(\bar\rho,\bar\theta,q) > 0$, and there exists $C_V = C_V(\bar\rho,\bar\theta) > 0$, such that for all measurable functions $g_1,g_2,f,g:\mathbb{R}^3\to\mathbb{R}$ for which the respective right-hand sides are finite, the inequalities~\eqref{eq:Q-gauss-pm}--\eqref{eq:Q-gauss} hold for a.e.\ $v\in\mathbb{R}^3$ and~\eqref{eq:Q-Vprime} holds:
\begin{align}
w_q(v)\bigl|Q^\pm(g_1,g_2)(v)\bigr| &\le \frac{1}{2}C_Q\,\nu(v)\,\|w_q g_1\|_{L^\infty_v}\,\|w_q g_2\|_{L^\infty_v}, \label{eq:Q-gauss-pm}\\
w_q(v)\bigl|Q(g_1,g_2)(v)\bigr| &\le C_Q\,\nu(v)\,\|w_q g_1\|_{L^\infty_v}\,\|w_q g_2\|_{L^\infty_v}, \label{eq:Q-gauss}\\
\bigl\|Q^\pm(f,g)\bigr\|_{V'} &\le C_V\bigl(\|f\|_V\|g\|_H + \|f\|_H\|g\|_V\bigr), \label{eq:Q-Vprime}
\end{align}
Moreover, $|\nu_{g_1}(v)| \le \frac{1}{2}C_Q\,\nu(v)\,\|w_q g_1\|_{L^\infty_v}$ for all $v\in\mathbb{R}^3$.
\end{lemma}

\begin{lemma}[Exponential integral equivalence and restart]\label{lem:mild-equiv}
Let $\bar u = 0$, $q\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$, and $0\le t_0 < t_1 < \infty$. Suppose $F = \mu + g$ satisfies $w_q g\in L^\infty([t_0,t_1]\times\mathbb{R}\times\mathbb{R}^3)$ (not necessarily nonnegative). Then $F$ is a signed integral solution of~\eqref{eq:boltz} on $[t_0,t_1]$, i.e., satisfies
\begin{equation}\label{eq:mild-restart}
F(t,x,v) = F(t_0,x-(t-t_0)v_1,v) + \frac{1}{\varepsilon}\int_{t_0}^t Q(F,F)\bigl(s,x-(t-s)v_1,v\bigr)\,ds
\end{equation}
at each $t\in[t_0,t_1]$ and for a.e.\ $(x,v)$, if and only if $g$ satisfies the exponential (Duhamel) integral equation
\begin{equation}\label{eq:mild-exp}
g(t,x,v) = e^{-\frac{\nu(v)(t-t_0)}{\varepsilon}} g\bigl(t_0,x-(t-t_0)v_1,v\bigr) + \frac{1}{\varepsilon}\int_{t_0}^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}}\bigl(K_\mu g + Q(g,g)\bigr)\bigl(s,x-(t-s)v_1,v\bigr)\,ds
\end{equation}
at each $t\in[t_0,t_1]$ and for a.e.\ $(x,v)$. Moreover, any signed integral (in particular, mild) solution on $[0,T]$ satisfying~\eqref{eq:mild-std} with $Q(F,F)\in L^\infty([0,T]\times\mathbb{R};L^1_v)$ (in particular, any solution with $F-\mu\in L^\infty_{t,x} V$) automatically satisfies~\eqref{eq:mild-restart} on every subinterval $[t_0,t_1]\subset[0,T]$.
\end{lemma}

We conclude Section~\ref{sec:prelim} with a self-contained finite-horizon uniqueness lemma for signed integral (and hence mild) solutions in $L^\infty_{t,x} V$ (and thus in every weighted Hilbert space $L^\infty_{t,x} H_{\tilde\beta}$, $\tilde\beta>0$), closely related to the spatially weighted energy arguments of~\cite[Lemmas~3.3--3.4 and Proposition~12.2]{CK2026} but adapted here to signed integral solutions without requiring $H_{3\varrho/2}$ regularity or nonnegativity, which bridges $L^\infty_{t,x} H_{3\varrho/2}$ and $L^\infty_{t,x,v}(w_q)$ in Section~\ref{sec:decay}.

\begin{lemma}[Finite-horizon uniqueness of signed integral solutions in $L^\infty_{t,x} V$]\label{lem:V-unique}
There exists $\eta_0 = \eta_0(\bar U) > 0$ (independent of $\varepsilon\in(0,1]$ and $T>0$) with the following property. Let $0\le t_0 < t_1 < \infty$ and let $F_1,F_2$ be two signed integral (in particular, mild) solutions of~\eqref{eq:boltz} on $[t_0,t_1]\times\mathbb{R}\times\mathbb{R}^3$ satisfying~\eqref{eq:mild-restart} with the same initial trace $F_1(t_0) = F_2(t_0)$ and
\begin{equation}\label{eq:V-small}
\|F_i - \mu\|_{L^\infty([t_0,t_1]\times\mathbb{R}; V)} \le \eta_0 \qquad (i=1,2).
\end{equation}
Then $F_1(t) = F_2(t)$ a.e.\ on $\mathbb{R}\times\mathbb{R}^3$ for every $t\in[t_0,t_1]$.
\end{lemma}

\section{Pointwise Gaussian Exterior Decay and Non-Equilibrium Upgrade}\label{sec:decay}

In this section, we prove the whole-line pointwise Gaussian bounds that feed into our periodic construction. Specifically, we establish exponential exterior decay outside a kinetic comparison cone (Lemma~\ref{lem:ext-decay}), interior-cone localization for differences of two solutions (Corollary~\ref{cor:int-cone}), and the global pointwise Gaussian bound for general non-equilibrium data (Proposition~\ref{prop:noneq-gauss}). Here $\|\cdot\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)}$, or $\|\cdot\|_{L^\infty_{x,v}}$, always denotes the essential supremum in $(x,v)$ at each fixed time $t$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth,height=0.70\textheight,keepaspectratio]{fig2_cone_gluing.pdf}
\caption{Geometry of the periodic Boltzmann bridge. Panel~(a): on a large slab $\mathbb{T}^1_L$, perturbations of $\mu$ decay like $e^{-\kappa(|x_1|-R_0-\Lambda t)_+/\varepsilon}$ outside the comparison cone $|x_1|\le R_0+\Lambda t$, leaving a positive separation gap $\Delta_L = L - 2R_0 - 2\Lambda T$ and an exponentially small cross-image overlap with adjacent periodic translates. Panel~(b): on the fixed unit torus $\mathbb{T}^1$, starting from the $(2M+1)$-period truncation on $[-M-\frac{1}{2}, M+\frac{1}{2}]$ (heavy bar at $t=0$) with $M_0 := M - \frac{3}{2}$, adjacent translates agree exponentially inside the shrinking interior cone $|x_1|\le M_0 - \Lambda t$, enabling smooth $1$-periodic gluing on $[0,1]$ and exponential agreement on $[-1,2]$.}
\label{fig:cone-gluing}
\end{figure}

\subsection{Pointwise Gaussian Exterior Decay and Interior-Cone Localization}\label{subsec:ext-decay}

We cannot bootstrap the exterior weight $e^{\Psi/\varepsilon}$ directly, because we do not yet know that the weighted norm is finite. Instead, we proceed in two steps. First, we freeze the background factor $A$ in $Q(A,g)$ and run a linear contraction in an exponentially discounted space $X_{\Psi,\gamma}([0,T])$ to establish finiteness. Second, we split the integral at the cone boundary $|x|=R_0+\Lambda_0 t$ to close the time-independent bound $2B_0$ (Figure~\ref{fig:cone-gluing}\textup{(a)}).

\begin{lemma}[Pointwise Gaussian exponential exterior decay]\label{lem:ext-decay}
Fix a constant background state $\bar U$ with $\bar\rho,\bar\theta>0$, $\bar u\in\mathbb{R}$, and an exponent $q\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$. Fix $\kappa$ and any kinetic comparison speeds $\Lambda_0,\Lambda$ satisfying
\begin{equation}\label{eq:kappa-Lambda-def}
\kappa := \frac{\nu_0}{2}, \qquad \Lambda_0 \ge \frac{4 C_K}{\kappa} = \frac{8 C_K}{\nu_0}, \qquad \Lambda \ge \Lambda_0 + |\bar u|,
\end{equation}
where $\nu_0$ and $C_K,C_Q$ are the constants of Lemmas~\ref{lem:nu-bounds}--\ref{lem:Q-bounds}. Suppose $\varepsilon\in(0,1]$, $R_0 > 0$, and $F^{\varepsilon,\mathbb{R}} = \mu + A$ is a global mild solution of~\eqref{eq:boltz} on $[0,\infty)\times\mathbb{R}\times\mathbb{R}^3$ such that
\begin{equation}\label{eq:ext-hyp}
\operatorname{supp}_x\bigl(A(0,\cdot,\cdot)\bigr) \subset [-R_0,R_0], \qquad B_0 := \sup_{t\ge 0} \bigl\|w_{q,\bar u}\,A(t)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le \frac{1}{8 C_Q}.
\end{equation}
Define the kinetic-comparison-cone exterior weights
\begin{equation}\label{eq:Psi-def}
\Psi_{\bar u}(t,x) := \kappa\bigl(|x - \bar u t| - R_0 - \Lambda_0 t\bigr)_+, \qquad \Psi(t,x) := \kappa\bigl(|x| - R_0 - \Lambda t\bigr)_+.
\end{equation}
Then $0\le \Psi(t,x)\le \Psi_{\bar u}(t,x)$ everywhere, and uniformly in $t\ge 0$ and $\varepsilon\in(0,1]$ (in essential supremum over $(x,v)$ at each $t$),
\begin{equation}\label{eq:ext-decay-bound}
\sup_{t\ge 0}\,\bigl\|e^{\Psi(t,\cdot)/\varepsilon}\,w_{q,\bar u}\,A(t)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le \sup_{t\ge 0}\,\bigl\|e^{\Psi_{\bar u}(t,\cdot)/\varepsilon}\,w_{q,\bar u}\,A(t)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le 2 B_0.
\end{equation}
In particular, the laboratory-frame bound with $\Psi(t,x) = \kappa(|x| - R_0 - \Lambda t)_+$ holds directly on the unshifted laboratory strip $|x|\le R_0 + \Lambda t$ for every $\bar u\in\mathbb{R}$.
\end{lemma}

\begin{proof}
Since $|x-\bar u t| \ge |x| - |\bar u|t$ and $\Lambda \ge \Lambda_0 + |\bar u|$, we have $|x-\bar u t| - R_0 - \Lambda_0 t \ge |x| - R_0 - \Lambda t$, so $0\le \Psi\le \Psi_{\bar u}$ holds everywhere and the first inequality in~\eqref{eq:ext-decay-bound} is immediate. Passing to the Galilean-boosted variables~\eqref{eq:galilean-boost}, we reduce without loss of generality to $\bar u = 0$, so $w_{q,\bar u} = w_q$ and $\Psi_{\bar u}(t,x) = \kappa(|x|-R_0-\Lambda_0 t)_+$, which we write simply as $\Psi(t,x)$ for the remainder of the proof.

Fix an arbitrary finite horizon $T>0$. By Lemma~\ref{lem:mild-equiv}, $A$ satisfies the exponential mild equation~\eqref{eq:mild-exp} on $[0,T]$ with initial trace $A_0 := A(0)$. To prove~\eqref{eq:ext-decay-bound} completely non-circularly, we first prove finiteness of the $\Psi$-weighted norm on $[0,T]$ by a frozen-$A$ linear contraction, and then close the time-independent bound $2 B_0$ by splitting at the cone boundary.

\emph{Step 1: Non-circular finiteness via frozen-$A$ contraction in $X_{\Psi,\gamma}([0,T])$.}
Freeze the globally bounded perturbation $A$ and consider the affine Duhamel operator
\begin{equation}\label{eq:frozen-T}
(\mathcal{T}g)(t,x,v) := e^{-\frac{\nu(v)t}{\varepsilon}} A_0(x-t v_1,v) + \frac{1}{\varepsilon}\int_0^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}}\bigl(K_\mu g + Q(A,g)\bigr)\bigl(s,x-(t-s)v_1,v\bigr)\,ds.
\end{equation}
Set $\gamma := 4 C_K > 0$, and for $\Theta\in\{\Psi, 0\}$ define the Banach space $X_{\Theta,\gamma}([0,T])$ of measurable functions $g$ on $[0,T]\times\mathbb{R}\times\mathbb{R}^3$ (modulo a.e.\ equality) with finite norm
\[
\|g\|_{\Theta,\gamma} := \operatorname*{ess\,sup}_{(t,x,v)\in[0,T]\times\mathbb{R}\times\mathbb{R}^3} e^{-\frac{\gamma t}{\varepsilon}}\,e^{\frac{\Theta(t,x)}{\varepsilon}}\,w_q(v)\,|g(t,x,v)|.
\]
Note that for every $(t,x)\in[0,T]\times\mathbb{R}$, every $s\in[0,t]$, and $y := x-(t-s)v_1$, the function $\Psi(t,x) = \kappa(|x|-R_0-\Lambda_0 t)_+$ is nonincreasing in $t$ and $\kappa$-Lipschitz in $x$, so
\begin{equation}\label{eq:Psi-lip}
\Psi(t,x) - \Psi(s,y) \le \Psi(s,x) - \Psi(s,y) \le \kappa|x-y| = \kappa|v_1|(t-s) \le \frac{1}{2}\nu(v)(t-s),
\end{equation}
where we used $\kappa = \nu_0/2$ and Lemma~\ref{lem:nu-bounds} ($\nu(v)\ge \nu_0\langle v\rangle \ge \nu_0|v_1|$). Trivially, \eqref{eq:Psi-lip} also holds when $\Psi$ is replaced by $\Theta \equiv 0$.

For the initial term in~\eqref{eq:frozen-T}, whenever $A_0(x-t v_1,v)\neq 0$ we have $|x-t v_1|\le R_0$ by~\eqref{eq:ext-hyp}, so $\Psi(0,x-t v_1) = 0$. Applying~\eqref{eq:Psi-lip} at $s=0$ yields $\Psi(t,x) - \nu(v)t \le -\frac{1}{2}\nu(v)t \le 0$, hence for all $t\in[0,T]$ and a.e.\ $(x,v)$,
\begin{equation}\label{eq:T-init-bound}
e^{-\frac{\gamma t}{\varepsilon}}\,e^{\frac{\Theta(t,x)}{\varepsilon}}\,e^{-\frac{\nu(v)t}{\varepsilon}}\,w_q(v)\,|A_0(x-t v_1,v)| \le \|w_q A_0\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le B_0.
\end{equation}

Next, let $g_1,g_2\in X_{\Theta,\gamma}([0,T])$ and put $h := g_1 - g_2$. By Fubini's theorem, for a.e.\ $(s,y)\in[0,T]\times\mathbb{R}$ we have both $\|w_q A(s,y,\cdot)\|_{L^\infty_v}\le B_0$ and $e^{-\gamma s/\varepsilon}e^{\Theta(s,y)/\varepsilon}\|w_q h(s,y,\cdot)\|_{L^\infty_v}\le \|h\|_{\Theta,\gamma}$. Since $K_\mu$ and $Q$ act locally in $(s,y)$, Lemmas~\ref{lem:carleman-K}(ii) and~\ref{lem:Q-bounds} eq.~\eqref{eq:Q-gauss} therefore supply a single Lebesgue null set $N\subset[0,T]\times\mathbb{R}\times\mathbb{R}^3$ such that, for every $(s,y,v)\notin N$,
\begin{equation}\label{eq:frozen-integrand}
w_q(v)\bigl|\bigl(K_\mu h + Q(A,h)\bigr)(s,y,v)\bigr| \le \bigl(C_K\langle v\rangle^{-1} + C_Q B_0\nu(v)\bigr)\,e^{\frac{\gamma s}{\varepsilon}}\,e^{-\frac{\Theta(s,y)}{\varepsilon}}\,\|h\|_{\Theta,\gamma}.
\end{equation}
For each fixed $t\in[0,T]$, the shear $(s,x,v)\mapsto(s,x-(t-s)v_1,v)$ is volume-preserving on $[0,t]\times\mathbb{R}\times\mathbb{R}^3$, so the preimage of $N$ has measure zero and Fubini's theorem ensures that $(s,x-(t-s)v_1,v)\notin N$ for a.e.\ $s\in[0,t]$, for a.e.\ $(x,v)\in\mathbb{R}\times\mathbb{R}^3$. Combining~\eqref{eq:Psi-lip} and~\eqref{eq:frozen-integrand} therefore gives, for each $t\in[0,T]$ and a.e.\ $(x,v)$,
\begin{align}
e^{-\frac{\gamma t}{\varepsilon}}\,e^{\frac{\Theta(t,x)}{\varepsilon}}\,w_q(v)\,\bigl|(\mathcal{T}g_1 - \mathcal{T}g_2)(t,x,v)\bigr|
&\le \frac{1}{\varepsilon}\int_0^t e^{-\frac{(\frac{1}{2}\nu(v)+\gamma)(t-s)}{\varepsilon}}\bigl(C_K + C_Q B_0\nu(v)\bigr)\,ds\,\|h\|_{\Theta,\gamma} \notag\\
&\le \left(\frac{C_K}{\frac{1}{2}\nu(v)+\gamma} + \frac{C_Q B_0\nu(v)}{\frac{1}{2}\nu(v)+\gamma}\right)\|h\|_{\Theta,\gamma} \notag\\
&\le \left(\frac{C_K}{\gamma} + 2 C_Q B_0\right)\|h\|_{\Theta,\gamma} \le \frac{1}{2}\|h\|_{\Theta,\gamma}, \label{eq:T-contraction}
\end{align}
where the last inequality uses $\gamma = 4 C_K$ and $B_0 \le (8 C_Q)^{-1}$.

By~\eqref{eq:T-init-bound} and~\eqref{eq:T-contraction}, $\mathcal{T}$ is a strict contraction (Lipschitz constant $\le 1/2$) on $X_{\Psi,\gamma}([0,T])$, and also on $X_{0,\gamma}([0,T])$. Let $g^*\in X_{\Psi,\gamma}([0,T])$ be its unique fixed point in $X_{\Psi,\gamma}([0,T])$. Since $\Psi\ge 0$, we have the continuous inclusion $X_{\Psi,\gamma}([0,T])\subset X_{0,\gamma}([0,T])$. Meanwhile $A\in X_{0,\gamma}([0,T])$ (as $\|A\|_{0,\gamma}\le B_0$) and $A = \mathcal{T}A$ by~\eqref{eq:mild-exp}. By uniqueness of the fixed point of $\mathcal{T}$ in $X_{0,\gamma}([0,T])$, we conclude $A = g^* \in X_{\Psi,\gamma}([0,T])$. In particular,
\begin{equation}\label{eq:Mpsi-finite}
M_\Psi(T) := \operatorname*{ess\,sup}_{(t,x,v)\in[0,T]\times\mathbb{R}\times\mathbb{R}^3} e^{\frac{\Psi(t,x)}{\varepsilon}}\,w_q(v)\,|A(t,x,v)| \le e^{\frac{\gamma T}{\varepsilon}}\|A\|_{\Psi,\gamma} < \infty.
\end{equation}

\emph{Step 2: Cone-split closure of the time-independent bound $M_\Psi(T)\le 2 B_0$.}
We now evaluate $e^{\Psi(t,x)/\varepsilon}w_q(v)|A(t,x,v)|$ at every $t\in[0,T]$ and a.e.\ $(x,v)\in\mathbb{R}\times\mathbb{R}^3$, splitting at the cone boundary $|x| = R_0 + \Lambda_0 t$:
\begin{itemize}
\item \emph{Case 1: Inside or on the cone ($|x|\le R_0 + \Lambda_0 t$).} Here $\Psi(t,x) = 0$, so directly by~\eqref{eq:ext-hyp},
\[
e^{\frac{\Psi(t,x)}{\varepsilon}}\,w_q(v)\,|A(t,x,v)| = w_q(v)\,|A(t,x,v)| \le B_0.
\]
(Note that this includes the edge case $t=0$, $|x|\le R_0$, while for $t=0$, $|x|>R_0$ we have $A_0(x,v)=0$.)
\item \emph{Case 2: Strictly outside the cone ($|x| > R_0 + \Lambda_0 t$).} Here $\Psi(t,x) = \kappa(|x| - R_0 - \Lambda_0 t) > 0$. For every $s\in[0,t]$ and $y = x-(t-s)v_1$, since $\Psi(s,y) = \kappa(|y|-R_0-\Lambda_0 s)_+ \ge \kappa(|y|-R_0-\Lambda_0 s)$ and $|x|-|y|\le |x-y| = |v_1|(t-s)$, we obtain the sharper negative-drift bound
\begin{equation}\label{eq:Psi-outside}
\Psi(t,x) - \Psi(s,y) \le \kappa\bigl(|x| - |y| - \Lambda_0(t-s)\bigr) \le \kappa\bigl(|v_1| - \Lambda_0\bigr)(t-s).
\end{equation}
Since $\kappa = \nu_0/2$ and $\nu(v)\ge \nu_0|v_1|$, it follows that
\[
\nu(v) - \kappa(|v_1|-\Lambda_0) \ge \frac{1}{2}\nu(v) + \kappa\Lambda_0 \qquad \forall v\in\mathbb{R}^3.
\]
Using $A = \mathcal{T}A$ and the same Fubini null-set argument as in Step~1, for every $t\in[0,T]$ and a.e.\ $(x,v)$ with $|x|>R_0+\Lambda_0 t$:
\begin{enumerate}
\item The initial term vanishes if $|x-t v_1|>R_0$; if $|x-t v_1|\le R_0$, then $\Psi(0,x-t v_1)=0$ and~\eqref{eq:Psi-outside} at $s=0$ gives $\Psi(t,x)-\nu(v)t \le -(\frac{1}{2}\nu(v)+\kappa\Lambda_0)t\le 0$, so the initial term is bounded by $\|w_q A_0\|_{L^\infty}\le B_0$.
\item The Duhamel integral is bounded using Lemmas~\ref{lem:carleman-K}(ii) and~\ref{lem:Q-bounds} eq.~\eqref{eq:Q-gauss} (putting $e^{\Psi(s,y)/\varepsilon}$ on the second factor of $Q(A,A)$ and $\|w_q A(s)\|_\infty\le B_0$ on the first) by
\begin{align*}
&\frac{1}{\varepsilon}\int_0^t e^{-\frac{(\frac{1}{2}\nu(v)+\kappa\Lambda_0)(t-s)}{\varepsilon}}\bigl(C_K + C_Q B_0\nu(v)\bigr)\,ds\,M_\Psi(T)\\
&\qquad \le \left(\frac{C_K}{\frac{1}{2}\nu(v)+\kappa\Lambda_0} + \frac{C_Q B_0\nu(v)}{\frac{1}{2}\nu(v)+\kappa\Lambda_0}\right)M_\Psi(T) \le \left(\frac{C_K}{\kappa\Lambda_0} + 2 C_Q B_0\right)M_\Psi(T) \le \frac{1}{2}M_\Psi(T),
\end{align*}
since $\kappa\Lambda_0 \ge 4 C_K$ and $B_0\le (8 C_Q)^{-1}$.
\end{enumerate}
Hence $e^{\Psi(t,x)/\varepsilon}w_q(v)|A(t,x,v)| \le B_0 + \frac{1}{2}M_\Psi(T)$ in Case~2 as well.
\end{itemize}

Combining Cases~1 and~2 and taking the essential supremum over $[0,T]\times\mathbb{R}\times\mathbb{R}^3$ gives $M_\Psi(T) \le B_0 + \frac{1}{2}M_\Psi(T)$. Because $M_\Psi(T)<\infty$ by~\eqref{eq:Mpsi-finite}, subtracting $\frac{1}{2}M_\Psi(T)$ yields $M_\Psi(T)\le 2 B_0$. Moreover, evaluating the right-hand side of $A = \mathcal{T}A$ with this bound shows that for each $t\in[0,T]$, the essential supremum in $(x,v)$ obeys $\|e^{\Psi(t,\cdot)/\varepsilon}w_q A(t)\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)}\le 2 B_0$. Since $T>0$ was arbitrary and $B_0$ is independent of $T$, this proves~\eqref{eq:ext-decay-bound} (and whenever $B_0$ obeys an $\varepsilon$-independent upper bound, so does $2 B_0$).
\end{proof}

The exact same cone-split estimate yields an interior-cone localization bound for the difference of two mild solutions whose initial data agree on $[-M_0,M_0]$. Because the interior weight is bounded above by $\kappa M_0$, finiteness is automatic and the proof takes only a few lines.

\begin{corollary}[Interior-cone exponential localization]\label{cor:int-cone}
Let $(\kappa,\Lambda_0,\Lambda)$ be as in Lemma~\ref{lem:ext-decay}, and fix $T>0$, $M_0>0$, and $\varepsilon\in(0,1]$. Suppose $F_1,F_2$ are mild solutions of~\eqref{eq:boltz} on $[0,T]\times\mathbb{R}\times\mathbb{R}^3$ satisfying
\begin{equation}\label{eq:int-cone-hyp}
\begin{aligned}
F_1(0,x,v) &= F_2(0,x,v) \quad \text{for a.e.\ } (x,v)\in[-M_0,M_0]\times\mathbb{R}^3,\\
\sup_{t\in[0,T]}\bigl\|w_{q,\bar u}\bigl(F_i(t)-\mu\bigr)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} &\le B_0 \le \frac{1}{16 C_Q}
\end{aligned}
\end{equation}
for $i=1,2$. Define
\[
\Phi_{\bar u}(t,x) := \kappa\bigl(M_0 - \Lambda_0 t - |x - \bar u t|\bigr)_+, \qquad \Phi(t,x) := \kappa\bigl(M_0 - \Lambda t - |x|\bigr)_+.
\]
Then $0\le \Phi\le \Phi_{\bar u}$ everywhere, and uniformly in $t\in[0,T]$ and $\varepsilon\in(0,1]$,
\begin{equation}\label{eq:int-cone-bound}
\sup_{t\in[0,T]}\bigl\|e^{\Phi(t,\cdot)/\varepsilon}\,w_{q,\bar u}\bigl(F_1(t)-F_2(t)\bigr)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le \sup_{t\in[0,T]}\bigl\|e^{\Phi_{\bar u}(t,\cdot)/\varepsilon}\,w_{q,\bar u}\bigl(F_1(t)-F_2(t)\bigr)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le 4 B_0.
\end{equation}
\end{corollary}

\begin{proof}
Since $|x-\bar u t|\le |x| + |\bar u|t$ and $\Lambda\ge\Lambda_0+|\bar u|$, we have $M_0 - \Lambda_0 t - |x-\bar u t|\ge M_0 - \Lambda t - |x|$, so $0\le\Phi\le\Phi_{\bar u}$. By~\eqref{eq:galilean-boost}, reduce to $\bar u = 0$, where $\Phi_{\bar u}(t,x) = \kappa(M_0 - \Lambda_0 t - |x|)_+$ (written $\Phi$ below). Set $h := F_1 - F_2$ and $A := \frac{1}{2}(F_1 + F_2) - \mu$, so $\|w_q A(t)\|_{L^\infty}\le B_0$ and $\|w_q h(t)\|_{L^\infty}\le 2 B_0$ at each $t\in[0,T]$. Since $Q(F_1,F_1) - Q(F_2,F_2) = Q(2\mu + 2A, h) = -\nu h + K_\mu h + 2Q(A,h)$, the argument of Lemma~\ref{lem:mild-equiv} gives
\[
h(t,x,v) = e^{-\frac{\nu(v)t}{\varepsilon}} h_0(x-t v_1,v) + \frac{1}{\varepsilon}\int_0^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}}\bigl(K_\mu h + 2Q(A,h)\bigr)\bigl(s,x-(t-s)v_1,v\bigr)\,ds
\]
at each $t\in[0,T]$ and for a.e.\ $(x,v)$. Because $0\le \Phi(t,x)\le \kappa M_0$ everywhere, the quantity
\[
M_\Phi(T) := \operatorname*{ess\,sup}_{(t,x,v)\in[0,T]\times\mathbb{R}\times\mathbb{R}^3} e^{\frac{\Phi(t,x)}{\varepsilon}}\,w_q(v)\,|h(t,x,v)| \le 2 B_0\,e^{\frac{\kappa M_0}{\varepsilon}} < \infty
\]
is automatically finite. Using the same $(s,y,v)$ null-set shear as in Lemma~\ref{lem:ext-decay}, we split at $|x| = M_0 - \Lambda_0 t$:
\begin{itemize}
\item If $|x|\ge M_0 - \Lambda_0 t$, then $\Phi(t,x) = 0$ and $e^{\Phi(t,x)/\varepsilon}w_q(v)|h(t,x,v)| = w_q(v)|h(t,x,v)|\le 2 B_0$.
\item If $|x| < M_0 - \Lambda_0 t$, then $\Phi(t,x) = \kappa(M_0 - \Lambda_0 t - |x|) > 0$. For all $s\in[0,t]$ and $y = x-(t-s)v_1$, using $\Phi(s,y)\ge \kappa(M_0 - \Lambda_0 s - |y|)$ and $|y|-|x|\le |y-x| = |v_1|(t-s)$ yields
\[
\Phi(t,x) - \Phi(s,y) \le \kappa\bigl(|y| - |x| - \Lambda_0(t-s)\bigr) \le \kappa\bigl(|v_1| - \Lambda_0\bigr)(t-s),
\]
so $\nu(v) - \kappa(|v_1|-\Lambda_0)\ge \frac{1}{2}\nu(v) + \kappa\Lambda_0$. At $s=0$, the initial term vanishes for a.e.\ $(x,v)$ with $|x-t v_1|\le M_0$ by~\eqref{eq:int-cone-hyp}, whereas if $|x-t v_1|>M_0$ then $\Phi(0,x-t v_1)=0$, giving $\Phi(t,x)-\nu(v)t \le -(\frac{1}{2}\nu(v)+\kappa\Lambda_0)t\le 0$ and hence an initial contribution $\le \|w_q h_0\|_{L^\infty}\le 2 B_0$. In the Duhamel integral, Lemmas~\ref{lem:carleman-K}(ii) and~\ref{lem:Q-bounds} eq.~\eqref{eq:Q-gauss} give a bound of
\[
\left(\frac{C_K}{\kappa\Lambda_0} + 4 C_Q B_0\right)M_\Phi(T) \le \left(\frac{1}{4} + \frac{1}{4}\right)M_\Phi(T) = \frac{1}{2}M_\Phi(T),
\]
using $\kappa\Lambda_0 \ge 4 C_K$ and $B_0\le (16 C_Q)^{-1}$.
\end{itemize}
Combining both cases gives $M_\Phi(T)\le 2 B_0 + \frac{1}{2}M_\Phi(T)$, hence $M_\Phi(T)\le 4 B_0$, and evaluating the mild representation gives the essential supremum bound in $(x,v)$ at each $t\in[0,T]$.
\end{proof}

\subsection{Global Pointwise Gaussian Upgrade and Proof of Theorem~\ref{thm:kinetic-bridge}\textup{(i)}}\label{subsec:noneq-upgrade}

We now upgrade the global $L^\infty_{t,x} H_{3\varrho/2}$ solution $G^\varepsilon[F_0]$ of~\cite[Theorem~2.1]{CK2026} to a uniform pointwise Gaussian bound in $L^\infty_{t,x,v}(w_{q,\bar u})$, covering both general non-equilibrium data (with $H_0>0$) and unmollified smooth or discontinuous local Maxwellian data.

\begin{proposition}[Global pointwise Gaussian bound for general non-equilibrium data]\label{prop:noneq-gauss}
Fix a constant background state $\bar U$ with $\bar\rho,\bar\theta>0$, $\bar u\in\mathbb{R}$, and any exponent $q\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$ (writing $\beta := q - \frac{1}{4\bar\theta}\in(0,\frac{1}{4\bar\theta})$). There exist constants $\delta_* = \delta_*(\bar U,\varrho,q) > 0$ and $C_1, C_* > 0$ depending only on $\bar U,\varrho,q$ (independent of $\varepsilon\in(0,1]$ and time) with the following property.

Let $F_0\ge 0$ on $\mathbb{R}\times\mathbb{R}^3$ be transversely even and satisfy both the hypothesis of~\cite[Theorem~2.1]{CK2026} and a pointwise Gaussian initial bound:
\begin{equation}\label{eq:noneq-data}
\|F_0 - \mu\|_{L^\infty_x H_{3\varrho/2}} + \mathrm{TV}_x(F_0; H_{3\varrho/2}) \le \delta \le \delta_*, \qquad \bigl\|w_{q,\bar u}(F_0 - \mu)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le \delta_q \le \delta_*.
\end{equation}
Let $G^\varepsilon = G^\varepsilon[F_0]$ be the global nonnegative mild solution of~\eqref{eq:boltz} given by~\cite[Theorem~2.1(i)]{CK2026} for $\varepsilon\in(0,1]$. Then, in essential supremum over $(x,v)$ at each $t\ge 0$,
\begin{equation}\label{eq:noneq-gauss-bound}
\sup_{t\ge 0}\,\bigl\|w_{q,\bar u}\bigl(G^\varepsilon(t) - \mu\bigr)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le C_1\Bigl(\bigl\|w_{q,\bar u}(F_0-\mu)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} + \bigl\|G^\varepsilon - \mu\bigr\|_{L^\infty_{t,x} H}\Bigr) \le C_*(\delta_q + \delta).
\end{equation}
Moreover, for every $\ell>0$, the spatially mollified trace $F_0^\ell := \phi_\ell * F_0 \ge 0$ satisfies~\eqref{eq:noneq-data} with the same $(\delta,\delta_q)$, its solution $G_\ell^\varepsilon := G^\varepsilon[F_0^\ell]$ obeys~\eqref{eq:noneq-gauss-bound}, and its initial spatial gradient satisfies
\begin{equation}\label{eq:noneq-grad}
\bigl\|w_{q,\bar u}\,\partial_x F_0^\ell\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le \|\phi'\|_{L^1(\mathbb{R})}\,\ell^{-1}\,\bigl\|w_{q,\bar u}(F_0 - \mu)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)}.
\end{equation}
\end{proposition}

We prove Proposition~\ref{prop:noneq-gauss} by a three-step snap-back induction with fixed step size $\tau=\varepsilon/(4C_K)$. On each interval $[t_0,t_0+\tau]$, we first build a short-time signed integral solution in $L^\infty_{x,v}(w_q)$ of norm at most $2M_*$. We next identify it with $G^\varepsilon$ inside the common intermediate space $H_{\tilde\beta}\hookrightarrow V$ using Lemma~\ref{lem:V-unique}. Finally, we feed finiteness back into the global Duhamel formula from $t=0$ together with the split Carleman bound~\eqref{eq:K-split}, which snaps the norm back down to $M_*$. Combined with Lemma~\ref{lem:ext-decay} and~\cite[Theorem~10.3]{CK2026}, this completes Theorem~\ref{thm:kinetic-bridge}\textup{(i)}; we defer the full proof to Appendix~\ref{app:noneq}.

\section{Periodic-Slab Contraction, Nonnegativity, and Fixed-Torus Gluing}\label{sec:periodic}

We now prove Theorem~\ref{thm:kinetic-bridge}\textup{(ii)}--\textup{(iii)}. Our goal is to move from whole-line small-BV Boltzmann solutions to periodic slabs $\mathbb{T}^1_L$ and to the fixed unit torus $\mathbb{T}^1$, without losing nonnegativity, Gaussian decay, conservation laws, or the Boltzmann collision entropy balance.

Throughout this section we work directly in laboratory coordinates $(t, x_1, v)$ for an arbitrary constant background state $\bar U = (\bar\rho, \bar m, \bar E)^{\mathsf{T}}$ with bulk velocity $\bar u = \bar m/\bar\rho \in \mathbb{R}$ and global Maxwellian $\mu(v) = M_{\bar U}(v) = \bar\rho (2\pi\bar\theta)^{-3/2} e^{-|v - \bar u e_1|^2/(2\bar\theta)}$. Recall from Section~\ref{sec:prelim} (Lemmas~\ref{lem:nu-bounds}--\ref{lem:Q-bounds}) the shifted Gaussian weight $w_{q,\bar u}(v) = e^{q|v - \bar u e_1|^2}$ with $q = \frac{1}{4\bar\theta} + \beta$, $\beta \in (0, \min(\frac{3\varrho}{2}, \frac{1}{4\bar\theta}))$, the collision frequency $\nu(v) := \nu_\mu(v) = \pi\int_{\mathbb{R}^3} |v - v_*|\mu(v_*)\,dv_*$ satisfying
\begin{equation}\label{eq:sec4-nu-bounds}
\nu_0 \langle v - \bar u e_1\rangle \le \nu(v) \le \nu_1 \langle v - \bar u e_1\rangle, \qquad \frac{|v_1|}{\nu(v)} \le \frac{1 + |\bar u|}{\nu_0} \qquad \forall v \in \mathbb{R}^3,
\end{equation}
and the Grad--Carleman bounds on the linearized operator $K_\mu h = 2Q^+(\mu, h) - \nu_h \mu$ and symmetric bilinear collision operator $Q$ (with $c_* = 1/2$, writing $C_\beta := C_K$ and $C_q := C_Q$ for brevity, and invoking velocity-translation invariance $v \mapsto v - \bar u e_1$):
\begin{equation}\label{eq:sec4-carleman}
\begin{aligned}
\bigl\|w_{q,\bar u} K_\mu h\bigr\|_{L^\infty_v} &\le C_\beta \bigl\|w_{q,\bar u} h\bigr\|_{L^\infty_v},
&\qquad
\bigl\|w_{q,\bar u} Q^+(h, \mu)\bigr\|_{L^\infty_v} &\le C_\beta \bigl\|w_{q,\bar u} h\bigr\|_{L^\infty_v}, \\
\bigl\|\nu^{-1} w_{q,\bar u} Q^\pm(h_1, h_2)\bigr\|_{L^\infty_v} &\le \frac{1}{2} C_q \bigl\|w_{q,\bar u} h_1\bigr\|_{L^\infty_v}\bigl\|w_{q,\bar u} h_2\bigr\|_{L^\infty_v},
\end{aligned}
\end{equation}
so that $\|\nu^{-1} w_{q,\bar u} Q(h_1, h_2)\|_{L^\infty_v}$ is bounded by $C_q \|w_{q,\bar u} h_1\|_{L^\infty_v}\|w_{q,\bar u} h_2\|_{L^\infty_v}$, together with $|\nu_h(v)| \le C_q \nu(v)\|w_{q,\bar u} h\|_{L^\infty_v}$ (Lemmas~\ref{lem:carleman-K}\textup{(ii)} and~\ref{lem:Q-bounds}). Throughout, $\|f\|_{L^\infty(\Omega\times\mathbb{R}^3)}$ denotes the essential supremum in $(x_1, v)$, with $\|f\|_{L^\infty_{q,\bar u}(\Omega)} := \|w_{q,\bar u} f\|_{L^\infty(\Omega\times\mathbb{R}^3)}$. Following Section~\ref{sec:prelim}, an integral solution of~\eqref{eq:boltz} holding for every $t \in [0, T]$ and a.e.\ $(x_1, v)$ is called a \emph{signed integral solution}, reserving \emph{mild solution} for nonnegative integral solutions as in~\cite[eq.~(2.6)]{CK2026}.

\subsection{Nonlinear Periodic-Slab Defect Contraction on \texorpdfstring{$\mathbb{T}^1_L$}{T1\_L}}\label{subsec:slab-contraction}

Let $F_0$ satisfy the hypotheses of Theorem~\ref{thm:large-box}\textup{(a)} or~\textup{(b)} with $\operatorname{supp}_{x_1}(F_0 - \mu) \subset [-R, R]$, let $R_0 := R + \ell$ (with $\ell = 0$ in the unmollified smooth case), and let $F^{\varepsilon,\mathbb{R}} = \mu + g$ be the global nonnegative whole-line mild solution of~\eqref{eq:boltz} with initial trace $F_0^{\mathbb{R},\ell}$ ($\operatorname{supp}_{x_1}(g(0)) \subset [-R_0, R_0]$). By Theorem~\ref{thm:kinetic-bridge}\textup{(i)} (proved in Section~\ref{sec:decay} in laboratory coordinates with $\Lambda$ enlarged by $|\bar u|$), with $\kappa = \nu_0/2$, $\Lambda > 0$, and $M_1 \le C_0 \delta_0$ (with $M_1 = C_0 D_0(U_0)$ in case~\textup{(a)}), we have for every $t \in [0, T]$ and a.e.\ $(x_1, v) \in \mathbb{R} \times \mathbb{R}^3$,
\begin{equation}\label{eq:sec4-ext-recall}
w_{q,\bar u}(v)\bigl|g(t, x_1, v)\bigr| \le M_1\,e^{-\frac{\kappa(|x_1| - R_0 - \Lambda t)_+}{\varepsilon}}.
\end{equation}
For $L > 2R_0$, let $F_0^{\mathrm{per}}$ denote the $L$-periodic extension of $F_0^{\mathbb{R},\ell}|_{[-L/2, L/2]}$ to $\mathbb{T}^1_L$, and define on the universal cover $\mathbb{R} \times \mathbb{R}^3$ the translates $g_k(t, x_1, v) := g(t, x_1 - kL, v)$ and their $L$-periodic sum (descending to $\mathbb{T}^1_L \times \mathbb{R}^3$)
\begin{equation}\label{eq:sec4-tildeF}
\widetilde{F}^\varepsilon(t, x_1, v) := \mu(v) + \widetilde{g}(t, x_1, v), \qquad \widetilde{g}(t, x_1, v) := \sum_{k \in \mathbb{Z}} g_k(t, x_1, v).
\end{equation}
Set $\gamma := 4 C_\beta > 0$ and $c_{\mathrm{box}} := \kappa / 4 > 0$.

When we periodize the whole-line perturbation $g$, the cross-image residual $R^\varepsilon$ picks up a singular factor $\varepsilon^{-1}$ alongside the exponential separation $e^{-\kappa\Delta_L/\varepsilon}$. Working in the weighted norm $\|W\|_\gamma = \operatorname{ess\,sup}_{t,x_1,v} e^{-\gamma t/\varepsilon} w_{q,\bar u}(v)|W|$, we absorb $\varepsilon^{-1}$ directly against $\nu(v)$ and $\gamma$ inside the Duhamel kernel. Thus the fixed-point map closes with no $\varepsilon^{-1}$ loss.

\begin{theorem}[Nonlinear periodic-slab defect contraction]\label{thm:slab-contraction}
Suppose $\delta_0 > 0$ is sufficiently small (depending only on $\bar U, \phi, \ell_0, \beta$), and let $T > 0$, $\varepsilon \in (0, 1]$, and
\begin{equation}\label{eq:sec4-L-cond}
L \ge 4 R_0 + \Bigl(4\Lambda + \frac{4\gamma}{\kappa}\Bigr) T + \frac{2}{\kappa}
\end{equation}
(which holds whenever $L \ge C_*(T + R + 1)$ for $C_*$ sufficiently large depending only on $\bar U, \phi, \ell_0, \beta$, since $R_0 = R + \ell \le R + 1$). Then:
\begin{enumerate}
\item[\textup{(i)}] The series~\eqref{eq:sec4-tildeF} converges absolutely in $L^\infty_{q,\bar u}$ on every bounded strip of the universal cover $\mathbb{R}$ uniformly in $t \in [0, T]$, its $L$-periodic sum $\widetilde{F}^\varepsilon$ descends canonically to $\mathbb{T}^1_L \times \mathbb{R}^3$, satisfies $\widetilde{F}^\varepsilon(0) = F_0^{\mathrm{per}}$ for a.e.\ $(x_1, v) \in \mathbb{T}^1_L \times \mathbb{R}^3$, and obeys $\sup_{0\le t\le T} \|w_{q,\bar u} \widetilde{g}(t)\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)} \le 3 M_1$.
\item[\textup{(ii)}] The planar hard-sphere Boltzmann equation~\eqref{eq:boltz} on $[0, T] \times \mathbb{T}^1_L \times \mathbb{R}^3$ with initial datum $F_0^{\mathrm{per}}$ admits a unique signed integral solution $F^{\varepsilon,\mathrm{per}} = \widetilde{F}^\varepsilon + W^\varepsilon$ in the small ball $\{F : \sup_{0\le t\le T} \|w_{q,\bar u}(F(t)-\mu)\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)} \le (16 C_q)^{-1}\}$ (proved nonnegative, hence a mild solution, in Proposition~\ref{prop:nonneg}). The defect $W^\varepsilon$ satisfies
\begin{equation}\label{eq:sec4-W-bound}
\sup_{0\le t\le T} \bigl\|w_{q,\bar u} W^\varepsilon(t)\bigr\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)} \le 4 C_1 M_1^2\,e^{-\frac{\gamma T + 2 c_{\mathrm{box}} L + 1}{\varepsilon}},
\end{equation}
where $C_1 := 17 C_q$. Consequently, $F^{\varepsilon,\mathrm{per}}$ is transversely even in $(v_2, v_3)$, satisfies the uniform bound $\|w_{q,\bar u}(F^{\varepsilon,\mathrm{per}}(t)-\mu)\|_{L^\infty} \le 4 M_1$ for all $t \in [0, T]$, conserves total mass, momentum, and kinetic energy on $\mathbb{T}^1_L$, and satisfies on the fixed fundamental laboratory period $[-L/2, L/2]$:
\begin{equation}\label{eq:sec4-per-vs-R}
\sup_{0\le t\le T} \bigl\|w_{q,\bar u}\bigl(F^{\varepsilon,\mathrm{per}}(t) - F^{\varepsilon,\mathbb{R}}(t)\bigr)\bigr\|_{L^\infty([-L/2, L/2]\times\mathbb{R}^3)} \le C_2 M_1\,e^{-\frac{\gamma T + c_{\mathrm{box}} L + 1/2}{\varepsilon}}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
We establish the proof in three steps.

\medskip
\noindent\textbf{Step 1: Periodized series and cross-image residual.}
Under~\eqref{eq:sec4-L-cond}, writing $\Delta_L := L - 2 R_0 - 2\Lambda T = \frac{1}{2}L + (\frac{1}{2}L - 2 R_0 - 2\Lambda T)$, we obtain
\begin{equation}\label{eq:sec4-gap}
\Delta_L \ge \frac{1}{2} L + \frac{2\gamma}{\kappa} T + \frac{1}{\kappa} > 0, \qquad \kappa L \ge 2, \qquad \frac{\kappa\Delta_L}{2} \ge \gamma T + c_{\mathrm{box}} L + \frac{1}{2},
\end{equation}
so $e^{-\kappa L/\varepsilon} \le e^{-2} < e^{-1}$ for all $\varepsilon \in (0, 1]$, whence $(1 - e^{-\kappa L/\varepsilon})^{-1} < 1.6$. For any $x_1 \in [-L/2, L/2]$, $t \in [0, T]$, and any integer $k \neq 0$,
\begin{equation}\label{eq:sec4-k-nonzero}
|x_1 - kL| - R_0 - \Lambda t \ge \Bigl(|k| - \frac{1}{2}\Bigr) L - R_0 - \Lambda T = \frac{1}{2}\Delta_L + (|k| - 1) L > 0.
\end{equation}
Applying~\eqref{eq:sec4-ext-recall} to each translate $g_k$ (taking the countable union of $(x_1, v)$-null sets over $k \in \mathbb{Z}$) and summing over $k \neq 0$ gives, for every $t \in [0, T]$ and a.e.\ $(x_1, v) \in [-L/2, L/2] \times \mathbb{R}^3$,
\begin{equation}\label{eq:sec4-tail-sum}
\sum_{k \neq 0} w_{q,\bar u}(v)\bigl|g_k(t, x_1, v)\bigr| \le M_1 \sum_{k \neq 0} e^{-\frac{\kappa}{\varepsilon}\bigl[\frac{1}{2}\Delta_L + (|k|-1)L\bigr]} = \frac{2 M_1}{1 - e^{-\kappa L/\varepsilon}}\,e^{-\frac{\kappa\Delta_L}{2\varepsilon}} \le 3.2\,M_1\,e^{-\frac{\gamma T + c_{\mathrm{box}} L + 1/2}{\varepsilon}}.
\end{equation}
Since $e^{-1/2} < 0.61$, reindexing $k \mapsto k + m$ on each strip $[(m-\frac{1}{2})L, (m+\frac{1}{2})L]$ shows that $\sum_{k\in\mathbb{Z}} w_{q,\bar u}(v)|g_k(t, x_1, v)| \le M_1 + 3.2\,e^{-1/2} M_1 \le 3 M_1$ holds uniformly across the entire universal cover $\mathbb{R} \times \mathbb{R}^3$ for every $t \in [0, T]$ and a.e.\ $(x_1, v)$, and the sum $\widetilde{g}$ descends to $\mathbb{T}^1_L \times \mathbb{R}^3$ with $\sup_{0\le t\le T} \|w_{q,\bar u}\widetilde{g}(t)\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)} \le 3 M_1$. At $t = 0$, $\operatorname{supp}_{x_1}(g(0)) \subset [-R_0, R_0] \subset (-L/2, L/2)$, so $g_k(0, x_1, v) = 0$ for all $k \neq 0$ and a.e.\ $(x_1, v) \in [-L/2, L/2] \times \mathbb{R}^3$; hence $\widetilde{F}^\varepsilon(0) = F_0^{\mathrm{per}}$ a.e.\ on $\mathbb{T}^1_L \times \mathbb{R}^3$.

On the universal cover $\mathbb{R}\times\mathbb{R}^3$, each translate $g_k$ solves the integral equation
\[
g_k(t, x_1, v) = e^{-\frac{\nu(v) t}{\varepsilon}} g_k(0, x_1 - t v_1, v) + \frac{1}{\varepsilon}\int_0^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}}\bigl(K_\mu g_k + Q(g_k, g_k)\bigr)\bigl(s, x_1 - (t-s)v_1, v\bigr)\,ds
\]
for every $t \in [0, T]$ and a.e.\ $(x_1, v)$. Because $\sum_{k\in\mathbb{Z}} w_{q,\bar u}(v)|g_k(s, x_1, v)| \le 3 M_1$ uniformly on the cover and~\eqref{eq:sec4-carleman} holds, dominated convergence justifies summing over $k \in \mathbb{Z}$ inside the characteristic integral and rewriting $\sum_k Q(g_k, g_k) = Q(\widetilde{g}, \widetilde{g}) - \sum_{j \neq k} Q(g_j, g_k)$. Passing to the quotient $\mathbb{T}^1_L$, $\widetilde{g}$ satisfies for every $t \in [0, T]$ and a.e.\ $(x_1, v) \in \mathbb{T}^1_L \times \mathbb{R}^3$,
\begin{equation}\label{eq:sec4-tilde-mild}
\widetilde{g}(t, x_1, v) = e^{-\frac{\nu t}{\varepsilon}} \widetilde{g}(0, x_1 - t v_1, v) + \frac{1}{\varepsilon}\int_0^t e^{-\frac{\nu(t-s)}{\varepsilon}}\bigl(K_\mu \widetilde{g} + Q(\widetilde{g}, \widetilde{g})\bigr)\,ds + \int_0^t e^{-\frac{\nu(t-s)}{\varepsilon}} R^\varepsilon\,ds,
\end{equation}
where the $L$-periodic cross-image residual is
\[
R^\varepsilon(t, x_1, v) := -\frac{1}{\varepsilon}\sum_{\substack{j, k \in \mathbb{Z} \\ j \neq k}} Q(g_j, g_k)(t, x_1, v).
\]
To bound $R^\varepsilon$, fix $x_1 \in [-L/2, L/2]$ and split the index set $\{j \neq k\}$ into two parts:
\begin{itemize}
\item \emph{One index zero ($j = 0, k \neq 0$ or $k = 0, j \neq 0$):} By the triangle inequality, $|x_1| + |x_1 - kL| \ge |k|L$, and since $a_+ + b_+ \ge (a+b)_+$,
\[
(|x_1| - R_0 - \Lambda t)_+ + (|x_1 - kL| - R_0 - \Lambda t)_+ \ge |k|L - 2R_0 - 2\Lambda T = \Delta_L + (|k|-1)L.
\]
\item \emph{Both indices nonzero ($j \neq 0$, $k \neq 0$, $j \neq k$):} Applying~\eqref{eq:sec4-k-nonzero} directly to both $j$ and $k$ yields
\[
(|x_1 - jL| - R_0 - \Lambda t)_+ + (|x_1 - kL| - R_0 - \Lambda t)_+ \ge \Delta_L + (|j|-1)L + (|k|-1)L.
\]
\end{itemize}
Combining~\eqref{eq:sec4-carleman}, \eqref{eq:sec4-ext-recall}, and~\eqref{eq:sec4-gap} with these two lower bounds and summing the resulting geometric series gives, for every $t \in [0, T]$,
\begin{equation}\label{eq:sec4-R-bound}
\begin{aligned}
\bigl\|\nu^{-1} w_{q,\bar u} R^\varepsilon(t)\bigr\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)}
&\le \frac{C_q M_1^2}{\varepsilon} \left( \frac{4}{1 - e^{-\kappa L/\varepsilon}} + \frac{4}{(1 - e^{-\kappa L/\varepsilon})^2} \right) e^{-\frac{\kappa\Delta_L}{\varepsilon}} \\
&\le \frac{C_1 M_1^2}{\varepsilon}\,e^{-\frac{\kappa\Delta_L}{\varepsilon}} \le \frac{C_1 M_1^2}{\varepsilon}\,e^{-\frac{2\gamma T + 2 c_{\mathrm{box}} L + 1}{\varepsilon}},
\end{aligned}
\end{equation}
where $C_1 := 17 C_q$ (since $4(1-e^{-1})^{-1} + 4(1-e^{-1})^{-2} < 16.5 < 17$).

\medskip
\noindent\textbf{Step 2: Contraction in $X_\gamma$ with zero $\varepsilon^{-1}$ loss.}
Define the weighted Banach space $X_\gamma$ of measurable functions $W : [0, T] \times \mathbb{T}^1_L \times \mathbb{R}^3 \to \mathbb{R}$ with finite norm
\[
\|W\|_\gamma := \operatorname*{ess\,sup}_{(t, x_1, v)\in [0, T]\times\mathbb{T}^1_L\times\mathbb{R}^3} e^{-\frac{\gamma t}{\varepsilon}}\,w_{q,\bar u}(v)\bigl|W(t, x_1, v)\bigr| < \infty,
\]
where $\gamma := 4 C_\beta$. Consider the Duhamel operator
\begin{equation}\label{eq:sec4-T-def}
(\mathcal{T} W)(t, x_1, v) := \frac{1}{\varepsilon}\int_0^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}}\Bigl(K_\mu W + 2Q(\widetilde{g}, W) + Q(W, W) - \varepsilon R^\varepsilon\Bigr)\bigl(s, x_1 - (t-s)v_1, v\bigr)\,ds.
\end{equation}
Because the space--time shear $(s, x_1, v) \mapsto (s, x_1 - (t-s)v_1, v)$ is measure-preserving on $[0, t]\times\mathbb{T}^1_L\times\mathbb{R}^3$, for any $W \in X_\gamma$ the integral $(\mathcal{T}W)(t, x_1, v)$ is well-defined for \emph{every} $t \in [0, T]$ and a.e.\ $(x_1, v) \in \mathbb{T}^1_L \times \mathbb{R}^3$, independently of the choice of representative of $W$. Writing $F^{\varepsilon,\mathrm{per}} = \widetilde{F}^\varepsilon + W$, $F^{\varepsilon,\mathrm{per}}$ is a signed integral solution of~\eqref{eq:boltz} with initial datum $F_0^{\mathrm{per}}$ if and only if $W(t) = (\mathcal{T} W)(t)$ for every $t \in [0, T]$ and a.e.\ $(x_1, v)$.

At every $t \in [0, T]$ and a.e.\ $(x_1, v)$, we bound each of the four terms in $e^{-\gamma t/\varepsilon} w_{q,\bar u}(v) (\mathcal{T} W)(t, x_1, v)$ using~\eqref{eq:sec4-carleman} and the elementary integrals
\[
\frac{1}{\varepsilon}\int_0^t e^{-\frac{(\nu(v) + \gamma)(t-s)}{\varepsilon}}\,ds \le \frac{1}{\nu(v) + \gamma} \le \frac{1}{\gamma},
\qquad
\frac{1}{\varepsilon}\int_0^t e^{-\frac{(\nu(v) + \gamma)(t-s)}{\varepsilon}}\,\nu(v)\,ds \le \frac{\nu(v)}{\nu(v) + \gamma} \le 1.
\]
\begin{enumerate}
\item \emph{Linear $K_\mu W$ term:}
\[
\frac{1}{\varepsilon}\int_0^t e^{-\frac{(\nu+\gamma)(t-s)}{\varepsilon}} C_\beta \|W\|_\gamma\,ds \le \frac{C_\beta}{\gamma}\|W\|_\gamma = \frac{1}{4}\|W\|_\gamma.
\]
\item \emph{Cross term $2Q(\widetilde{g}, W)$:} Since $\sup_{0\le s\le T}\|w_{q,\bar u} \widetilde{g}(s)\|_{L^\infty} \le 3 M_1$,
\[
\frac{1}{\varepsilon}\int_0^t e^{-\frac{(\nu+\gamma)(t-s)}{\varepsilon}} \bigl(6 C_q M_1 \nu(v)\bigr)\|W\|_\gamma\,ds \le 6 C_q M_1 \|W\|_\gamma \le \frac{1}{4}\|W\|_\gamma,
\]
provided $\delta_0$ is small enough that $6 C_q M_1 \le 1/4$.
\item \emph{Residual source $-\varepsilon R^\varepsilon$:} By~\eqref{eq:sec4-R-bound} (noting $e^{-\gamma t/\varepsilon} \le 1$), the factor $\varepsilon^{-1}$ in~\eqref{eq:sec4-R-bound} cancels the $\varepsilon$ in front of $R^\varepsilon$ and pairs with $\nu(v)/\varepsilon$:
\[
\begin{aligned}
e^{-\frac{\gamma t}{\varepsilon}}\int_0^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}} w_{q,\bar u}(v)\bigl|R^\varepsilon\bigr|\,ds
&\le C_1 M_1^2 e^{-\frac{2\gamma T + 2 c_{\mathrm{box}} L + 1}{\varepsilon}} \int_0^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}}\frac{\nu(v)}{\varepsilon}\,ds \\
&\le C_1 M_1^2 e^{-\frac{2\gamma T + 2 c_{\mathrm{box}} L + 1}{\varepsilon}} =: \xi_0,
\end{aligned}
\]
with \emph{no} $\varepsilon^{-1}$ prefactor.
\item \emph{Quadratic term $Q(W, W)$:} Using $e^{-\gamma t/\varepsilon} e^{2\gamma s/\varepsilon} = e^{-\gamma(t-s)/\varepsilon} e^{\gamma s/\varepsilon} \le e^{-\gamma(t-s)/\varepsilon} e^{\gamma T/\varepsilon}$,
\[
e^{-\frac{\gamma t}{\varepsilon}}\frac{1}{\varepsilon}\int_0^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}} w_{q,\bar u}(v)\bigl|Q(W, W)\bigr|\,ds
\le C_q e^{\frac{\gamma T}{\varepsilon}}\|W\|_\gamma^2.
\]
\end{enumerate}
Let $\mathcal{B} := \{W \in X_\gamma : \|W\|_\gamma \le 4\xi_0\}$. For $W \in \mathcal{B}$,
\[
C_q e^{\frac{\gamma T}{\varepsilon}}\|W\|_\gamma \le 4 C_q C_1 M_1^2 e^{-\frac{\gamma T + 2 c_{\mathrm{box}} L + 1}{\varepsilon}} \le \frac{1}{8}
\]
whenever $\delta_0$ is small enough that $4 C_q C_1 M_1^2 \le \frac{1}{8}$. Hence for every $W, W_1, W_2 \in \mathcal{B}$ and every $t \in [0, T]$,
\[
e^{-\frac{\gamma t}{\varepsilon}}\bigl\|w_{q,\bar u}(\mathcal{T} W)(t)\bigr\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)} \le \frac{1}{4}\|W\|_\gamma + \frac{1}{4}\|W\|_\gamma + \frac{1}{8}\|W\|_\gamma + \xi_0 \le 4\xi_0,
\]
and by bilinearity of $Q$,
\[
\|\mathcal{T} W_1 - \mathcal{T} W_2\|_\gamma \le \Bigl(\frac{1}{4} + \frac{1}{4} + 2 C_q e^{\frac{\gamma T}{\varepsilon}}\cdot 4\xi_0\Bigr)\|W_1 - W_2\|_\gamma \le \frac{3}{4}\|W_1 - W_2\|_\gamma.
\]
By the Banach fixed-point theorem, $\mathcal{T}$ has a unique fixed point $W^\varepsilon \in \mathcal{B}$. Recovering $W^\varepsilon(t)$ at every fixed $t \in [0, T]$ (for a.e.\ $(x_1, v)$) via the Duhamel identity $W^\varepsilon(t) := (\mathcal{T} W^\varepsilon)(t)$ gives a signed integral solution $F^{\varepsilon,\mathrm{per}} = \widetilde{F}^\varepsilon + W^\varepsilon$ satisfying, at every $t \in [0, T]$,
\[
\bigl\|w_{q,\bar u} W^\varepsilon(t)\bigr\|_{L^\infty(\mathbb{T}^1_L\times\mathbb{R}^3)} \le e^{\frac{\gamma T}{\varepsilon}}\|W^\varepsilon\|_\gamma \le 4 C_1 M_1^2 e^{-\frac{\gamma T + 2 c_{\mathrm{box}} L + 1}{\varepsilon}},
\]
which proves~\eqref{eq:sec4-W-bound}. Combining~\eqref{eq:sec4-tail-sum} and~\eqref{eq:sec4-W-bound} immediately gives~\eqref{eq:sec4-per-vs-R} with $C_2 := 3.2 + 4 C_1 M_1$ and $\sup_{0\le t\le T}\|w_{q,\bar u}(F^{\varepsilon,\mathrm{per}}(t) - \mu)\|_{L^\infty} \le 4 M_1$ (which lies inside the small Gaussian uniqueness ball $\{F : \sup_{0\le t\le T}\|w_{q,\bar u}(F(t)-\mu)\|_{L^\infty} \le (16 C_q)^{-1}\}$ once $\delta_0$ is chosen small enough that $4 M_1 \le (16 C_q)^{-1}$).

\medskip
\noindent\textbf{Step 3: Uniqueness, transverse evenness, and conservation laws.}
If $F_1, F_2$ are any two signed integral solutions on $[0, T] \times \mathbb{T}^1_L \times \mathbb{R}^3$ with the same initial datum and $\sup_{0\le t\le T}\|w_{q,\bar u}(F_i(t) - \mu)\|_{L^\infty} \le (16 C_q)^{-1}$, then $D := F_1 - F_2 \in X_\gamma$ satisfies the homogeneous Duhamel equation for $(\partial_t + v_1\partial_{x_1} + \varepsilon^{-1}\nu) D = \varepsilon^{-1}(K_\mu D + Q(F_1 + F_2 - 2\mu, D))$ with $D(0) = 0$. The exact same $X_\gamma$ estimate as in Step~2 yields
\[
\|D\|_\gamma \le \Bigl(\frac{C_\beta}{\gamma} + 2 C_q\cdot \frac{1}{16 C_q}\Bigr)\|D\|_\gamma = \frac{3}{8}\|D\|_\gamma \implies D = 0 \text{ in } X_\gamma,
\]
and recovering $D(t)$ by Duhamel at each $t \in [0, T]$ gives $F_1(t) = F_2(t)$ a.e.\ for every $t \in [0, T]$. Because $F_0^{\mathrm{per}}$ and $F^{\varepsilon,\mathbb{R}}$ are even in $(v_2, v_3)$, $\widetilde{F}^\varepsilon$ and $R^\varepsilon$ are even in $(v_2, v_3)$, and $\mathcal{T}$ preserves the closed subspace of transversely even functions in $\mathcal{B}$; thus $F^{\varepsilon,\mathrm{per}}$ is transversely even.

Finally, because $q > \frac{1}{4\bar\theta} > 0$, $\sup_{0\le t\le T}\|w_{q,\bar u}(F^{\varepsilon,\mathrm{per}}(t) - \mu)\|_{L^\infty} \le 4 M_1$ implies $(1 + |v|^4) F^{\varepsilon,\mathrm{per}} \in L^\infty([0, T] \times \mathbb{T}^1_L; L^1_v)$ and $(1 + |v|^3) |Q(F^{\varepsilon,\mathrm{per}}, F^{\varepsilon,\mathrm{per}})| \in L^\infty([0, T] \times \mathbb{T}^1_L; L^1_v)$. Integrating the integral equation against $\varphi(v) \in \{1, v, \frac{1}{2}|v|^2\}$ over $\mathbb{T}^1_L \times \mathbb{R}^3$ and using translation invariance of $dx_1$ on $\mathbb{T}^1_L$ together with $\int_{\mathbb{R}^3} \varphi(v) Q(F, F)\,dv = 0$ yields exact conservation:
\[
\int_{\mathbb{T}^1_L\times\mathbb{R}^3} \varphi(v)\,F^{\varepsilon,\mathrm{per}}(t, x_1, v)\,dv\,dx_1 = \int_{\mathbb{T}^1_L\times\mathbb{R}^3} \varphi(v)\,F_0^{\mathrm{per}}(x_1, v)\,dv\,dx_1 \qquad \forall t \in [0, T].
\]
\end{proof}

\subsection{Nonnegativity and Uniform Gaussian Lower Bound}\label{subsec:nonneg}

Since $q < \frac{1}{2\bar\theta}$, the inverse weight $w_{q,\bar u}(v)^{-1}$ decays more slowly than $\mu(v)$ as $|v|\to\infty$. Smallness in $L^\infty_{q,\bar u}$ alone therefore does not keep $F^{\varepsilon,\mathrm{per}}\ge 0$ at large velocities or near zeros of $F_0^{\mathrm{per}}$. To close nonnegativity, Proposition~\ref{prop:nonneg} runs a short-time integrating-factor estimate on the negative part $F_-$, extending~\cite[Lemma~10.4, eq.~(10.28)]{CK2026} to general signed integral solutions on $\Omega_x\in\{\mathbb{T}^1_L,\mathbb{T}^1\}$. Lemma~\ref{lem:gauss-lower} then records the uniform Gaussian lower bound we need in Section~\ref{sec:micro}, adapting the spreading argument of~\cite[Lemma~13.1]{CK2026} to $\Omega_x\in\{\mathbb{T}^1_L,\mathbb{T}^1\}$ and arbitrary $\bar u\in\mathbb{R}$. We prove both results in Appendix~\ref{app:nonneg}.

\begin{proposition}[Nonnegativity]\label{prop:nonneg}
Let $\Omega_x \in \{\mathbb{T}^1_L, \mathbb{T}^1\}$ and let $F$ be a signed integral solution of~\eqref{eq:boltz} on $[0, T] \times \Omega_x \times \mathbb{R}^3$ with nonnegative initial datum $F(0) \ge 0$ a.e.\ and
\begin{equation}\label{eq:sec4-nonneg-small}
\sup_{0\le t\le T} \bigl\|w_{q,\bar u}\bigl(F(t) - \mu\bigr)\bigr\|_{L^\infty(\Omega_x\times\mathbb{R}^3)} \le \rho_* \le \frac{1}{16 C_q}.
\end{equation}
Then for every $t \in [0, T]$, $F(t, x_1, v) \ge 0$ for a.e.\ $(x_1, v) \in \Omega_x \times \mathbb{R}^3$; in particular, $F$ is a nonnegative mild solution in the sense of~\cite[eq.~(2.6)]{CK2026}.
\end{proposition}

\begin{lemma}[Uniform Gaussian lower bound]\label{lem:gauss-lower}
Let $F \ge 0$ be a mild solution of~\eqref{eq:boltz} on $[0, T] \times \Omega_x \times \mathbb{R}^3$ ($\Omega_x \in \{\mathbb{T}^1_L, \mathbb{T}^1\}$) satisfying $\sup_{0\le t\le T}\|w_{q,\bar u}(F(t) - \mu)\|_{L^\infty(\Omega_x\times\mathbb{R}^3)} \le 4 M_1$ (with $\delta_0$ sufficiently small) and an initial Gaussian lower bound $F(0, x_1, v) \ge c_0 e^{-C_0 |v - \bar u e_1|^2}$ for a.e.\ $(x_1, v) \in \Omega_x \times \mathbb{R}^3$ with constants $c_0, C_0 > 0$ independent of $\varepsilon, \ell, L, T$ (equivalently, an unshifted initial bound $F(0, x_1, v) \ge \tilde c_0 e^{-\widetilde C_0 |v|^2}$ a.e., since $|v|^2 \le 2|v - \bar u e_1|^2 + 2|\bar u|^2$; in particular, this covers every prepared local Maxwellian trace in Theorem~\ref{thm:large-box}\textup{(a)} or Theorem~\ref{thm:unit-torus}\textup{(a)}). Then there exist constants $\tilde c_1, \widetilde C_1, C_2 > 0$, independent of $\varepsilon, \ell, L, T$, such that for every $t \in [0, T]$ and a.e.\ $(x_1, v) \in \Omega_x \times \mathbb{R}^3$,
\begin{equation}\label{eq:sec4-gauss-lower}
\tilde c_1\,e^{-\widetilde C_1 |v - \bar u e_1|^2} \le F(t, x_1, v) \le C_2\,e^{-q|v - \bar u e_1|^2}.
\end{equation}
Consequently, setting $q' := \frac{3}{4} q \in (\frac{q}{2}, q)$, there exist constants $c_1, C_1, C_2' > 0$ (depending only on $\bar U, q, c_0, C_0$, independent of $\varepsilon, \ell, L, T$) such that for every $t \in [0, T]$ and a.e.\ $(x_1, v) \in \Omega_x \times \mathbb{R}^3$,
\begin{equation}\label{eq:sec4-gauss-unshifted}
c_1\,e^{-C_1 |v|^2} \le F(t, x_1, v) \le C_2'\,e^{-q'|v|^2}.
\end{equation}
\end{lemma}

\subsection{Fixed Unit Torus \texorpdfstring{$\mathbb{T}^1$}{T1} Gluing and Periodic Entropy Transfer}\label{subsec:unit-torus}

On the fixed unit torus $\mathbb{T}^1 = \mathbb{R}/\mathbb{Z}$, waves can wrap around and collide across $x_1\equiv 0\pmod 1$, so we cannot separate periodic images in space. Instead, we truncate the $1$-periodic initial datum to $2M+1$ periods (Figure~\ref{fig:cone-gluing}\textup{(b)}) and apply Corollary~\ref{cor:int-cone} to get exponential near-periodicity on $[-2,2]$. We then glue adjacent translates with a smooth $1$-periodic partition of unity $\chi$. By the exact algebraic identity $\chi Q(F_1,F_1)+(1-\chi)Q(F_2,F_2)-Q(\chi F_1+(1-\chi)F_2,\,\chi F_1+(1-\chi)F_2)=\chi(1-\chi)Q(F_1-F_2,F_1-F_2)$, the nonlinear collision residual stays exponentially small.

\begin{theorem}[Fixed-unit-torus periodic gluing]\label{thm:unit-gluing}
Let $T > 0$ be fixed, and assume the hypotheses of Theorem~\ref{thm:unit-torus}\textup{(a)} or~\textup{(b)} (for arbitrary $\bar u \in \mathbb{R}$), where the constant $C_*$ in~\eqref{eq:tv-unit-torus} is chosen large enough depending only on $\bar U, \phi, \ell_0, \beta$, and the kinetic comparison speed $\Lambda$ from Section~\ref{sec:decay} satisfies $\Lambda > \Lambda_\delta$ (where $\Lambda_\delta$ is the Euler domain-of-dependence speed of~\cite[Theorem~2.2(ii)]{CK2026}). Set the integer truncation half-width
\begin{equation}\label{eq:sec4-M-choice}
M := \left\lceil \Bigl(\Lambda + \frac{2\gamma}{\kappa}\Bigr) T + \frac{2}{\kappa} + 4 \right\rceil,
\end{equation}
and define the $(2M+1)$-period truncation $F_0^{(M)}$ of the raw datum $F_0^{\mathrm{per}}$ on $\mathbb{R}\times\mathbb{R}^3$ to equal $F_0^{\mathrm{per}}$ on $[-M - \frac{1}{2}, M + \frac{1}{2}) \times \mathbb{R}^3$ and $\mu$ outside $[-M - \frac{1}{2}, M + \frac{1}{2})$ (respectively, $U_0^{(M)} := U_0 \mathbf{1}_{[-M-1/2, M+1/2)} + \bar U \mathbf{1}_{[-M-1/2, M+1/2)^c}$ in case~\textup{(a)}), with whole-line Boltzmann solution $F^{\varepsilon,(M)}$ prepared from trace $F_0^{(M),\ell} := M_{\phi_\ell * U_0^{(M)}}$ (or $M_{U_0^{(M)}}$ at $\ell = 0$) in case~\textup{(a)} and $F_0^{(M),\ell} := \phi_\ell * F_0^{(M)}$ in case~\textup{(b)} ($\ell \in [\ell_0\varepsilon, 1]$). Then:
\begin{enumerate}
\item[\textup{(i)}] The Boltzmann equation~\eqref{eq:boltz} on $[0, T] \times \mathbb{T}^1 \times \mathbb{R}^3$ with actual periodic initial trace $F_0^{\mathrm{tr}}$ ($= M_{\phi_\ell * U_0}$ or $M_{U_0}$ in~\textup{(a)}, and $\phi_\ell * F_0^{\mathrm{per}}$ in~\textup{(b)}) admits a unique nonnegative $1$-periodic mild solution $F^{\varepsilon,\mathbb{T}^1} \ge 0$ in the small ball $\{F : \sup_{0\le t\le T} \|w_{q,\bar u}(F(t) - \mu)\|_{L^\infty(\mathbb{T}^1\times\mathbb{R}^3)} \le (16 C_q)^{-1}\}$. It is even in $v_2$ and in $v_3$ separately, conserves mass, momentum, and energy on $\mathbb{T}^1$, obeys $\sup_{0\le t\le T} \|w_{q,\bar u}(F^{\varepsilon,\mathbb{T}^1}(t) - \mu)\|_{L^\infty} \le C\delta_0$, and satisfies
\begin{equation}\label{eq:sec4-unit-close}
\sup_{0\le t\le T} \bigl\|w_{q,\bar u}\bigl(F^{\varepsilon,\mathbb{T}^1}(t) - F^{\varepsilon,(M)}(t)\bigr)\bigr\|_{L^\infty([-1, 2]\times\mathbb{R}^3)} \le C\delta_0\,e^{-\frac{\gamma T + 1}{\varepsilon}}.
\end{equation}
\item[\textup{(ii)}] The whole-line Euler solution $U^{(M)}(t) := K_t U_0^{(M)}$ (taken in its $C([0, T]; L^1_{\mathrm{loc}}(\mathbb{R}))$ representative from~\cite[Theorem~2.2]{CK2026}) satisfies $U^{(M)}(t, x_1 + 1) = U^{(M)}(t, x_1)$ for every $t \in [0, T]$ and a.e.\ $x_1 \in [-2, 2]$. Its restriction to $[0, 1)$ extends $1$-periodically to a unique $1$-periodic small-BV entropy solution $U_{\mathrm{per}} = K_t^{\mathbb{T}^1} U_0 \in C([0, T]; L^1(\mathbb{T}^1))$ of~\eqref{eq:euler} on $[0, T] \times \mathbb{T}^1$ (independent of $M$) within the periodic local small-BV semigroup class: namely, $1$-periodic $\widetilde U_{\mathrm{per}}\in C([0,T];L^1(\mathbb{T}^1))$ with $\sup_{0\le t\le T}(\|\widetilde U_{\mathrm{per}}(t)-\bar U\|_{L^\infty(\mathbb{T}^1)}+\mathrm{TV}_{\mathbb{T}^1}(\widetilde U_{\mathrm{per}}(t)))\le \delta_0/4$ agreeing on every length-$1$ dependence cone $[a+\Lambda_\delta(t-t_k),\,b-\Lambda_\delta(t-t_k)]$ with $K_{t-t_k}$ applied to its truncated trace on $[a,b]$ (\cite[Theorem~2.2(ii)]{CK2026}), whose Euler shock entropy production measure $\mathcal{P}_{\mathbb{T}^1} := -\partial_t \eta(U_{\mathrm{per}}) - \partial_{x_1} q(U_{\mathrm{per}})$ coincides on $(0, T] \times (-1, 2)$ with that of $U^{(M)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1: Truncation variation and interior-cone near-periodicity.}
For $U_0^{(M)}$ (and identically for $F_0^{(M)}$ in $H_{3\varrho/2}$), we have $\|U_0^{(M)} - \bar U\|_{L^\infty(\mathbb{R})} = \|U_0 - \bar U\|_{L^\infty(\mathbb{T}^1)}$ and
\[
\mathrm{TV}_{\mathbb{R}}\bigl(U_0^{(M)}\bigr) \le (2M + 1)\,\mathrm{TV}_{\mathbb{T}^1}(U_0) + 2\|U_0 - \bar U\|_{L^\infty(\mathbb{T}^1)}.
\]
Let $C_{\mathcal{M}} \ge 1$ denote the boundedness constant of the moment map $\mathcal{M}: H_{3\varrho/2} \to \mathbb{R}^3$ (with $C_{\mathcal{M}} = 1$ in case~\textup{(a)}), and let $C_{\mathrm{CK}} \ge 1$ denote the variation-growth constant of the Euler semigroup $K_t$ in~\cite[Theorem~2.2(i)]{CK2026} (so $\sup_{t\ge 0} D_0(K_t U_0^{(M)}) \le C_{\mathrm{CK}} D_0(U_0^{(M)})$). Since $M \le C_0(1 + T)$ by~\eqref{eq:sec4-M-choice}, choosing $C_* \ge 4 C_{\mathrm{CK}} C_{\mathcal{M}} (2C_0 + 3)$ in~\eqref{eq:tv-unit-torus} ensures simultaneously that $D_0(U_0^{(M)}) \le \delta_0/(4 C_{\mathrm{CK}}) \le \delta_0$ (and the non-equilibrium norm of $F_0^{(M)}$ is at most $\delta_0$) and that $\sup_{0\le t\le T} D_0(U^{(M)}(t)) \le \delta_0/4$. Hence the whole-line Boltzmann solution $F^{\varepsilon,(M)}$ exists globally and obeys $\sup_{t\ge 0} \|w_{q,\bar u}(F^{\varepsilon,(M)}(t) - \mu)\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le C_\beta \delta_0$ by Theorem~\ref{thm:kinetic-bridge}\textup{(i)} (specifically Proposition~\ref{prop:noneq-gauss} in the unmollified case $\ell = 0$, which requires no continuity of the sharp cutoff $M_{U_0^{(M)}}$ at $\pm(M+\frac{1}{2})$).

Because $\operatorname{supp}\phi_\ell \subset [-\ell, \ell] \subset [-1, 1]$ (with $\ell = 0$ in the exact smooth case), $F_0^{(M),\ell}(x_1, v) = F_0^{\mathrm{tr}}(x_1, v)$ holds for a.e.\ $(x_1, v)$ with $x_1 \in [-M + \frac{1}{2}, M - \frac{1}{2}]$ (using the identical preparation order---truncating $U_0$ or $F_0^{\mathrm{per}}$ first and then forming $M_{\phi_\ell * U_0^{(M)}}$ or $\phi_\ell * F_0^{(M)}$). Consequently, the two global whole-line solutions $F_1(t, x_1, v) := F^{\varepsilon,(M)}(t, x_1, v)$ and $F_2(t, x_1, v) := F^{\varepsilon,(M)}(t, x_1 - 1, v)$ agree at $t = 0$ on $[-M + \frac{3}{2}, M - \frac{1}{2}] \supset \{|x_1| \le M - \frac{3}{2}\}$. Applying Corollary~\ref{cor:int-cone} with $M_0 := M - \frac{3}{2}$ gives, for every $t \in [0, T]$ and a.e.\ $(x_1, v) \in \mathbb{R} \times \mathbb{R}^3$,
\begin{equation}\label{eq:sec4-int-shift}
e^{\frac{\kappa(M - \frac{3}{2} - \Lambda t - |x_1|)_+}{\varepsilon}}\,w_{q,\bar u}(v)\,\bigl|F^{\varepsilon,(M)}(t, x_1, v) - F^{\varepsilon,(M)}(t, x_1 - 1, v)\bigr| \le 4 C_\beta \delta_0.
\end{equation}
In particular, on $|x_1| \le 2$ and $t \in [0, T]$, since~\eqref{eq:sec4-M-choice} ensures $\kappa(M - \frac{3}{2} - \Lambda T - 2) = \kappa(M - \frac{7}{2} - \Lambda T) \ge 2\gamma T + 2$, we obtain for every $t \in [0, T]$:
\begin{equation}\label{eq:sec4-shift-small}
\bigl\|w_{q,\bar u}\bigl(F^{\varepsilon,(M)}(t) - F^{\varepsilon,(M)}(t, \cdot - 1, \cdot)\bigr)\bigr\|_{L^\infty([-2, 2]\times\mathbb{R}^3)} \le 4 C_\beta \delta_0\,e^{-\frac{2\gamma T + 2}{\varepsilon}}.
\end{equation}

\medskip
\noindent\textbf{Step 2: Smooth $1$-periodic gluing and exact commutator identity.}
Fix a smooth cutoff $\chi \in C_c^\infty((-3/4, 3/4))$ satisfying $0 \le \chi \le 1$, $\chi \equiv 1$ on $[-1/4, 1/4]$, and $\sum_{k\in\mathbb{Z}} \chi(x_1 - k) \equiv 1$ on $\mathbb{R}$ (for instance, choose nonincreasing $\chi_0 \in C^\infty(\mathbb{R})$ with $\chi_0 \equiv 1$ on $(-\infty, 3/8]$, $\chi_0 \equiv 0$ on $[5/8, \infty)$, $\chi_0(\frac{1}{2}+s) + \chi_0(\frac{1}{2}-s) = 1$, and set $\chi(x_1) := \chi_0(|x_1|)$, which is compactly supported in $[-5/8, 5/8]\subset(-3/4, 3/4)$). Define the manifestly $1$-periodic approximate solution
\begin{equation}\label{eq:sec4-hatF}
\widehat{F}^{\varepsilon,\mathrm{per}}(t, x_1, v) := \sum_{k \in \mathbb{Z}} \chi(x_1 - k)\,F^{\varepsilon,(M)}(t, x_1 - k, v).
\end{equation}
For every $x_1 \in \mathbb{R}$, at most two adjacent indices $k$ satisfy $\chi(x_1 - k) \neq 0$, and for every such $k$ we have $|x_1 - k| < \frac{3}{4} < M - \frac{1}{2}$, so $F^{\varepsilon,(M)}(0, x_1 - k, v) = F_0^{\mathrm{tr}}(x_1 - k, v) = F_0^{\mathrm{tr}}(x_1, v)$ a.e.; hence $\widehat{F}^{\varepsilon,\mathrm{per}}(0) = F_0^{\mathrm{tr}}$ a.e.\ on $\mathbb{T}^1 \times \mathbb{R}^3$, and $\sup_{0\le t\le T}\|w_{q,\bar u}(\widehat{F}^{\varepsilon,\mathrm{per}}(t) - \mu)\|_{L^\infty} \le C_\beta \delta_0$.

To compute the Boltzmann residual $\widehat{R}^\varepsilon := (\partial_t + v_1\partial_{x_1})\widehat{F}^{\varepsilon,\mathrm{per}} - \varepsilon^{-1} Q(\widehat{F}^{\varepsilon,\mathrm{per}}, \widehat{F}^{\varepsilon,\mathrm{per}})$ along characteristics on $\mathbb{T}^1$, note that on the universal cover $\mathbb{R}\times\mathbb{R}^3$, along a.e.\ characteristic $s \mapsto (s, x_0 + s v_1, v)$, only finitely many terms in the locally finite sum~\eqref{eq:sec4-hatF} are nonzero on $[0, T]$, and each summand is the product of the smooth scalar $s\mapsto \chi(x_0 + s v_1 - k)$ with the absolutely continuous characteristic representative of $F^{\varepsilon,(M)}(\cdot, x_0 + \cdot v_1 - k, v)$ (Lemma~\ref{lem:mild-equiv}), so the classical product rule applies term by term without requiring spatial differentiability of $F^{\varepsilon,(M)}$. By $1$-periodicity it suffices to evaluate the resulting residual on $[0, 1]$, where $\widehat{F}^{\varepsilon,\mathrm{per}} = \chi F_1 + (1 - \chi) F_2$ with $F_1(t, x_1, v) = F^{\varepsilon,(M)}(t, x_1, v)$ and $F_2(t, x_1, v) = F^{\varepsilon,(M)}(t, x_1 - 1, v)$. Since $F_1, F_2$ both solve~\eqref{eq:boltz} on $\mathbb{R}$, differentiating along characteristics yields
\[
(\partial_t + v_1\partial_{x_1})\widehat{F}^{\varepsilon,\mathrm{per}} = v_1 \chi'(x_1)(F_1 - F_2) + \frac{1}{\varepsilon}\bigl(\chi Q(F_1, F_1) + (1-\chi) Q(F_2, F_2)\bigr).
\]
Meanwhile, expanding $Q(\chi F_1 + (1-\chi)F_2, \chi F_1 + (1-\chi)F_2)$ by bilinearity and symmetry and using $\chi - \chi^2 = \chi(1-\chi) = (1-\chi) - (1-\chi)^2$ gives the exact algebraic identity
\begin{equation}\label{eq:sec4-commutator}
\chi Q(F_1, F_1) + (1-\chi) Q(F_2, F_2) - Q\bigl(\chi F_1 + (1-\chi)F_2,\, \chi F_1 + (1-\chi)F_2\bigr) = \chi(1-\chi)\,Q(F_1 - F_2, F_1 - F_2).
\end{equation}
Therefore, on $[0, 1]$ (and vanishing a.e.\ on $[0, 1/4] \cup [3/4, 1]$),
\[
\widehat{R}^\varepsilon(t, x_1, v) = v_1 \chi'(x_1)\bigl(F_1 - F_2\bigr) + \frac{1}{\varepsilon}\chi(x_1)\bigl(1 - \chi(x_1)\bigr)\,Q(F_1 - F_2, F_1 - F_2).
\]
Using $|v_1|/\nu(v) \le (1 + |\bar u|)/\nu_0$ from~\eqref{eq:sec4-nu-bounds}, \eqref{eq:sec4-carleman}, and~\eqref{eq:sec4-shift-small} (valid on $[1/4, 3/4] \subset [-2, 2]$), we obtain for every $t \in [0, T]$:
\begin{equation}\label{eq:sec4-hatR-bound}
\bigl\|\nu^{-1} w_{q,\bar u} \widehat{R}^\varepsilon(t)\bigr\|_{L^\infty(\mathbb{T}^1\times\mathbb{R}^3)} \le \frac{C_3 \delta_0}{\varepsilon}\,e^{-\frac{2\gamma T + 2}{\varepsilon}}.
\end{equation}

\medskip
\noindent\textbf{Step 3: Defect contraction, nonnegativity, and periodic Euler identification.}
Writing $F^{\varepsilon,\mathbb{T}^1} = \widehat{F}^{\varepsilon,\mathrm{per}} + \widehat{W}^\varepsilon$ with $\widehat{W}^\varepsilon(0) = 0$, the exact same $X_\gamma$ contraction argument as in Step~2 of Theorem~\ref{thm:slab-contraction} (with $\widetilde{g}$ replaced by $\widehat{F}^{\varepsilon,\mathrm{per}} - \mu$ and $R^\varepsilon$ replaced by $\widehat{R}^\varepsilon$) yields a unique signed integral solution $F^{\varepsilon,\mathbb{T}^1}$ on $[0, T] \times \mathbb{T}^1 \times \mathbb{R}^3$ satisfying, at every $t \in [0, T]$,
\[
\bigl\|w_{q,\bar u} \widehat{W}^\varepsilon(t)\bigr\|_{L^\infty(\mathbb{T}^1\times\mathbb{R}^3)} \le 4 C_3 \delta_0\,e^{-\frac{\gamma T + 2}{\varepsilon}},
\]
together with uniqueness in the small ball, transverse evenness, and conservation of mass, momentum, and energy. Proposition~\ref{prop:nonneg} immediately yields $F^{\varepsilon,\mathbb{T}^1}(t) \ge 0$ a.e.\ for every $t \in [0, T]$. Combining the bound on $\widehat{W}^\varepsilon$ with~\eqref{eq:sec4-shift-small} on $[-1, 2]$ (using $\widehat{F}^{\varepsilon,\mathrm{per}} - F^{\varepsilon,(M)} = \sum_{k\in\{-1,0,1,2\}} \chi(x_1 - k)(F^{\varepsilon,(M)}(\cdot - k) - F^{\varepsilon,(M)})$ on $[-1, 2]$, where $k = 1$ evaluates~\eqref{eq:sec4-shift-small} at $x_1 \in (1/4, 7/4) \subset [-2, 2]$, $k = -1$ evaluates~\eqref{eq:sec4-shift-small} at $x_1 + 1 \in [0, 3/4) \subset [-2, 2]$, and $k = 2$ telescopes as $[F^{\varepsilon,(M)}(x_1 - 2) - F^{\varepsilon,(M)}(x_1 - 1)] + [F^{\varepsilon,(M)}(x_1 - 1) - F^{\varepsilon,(M)}(x_1)]$ with both $x_1 - 1 \in (1/4, 1]$ and $x_1 \in (5/4, 2]$ inside $[-2, 2]$) yields~\eqref{eq:sec4-unit-close}.

Finally, for~\textup{(ii)}, by finite speed of propagation of the small-BV Euler semigroup $K_t$ (\cite[Theorem~2.2(ii)]{CK2026}, with domain-of-dependence speed $\Lambda_\delta < \Lambda$), since $U_0^{(M)}(x_1 + 1) = U_0^{(M)}(x_1)$ on $[-M + \frac{1}{2}, M - \frac{1}{2}]$ and~\eqref{eq:sec4-M-choice} gives $M - \frac{1}{2} - \Lambda_\delta T > M - \frac{1}{2} - \Lambda T \ge \frac{7}{2} > 3$, we have $U^{(M)}(t, x_1 + 1) = U^{(M)}(t, x_1)$ for every $t \in [0, T]$ and a.e.\ $x_1 \in [-2, 2]$. Hence $U_{\mathrm{per}}(t, x_1) := U^{(M)}(t, x_1 \bmod 1)$ defines a $1$-periodic small-BV entropy solution of~\eqref{eq:euler} on $[0, T] \times \mathbb{T}^1$ whose Euler production measure $\mathcal{P}_{\mathbb{T}^1}$ agrees on $(0, T] \times (-1, 2)$ with that of $U^{(M)}$. To prove uniqueness among $1$-periodic small-BV entropy solutions on $[0, T] \times \mathbb{T}^1$ (and independence of $M$), note first that by the choice of $C_* \ge 4 C_{\mathrm{CK}} C_{\mathcal{M}}(2C_0 + 3)$ in Step~1, our constructed solution $U_{\mathrm{per}}$ itself obeys $\sup_{0\le t\le T}(\|U_{\mathrm{per}}(t) - \bar U\|_{L^\infty(\mathbb{T}^1)} + \mathrm{TV}_{\mathbb{T}^1}(U_{\mathrm{per}}(t))) \le \sup_{0\le t\le T} D_0(U^{(M)}(t)) \le \delta_0/4$. Let $\widetilde{U}_{\mathrm{per}} \in C([0, T]; L^1(\mathbb{T}^1))$ be any $1$-periodic small-BV entropy solution in the local semigroup class of~\cite[Theorem~2.2(ii)]{CK2026} with $\widetilde{U}_{\mathrm{per}}(0) = U_0$ and $\sup_{0\le t\le T}(\|\widetilde{U}_{\mathrm{per}}(t) - \bar U\|_{L^\infty(\mathbb{T}^1)} + \mathrm{TV}_{\mathbb{T}^1}(\widetilde{U}_{\mathrm{per}}(t))) \le \delta_0/4$. Fix the step size $\tau_0 := (8\Lambda_\delta)^{-1} > 0$. If $\widetilde{U}_{\mathrm{per}}(t_k) = U_{\mathrm{per}}(t_k)$ a.e.\ on $\mathbb{T}^1$ at $t_k \in [0, T]$, then for each center $x_0 \in \{0, \frac{1}{2}\}$ the $1$-periodic lifts agree at $t_k$ on the length-$1$ interval $[x_0 - \frac{1}{2}, x_0 + \frac{1}{2}]$ (whose truncation to $\bar U$ outside that interval has $D_0 \le 3\delta_0/4 \le \delta_0$). By~\cite[Theorem~2.2(ii)]{CK2026}, they agree a.e.\ on $[x_0 - \frac{1}{2} + \Lambda_\delta(t - t_k), x_0 + \frac{1}{2} - \Lambda_\delta(t - t_k)] \supset [x_0 - \frac{3}{8}, x_0 + \frac{3}{8}]$ for all $t \in [t_k, \min(T, t_k + \tau_0)]$. Since $[-\frac{3}{8}, \frac{3}{8}]$ and $[\frac{1}{8}, \frac{7}{8}]$ cover $\mathbb{T}^1$, we obtain $\widetilde{U}_{\mathrm{per}}(t) = U_{\mathrm{per}}(t)$ a.e.\ on $\mathbb{T}^1$ for all $t \in [t_k, \min(T, t_k + \tau_0)]$. Iterating $\lceil T/\tau_0 \rceil$ steps from $t_0 = 0$ proves $\widetilde{U}_{\mathrm{per}} = U_{\mathrm{per}}$ on $[0, T] \times \mathbb{T}^1$.
\end{proof}

To transfer the whole-line shock entropy production measure of~\cite{CK2026} onto $\mathbb{T}^1_L$ and $\mathbb{T}^1$, we compare the relative entropy balances of the periodic and whole-line Boltzmann solutions via smooth collar cutoffs (on $\mathbb{T}^1_L$) and a smooth $1$-periodic partition of unity (on $\mathbb{T}^1$). The proof of Corollary~\ref{cor:DH-transfer} is carried out in Appendix~\ref{app:nonneg}.

\begin{corollary}[Exponential transfer of kinetic collision entropy production]\label{cor:DH-transfer}
Let
\[
D_H(f) := \frac{1}{8}\iiint_{\mathbb{R}^3\times\mathbb{R}^3\times\mathbb{S}^2} |(v-v_*)\cdot\omega|\,\Phi_0(f'f_*', ff_*)\,d\omega\,dv_*\,dv \ge 0
\]
be the hard-sphere Boltzmann entropy production rate of~\cite[eqs.~(13.4) and~(13.6)]{CK2026} (with $c_* = 1/2$, where $\Phi_0(a, b) = (a - b)\log(a/b)$ for $a, b > 0$, $\Phi_0(0, 0) = 0$, and $\Phi_0(0, b) = \Phi_0(b, 0) = +\infty$ for $b > 0$).
\begin{enumerate}
\item[\textup{(i)}] Under Theorem~\ref{thm:slab-contraction}, for every $\chi \in C^1([0, T] \times \mathbb{T}^1_L)$,
\begin{equation}\label{eq:sec4-DH-slab}
\begin{aligned}
\biggl|\int_0^T\!\!\int_{\mathbb{T}^1_L} \chi\,\varepsilon^{-1} D_H(F^{\varepsilon,\mathrm{per}})\,dx_1\,dt &- \int_0^T\!\!\int_{-L/2}^{L/2} \chi\,\varepsilon^{-1} D_H(F^{\varepsilon,\mathbb{R}})\,dx_1\,dt\biggr| \\
&\le C\Bigl((L + T)\|\chi\|_\infty + T L\|\nabla_{t,x_1}\chi\|_\infty\Bigr)\,e^{-\frac{\gamma T/2 + c_{\mathrm{box}} L/2 + 1/4}{\varepsilon}},
\end{aligned}
\end{equation}
and the exterior production satisfies
\[
\int_0^T\!\!\int_{|x_1| > L/2} \varepsilon^{-1} D_H(F^{\varepsilon,\mathbb{R}})\,dx_1\,dt \le C T\,e^{-\frac{\gamma T/2 + c_{\mathrm{box}} L/2 + 1/4}{\varepsilon}}.
\]
In particular, at every fixed $T > 0$ and $L$, as $(\varepsilon, \ell) \to 0$ (with $\ell \ge \ell_0\varepsilon$, or $\ell = 0$ in the exact smooth case), $\varepsilon^{-1} D_H(F^{\varepsilon,\mathrm{per}})\,dx_1\,dt \rightharpoonup H_0(x_1)\,dx_1\,\delta_0(dt) + \mathcal{P}$ weakly against all $\chi \in C([0, T] \times \mathbb{T}^1_L)$.
\item[\textup{(ii)}] Under Theorem~\ref{thm:unit-gluing} (at fixed $T > 0$), as $(\varepsilon, \ell) \to 0$ (with $\ell \ge \ell_0\varepsilon$, or $\ell = 0$ in the exact smooth case), the finite nonnegative measures $\varepsilon^{-1} D_H(F^{\varepsilon,\mathbb{T}^1})\,dx_1\,dt$ converge weakly on $[0, T] \times \mathbb{T}^1$ against all $\chi \in C([0, T] \times \mathbb{T}^1)$ to $H_0(x_1)\,dx_1\,\delta_0(dt) + \mathcal{P}_{\mathbb{T}^1}$.
\end{enumerate}
\end{corollary}

\begin{remark}[Arbitrary background velocity $\bar u \in \mathbb{R}$ and unshifted Gaussian tails]\label{rem:galilean-periodic}
Working directly in the laboratory spatial coordinate $x_1$ with the shifted weight $w_{q,\bar u}(v) = e^{q|v - \bar u e_1|^2}$, the enlarged kinetic comparison speed $\Lambda$ from Section~\ref{sec:decay} (which accounts for $|\bar u|$), and the laboratory drift bound $|v_1|/\nu(v) \le (1 + |\bar u|)/\nu_0$ keeps both the fixed laboratory strip $[-L/2, L/2]$ in Theorem~\ref{thm:slab-contraction} and the fixed periodic truncations in Theorem~\ref{thm:unit-gluing} exact for arbitrary $\bar u \in \mathbb{R}$, without moving the agreement window. Moreover, because $q = \frac{1}{4\bar\theta} + \beta$ satisfies $2\beta_{\mathrm{DHM}} = \frac{1}{4\bar\theta} < q$, completing the square gives $q|v - \bar u e_1|^2 - 2\beta_{\mathrm{DHM}}|v|^2 \ge -\frac{q^2}{\beta}|\bar u|^2$, so the shifted $L^\infty_{q,\bar u}$ bound directly implies the unshifted Gaussian bound $\|e^{2\beta_{\mathrm{DHM}}|v|^2} F^{\varepsilon,\mathrm{per}}(t)\|_{L^\infty} \le C(\bar U, \beta)$ required by~\cite{DHM2025}, while~\eqref{eq:sec4-gauss-unshifted} supplies the unshifted velocity-tail exponent $q' = \frac{3}{4}q$ used in Section~\ref{sec:micro}. This completes the proof of Theorem~\ref{thm:kinetic-bridge}\textup{(ii)}--\textup{(iii)}.
\end{remark}

\section{Microscopic Hard-Sphere Limit and Emergence of Shock Entropy Production}\label{sec:micro}

We now pass from the periodic Boltzmann solutions of Section~\ref{sec:periodic} to the three-dimensional deterministic hard-sphere dynamics of~\cite{DHM2025}, completing the proofs of Theorems~\ref{thm:large-box}, \ref{thm:unit-torus}, and~\ref{thm:micro-entropy}. Throughout this section, $F^{\varepsilon,\mathrm{per}}$ denotes either the large-box solution on $[0,T]\times\mathbb{T}^1_L\times\mathbb{R}^3$ from Theorem~\ref{thm:slab-contraction} (with $L\ge C_*(T+R+1)\ge 1$) or the unit-torus solution on $[0,T]\times\mathbb{T}^1\times\mathbb{R}^3$ from Theorem~\ref{thm:unit-gluing} (setting $L=1$), and $U$ denotes the corresponding Euler entropy solution ($K_t U_0$ on $[-L/2,L/2]$ or $K_t^{\mathbb{T}^1} U_0$ on $\mathbb{T}^1$).

\subsection{Isotropic Rescaling into the Long-Time Boltzmann--Grad Theorem}\label{subsec:dhm-bridge}

Recall the mean mass density $\bar M = L^{-1}\int_{\mathbb{T}^1_L\times\mathbb{R}^3} F_0^{\mathrm{tr}}(x_1, v)\,dv\,dx_1 = \bar\rho + O(\delta_0) > 0$ from~\eqref{eq:mean-mass} (computed from the actual periodic initial trace $F_0^{\mathrm{tr}}$, i.e.\ $M_{\phi_\ell * U_0}$ or $M_{U_0}$ in case~\textup{(a)}, and $\phi_\ell * F_0$ or $\phi_\ell * F_0^{\mathrm{per}}$ in case~\textup{(b)}) and the isotropically rescaled unit-torus density on $\mathbb{T}^3 = (\mathbb{R}/\mathbb{Z})^3$,
\begin{equation}\label{eq:sec5-n-def}
n(\tilde t, \tilde x, v) := \frac{1}{\bar M}\,F^{\varepsilon,\mathrm{per}}(L\tilde t, L\tilde x_1, v), \qquad (\tilde t, \tilde x, v) \in [0, \tilde t_{\mathrm{fin}}] \times \mathbb{T}^3 \times \mathbb{R}^3, \qquad \tilde t_{\mathrm{fin}} := \frac{T}{L}.
\end{equation}

\begin{proposition}[Boltzmann--Grad rescaling and propagation of chaos across shocks]\label{prop:dhm-bridge}
Under the hypotheses and scaling window~\eqref{eq:param-window-large} of Theorem~\ref{thm:large-box} (respectively~\eqref{eq:param-window-unit} of Theorem~\ref{thm:unit-torus}), the rescaled density~\eqref{eq:sec5-n-def} satisfies all hypotheses of~\cite[Theorem~1]{DHM2025} with $d = 3$, $\beta_{\mathrm{DHM}} := \frac{1}{8\bar\theta}$, $\alpha = \frac{\bar M L}{\varepsilon}$, $\tilde t_{\mathrm{fin}} = \frac{T}{L}$, and $A = C_A \max(1, L/\ell)$ (with $\ell$ replaced by $r$ in the unmollified smooth case, so $A = C_A\max(1, L/r)$). Consequently, uniformly in $t \in [0, T]$ and $1 \le s \le |\log\varepsilon_{\mathrm{HS}}|$,
\begin{equation}\label{eq:sec5-dhm-chaos}
\Bigl\|\tilde f_s(t/L, \cdot) - n(t/L)^{\otimes s}\,\mathbf{1}_{\mathcal{D}_s}\Bigr\|_{L^1(\mathbb{T}^{3s}\times\mathbb{R}^{3s})} \le \varepsilon_{\mathrm{HS}}^\theta,
\end{equation}
and removing the hard-core exclusion indicator $\mathbf{1}_{\mathcal{D}_s}$ incurs at most
\begin{equation}\label{eq:sec5-excl}
\Bigl\|\tilde f_s(t/L, \cdot) - n(t/L)^{\otimes s}\Bigr\|_{L^1(\mathbb{T}^{3s}\times\mathbb{R}^{3s})} \le \varepsilon_{\mathrm{HS}}^\theta + 5 s^2 \varepsilon_{\mathrm{HS}}^3.
\end{equation}
In particular, Theorems~\ref{thm:large-box}\textup{(i)} and~\ref{thm:unit-torus}\textup{(i)} hold.
\end{proposition}

\begin{proof}
We verify each hypothesis of~\cite[Theorem~1, eqs.~(1.15)--(1.17)]{DHM2025}:
\begin{enumerate}
\item \emph{Nonnegativity, unit mass, and exact collision kernel:} By Proposition~\ref{prop:nonneg}, $n(\tilde t) \ge 0$ a.e.\ for each $\tilde t \in [0, \tilde t_{\mathrm{fin}}]$; by~\eqref{eq:mean-mass} and~\eqref{eq:sec5-n-def}, $\int_{\mathbb{T}^3\times\mathbb{R}^3} n_0(\tilde x, v)\,d\tilde x\,dv = 1$. Since $F^{\varepsilon,\mathrm{per}}$ solves~\eqref{eq:boltz} with $c_* = 1/2$, the chain rule under $(t, x) = (L\tilde t, L\tilde x)$ and the exact identity~\eqref{eq:Q-match} give
\[
(\partial_{\tilde t} + v\cdot\nabla_{\tilde x}) n = \frac{L}{\bar M}(\partial_t + v_1\partial_{x_1})F^{\varepsilon,\mathrm{per}} = \frac{L}{\bar M\varepsilon} Q(F^{\varepsilon,\mathrm{per}}, F^{\varepsilon,\mathrm{per}}) = \frac{\bar M L}{\varepsilon} Q_{\mathrm{DHM}}(n, n) = \alpha\,Q_{\mathrm{DHM}}(n, n).
\]
\item \emph{Uniform Gaussian bound and initial gradient:} Since $2\beta_{\mathrm{DHM}} = \frac{1}{4\bar\theta} < q < \frac{1}{2\bar\theta}$, by Theorem~\ref{thm:kinetic-bridge}\textup{(ii)}--\textup{(iii)} and Remark~\ref{rem:galilean-periodic} (valid for arbitrary $\bar u \in \mathbb{R}$) we have uniformly in $\tilde t \in [0, \tilde t_{\mathrm{fin}}]$,
\[
\bigl\|e^{2\beta_{\mathrm{DHM}}|v|^2} n(\tilde t)\bigr\|_{L^\infty(\mathbb{T}^3\times\mathbb{R}^3)} \le C(\bar U, \beta) = O(1).
\]
For the initial spatial gradient of the actual trace $F_0^{\mathrm{tr}}$, in case~\textup{(a)} we have $\|\partial_{x_1}(\phi_\ell * U_0)\|_{L^\infty} \le C\ell^{-1}\mathrm{TV}(U_0)$ (or $\le r^{-1}\mathrm{TV}(U_0)$ in the unmollified smooth case, where $\ell = 0$ and $r \in (0, 1]$), and since $|\theta - \bar\theta| \le C\delta_0$ implies $\frac{1}{2\theta} > q > 2\beta_{\mathrm{DHM}}$, differentiating $M_U(v)$ in $x_1$ gives $\|e^{2\beta_{\mathrm{DHM}}|v|^2}\partial_{x_1} F_0^{\mathrm{tr}}\|_{L^\infty} \le C(\bar U, \beta)\|\partial_{x_1} U\|_{L^\infty}$. In case~\textup{(b)} we have $\|w_{q,\bar u}\partial_{x_1} F_0^{\mathrm{tr}}\|_{L^\infty} \le \|\partial_{x_1}\phi_\ell\|_{L^1}\|w_{q,\bar u}(F_0^{\mathrm{raw}} - \mu)\|_{L^\infty} \le C\ell^{-1}\delta_0$ (where $F_0^{\mathrm{raw}} = F_0$ on $\mathbb{T}^1_L$ and $F_0^{\mathrm{per}}$ on $\mathbb{T}^1$), which likewise controls $e^{2\beta_{\mathrm{DHM}}|v|^2}\partial_{x_1} F_0^{\mathrm{tr}}$ by Remark~\ref{rem:galilean-periodic}. By the chain rule $\nabla_{\tilde x} n_0(\tilde x, v) = L\bar M^{-1} (\partial_{x_1} F_0^{\mathrm{tr}}(L\tilde x_1, v), 0, 0)$, we obtain
\[
\max\Bigl(\sup_{\tilde t\in[0, \tilde t_{\mathrm{fin}}]}\bigl\|e^{2\beta_{\mathrm{DHM}}|v|^2} n(\tilde t)\bigr\|_{L^\infty},\; \bigl\|e^{2\beta_{\mathrm{DHM}}|v|^2} \nabla_{\tilde x} n_0\bigr\|_{L^\infty}\Bigr) \le C_A \max\Bigl(1, \frac{L}{\ell}\Bigr) =: A
\]
(with $\ell$ replaced by $r$ in the unmollified smooth case, so $A = C_A \max(1, L/r)$).
\item \emph{Scaling window~\eqref{eq:dhm-window-intro}:} In the large-box regime $L \ge C_*(T + R + 1) \ge \max(1, T)$, we have $\tilde t_{\mathrm{fin}} = T/L \le 1$, so $\max(1, \alpha)\max(1, A)\max(1, \tilde t_{\mathrm{fin}}) \le C \frac{L}{\varepsilon}\max(1, \frac{L}{\ell})$ (equal to $C\frac{L^2}{\varepsilon\ell}$ for $\ell \in [\ell_0\varepsilon, 1]$, and $C\frac{L}{\varepsilon}\max(1, \frac{L}{r})$ in the unmollified smooth case). In the fixed-torus regime $L = 1$, $\tilde t_{\mathrm{fin}} = T$, so $\max(1, \alpha)\max(1, A)\max(1, \tilde t_{\mathrm{fin}}) \le C\frac{\max(1, T)}{\varepsilon}\max(1, \frac{1}{\ell})$ (with $\ell$ replaced by $r$ in the exact smooth case). Choosing $c_{\mathrm{dhm}} > 0$ sufficiently small ensures~\cite[eq.~(1.16)]{DHM2025} holds under~\eqref{eq:param-window-large} and~\eqref{eq:param-window-unit}, so~\cite[Theorem~1, eq.~(1.18)]{DHM2025} yields~\eqref{eq:sec5-dhm-chaos}.
\end{enumerate}

To eliminate $\mathbf{1}_{\mathcal{D}_s}$ uniformly up to $s \le |\log\varepsilon_{\mathrm{HS}}|$, let $\rho_n(\tilde t, \tilde x) := \int_{\mathbb{R}^3} n(\tilde t, \tilde x, v)\,dv$. By mass conservation, $\int_{\mathbb{T}^3} \rho_n(\tilde t, \tilde x)\,d\tilde x = 1$, while $\|\rho_n(\tilde t)\|_{L^\infty(\mathbb{T}^3)} = \bar M^{-1}\|\rho^{\varepsilon,\mathrm{per}}(L\tilde t)\|_{L^\infty} \le 2$ for small $\delta_0$. Since $\mathbb{T}^{3s}\setminus \mathcal{D}_s \subset \bigcup_{1\le i < j \le s} \{|\tilde x_i - \tilde x_j| \le \varepsilon_{\mathrm{HS}}\}$, integrating the remaining $s - 2$ factors to $1$ identically gives
\[
\begin{aligned}
\int_{\mathbb{T}^{3s}\times\mathbb{R}^{3s}} \prod_{k=1}^s n(\tilde t, z_k)\,\bigl(1 - \mathbf{1}_{\mathcal{D}_s}(z_s)\bigr)\,dz_s
&\le \binom{s}{2}\iint_{|\tilde x_1 - \tilde x_2| \le \varepsilon_{\mathrm{HS}}} \rho_n(\tilde t, \tilde x_1)\rho_n(\tilde t, \tilde x_2)\,d\tilde x_1\,d\tilde x_2 \\
&\le \binom{s}{2} \cdot 2 \cdot \frac{4\pi}{3}\varepsilon_{\mathrm{HS}}^3 \le 5 s^2 \varepsilon_{\mathrm{HS}}^3,
\end{aligned}
\]
proving~\eqref{eq:sec5-excl}.

Finally, to deduce~\eqref{eq:chaos-euler} and~\eqref{eq:chaos-unit} for fixed $s \ge 1$, change variables $x_j = L\tilde x_j$ in~\eqref{eq:fs-phys} to obtain
\[
\bigl\|f_s^{\mathrm{phys}}(t) - (F^{\varepsilon,\mathrm{per}}(t))^{\otimes s}\bigr\|_{L^1((\mathbb{T}^3_L\times\mathbb{R}^3)^s)} = (\bar M L^3)^s \bigl\|\tilde f_s(t/L) - n(t/L)^{\otimes s}\bigr\|_{L^1} \le (\bar M L^3)^s\bigl(\varepsilon_{\mathrm{HS}}^\theta + 5 s^2 \varepsilon_{\mathrm{HS}}^3\bigr).
\]
For the kinetic-to-Euler error, write $G_{\mathrm{lim}}^\varepsilon(t) := M_{U(t)} + K_0(t/\varepsilon)$ (with $K_0 \equiv 0$ in case~\textup{(a)}). Since $\|w_{q,\bar u}^{-1}\|_H < \infty$ (as $2q > \frac{1}{2\bar\theta}$) and $\|(1 + |v|^2) h\|_{L^1_v} \le C(\bar U)\|h\|_H$ by Cauchy--Schwarz, combining~\eqref{eq:sec4-per-vs-R} on $[-L/2, L/2]$ (respectively~\eqref{eq:sec4-unit-close} on $\mathbb{T}^1$, where $L = 1$) with~\cite[Theorem~2.2, eq.~(2.19)]{CK2026} (in the exact unmollified smooth case $\ell = 0$), \cite[Supplementary Theorem~2.5, eq.~(2.31)]{CK2026} (in mollified case~\textup{(a)}), and~\cite[Theorem~2.2, eq.~(2.19) and \S2.6, eq.~(2.44)]{CK2026} (in case~\textup{(b)}, noting that replacing $K_\ell$ by $K_0$ costs at most $C\ell e^{-ct/\varepsilon}\mathrm{TV}_x(F_0; H_{3\varrho/2})$) yields the $L^1(\Omega_x; H)$ (and hence $(1 + |v|^2) L^1(\Omega_x\times\mathbb{R}^3)$) bound
\begin{equation}\label{eq:sec5-kin-to-euler}
\sup_{t\in[0, T]} \bigl\|F^{\varepsilon,\mathrm{per}}(t) - G_{\mathrm{lim}}^\varepsilon(t)\bigr\|_{L^1(\Omega_x; H)} \le C\Bigl(\omega_T(\varepsilon) + \ell + L\,e^{-\frac{\gamma T + c_{\mathrm{box}} L + 1/2}{\varepsilon}}\Bigr)
\end{equation}
(with $\ell = 0$ in the exact smooth case, and the last term replaced by $e^{-(\gamma T + 1)/\varepsilon}$ on $\mathbb{T}^1$). Note that $L e^{-c_{\mathrm{box}} L/\varepsilon} \le (e c_{\mathrm{box}})^{-1}\varepsilon$ vanishes uniformly in $L \ge 1$ as $\varepsilon \to 0$. Using the telescoping inequality $\|A^{\otimes s} - B^{\otimes s}\|_{L^1} \le s \max(\|A\|_{L^1}, \|B\|_{L^1})^{s-1} \|A - B\|_{L^1}$ on $([-L/2, L/2]\times\mathbb{T}^2_L\times\mathbb{R}^3)^s$ (where $\|A\|_{L^1}, \|B\|_{L^1} \le C L^3$ and $\|A - B\|_{L^1} = L^2 \|A - B\|_{L^1(\Omega_x\times\mathbb{R}^3)}$, so dividing by $L^{3s}$ produces $s C^{s-1} L^{-1}\|A - B\|_{L^1(\Omega_x\times\mathbb{R}^3)}$) together with the exponential decay
\[\|K_0(t/\varepsilon)\|_{L^1(\Omega_x; H)} \le C L\,\delta_0 e^{-ct/\varepsilon}\]
(\cite[eq.~(2.13)]{CK2026}, noting that dividing by $L$ in the $L^{-3s}$-normalized norm removes any $L$-factor) immediately yields~\eqref{eq:chaos-euler} (both normalized by $L^{-3s}$ for fixed or slowly growing $L$, and unnormalized at every fixed $L$) and~\eqref{eq:chaos-unit}.
\end{proof}

If one also requires continuity of $n$ and $\nabla_{\tilde x} n$ and differentiability of $n$ along characteristics (as stated in the Euclidean counterpart~\cite{DHM2024}), a fixed-scale velocity smoothing and finite-packing-sum passage transfers~\eqref{eq:sec5-dhm-chaos} to $n$ with zero loss in the scaling window; see Remark~\ref{rem:dhm-reg} in Appendix~\ref{app:micro}.

\subsection{Exact Microscopic Energy Conservation, Moment Upgrade, and Empirical Fluid Fields}\label{subsec:moments-emp}

Because~\eqref{eq:sec5-excl} bounds $\tilde f_s - n^{\otimes s}$ only in unweighted $L^1$, we need a microscopic tail estimate to recover the kinetic energy moment $|v|^2\tilde f_1$ and the empirical energy variance $|v_1|^2|v_2|^2\tilde f_2$ without cutting off large velocities. We get both from almost-sure conservation of the hard-sphere Hamiltonian $H_N(\tilde t):=\sum_{j=1}^N|v_j(\tilde t)|^2=H_N(0)$ and of $\widetilde H_N(\tilde t)^2=(N+H_N(\tilde t))^2$. Combining these conserved quantities with the grand-canonical initial dominance $\tilde f_s(0)\le n_0^{\otimes s}$ and Scheff\'e-type tail splitting closes the bounds.

\begin{proposition}[Quantitative moment upgrade via $H_N$ and $\widetilde H_N^2$]\label{prop:moment-upgrade}
Under Proposition~\ref{prop:dhm-bridge}, let $\bar N := \alpha \varepsilon_{\mathrm{HS}}^{-2}$. Uniformly in $\tilde t \in [0, \tilde t_{\mathrm{fin}}]$,
\begin{align}
\bigl\|(1 + |v|^2)\bigl(\tilde f_1(\tilde t) - n(\tilde t)\bigr)\bigr\|_{L^1(\mathbb{T}^3\times\mathbb{R}^3)} &\le C\,|\log\varepsilon_{\mathrm{HS}}|\,\varepsilon_{\mathrm{HS}}^\theta, \label{eq:sec5-mom1} \\
\frac{1}{\bar N}\int_{\mathbb{T}^3\times\mathbb{R}^3} (1 + |v|^4)\,\tilde f_1(\tilde t, z)\,dz &\le C\,|\log\varepsilon_{\mathrm{HS}}|^2\,\varepsilon_{\mathrm{HS}}^\theta, \label{eq:sec5-diag} \\
\bigl\|(1 + |v_1|^2)(1 + |v_2|^2)\bigl(\tilde f_2(\tilde t) - n(\tilde t)^{\otimes 2}\bigr)\bigr\|_{L^1(\mathbb{T}^6\times\mathbb{R}^6)} &\le C\,|\log\varepsilon_{\mathrm{HS}}|^2\,\varepsilon_{\mathrm{HS}}^\theta, \label{eq:sec5-mom2}
\end{align}
where $C$ depends only on $\bar U$, $\beta$, and $\theta$.
\end{proposition}

\begin{proof}
\textbf{Step 1: Grand-canonical initial dominance.}
By~\cite[Definition~1.3, eqs.~(1.9)--(1.10) and~(1.13)]{DHM2025}, for every $s \ge 1$ and $z_s \in \mathcal{D}_s$, using the elementary inclusion $\mathbf{1}_{\mathcal{D}_{s+n}}(z_1, \dots, z_{s+n}) \le \mathbf{1}_{\mathcal{D}_n}(z_{s+1}, \dots, z_{s+n})$, we have pointwise
\begin{equation}\label{eq:sec5-gc-dom}
\begin{aligned}
\tilde f_s(0, z_s)
&= \frac{1}{Z}\prod_{j=1}^s n_0(z_j) \sum_{n=0}^\infty \frac{\bar N^n}{n!}\int_{\mathbb{T}^{3n}\times\mathbb{R}^{3n}} \prod_{k=s+1}^{s+n} n_0(z_k)\,\mathbf{1}_{\mathcal{D}_{s+n}}(z_{s+n})\,dz_{s+1}\cdots dz_{s+n} \\
&\le \prod_{j=1}^s n_0(z_j).
\end{aligned}
\end{equation}
Moreover, directly from the combinatorial definition of $\tilde f_1, \tilde f_2$ in~\cite[eqs.~(1.11) and~(1.13)]{DHM2025}, for any nonnegative (or suitably integrable) measurable function $\phi : \mathbb{T}^3\times\mathbb{R}^3 \to \mathbb{R}$,
\begin{equation}\label{eq:sec5-emp-id}
\begin{aligned}
\mathbb{E}\!\left[\frac{1}{\bar N}\sum_{j=1}^N \phi(z_j(\tilde t))\right] &= \int \phi\,\tilde f_1(\tilde t)\,dz, \\
\mathbb{E}\!\left[\frac{1}{\bar N^2}\sum_{\substack{1\le i,j\le N \\ i\neq j}} \phi(z_i(\tilde t))\phi(z_j(\tilde t))\right] &= \iint \phi(z_1)\phi(z_2)\,\tilde f_2(\tilde t)\,dz_1\,dz_2.
\end{aligned}
\end{equation}

\medskip
\noindent\textbf{Step 2: First-moment Scheff\'e tail splitting from $H_N(\tilde t) = H_N(0)$.}
Since the deterministic hard-sphere flow is globally well-defined for almost every initial configuration with respect to the grand canonical law (\cite[Proposition~1.2]{DHM2025}) and elastic collisions preserve $H_N(\tilde t) = \sum_{j=1}^N |v_j(\tilde t)|^2$ for almost every trajectory,~\eqref{eq:sec5-emp-id}, \eqref{eq:sec5-gc-dom} at $s = 1$, and exact energy conservation of the Boltzmann solution $n(\tilde t)$ yield
\[
\begin{aligned}
\int_{\mathbb{T}^3\times\mathbb{R}^3} |v|^2 \tilde f_1(\tilde t)\,dz
&= \mathbb{E}\!\left[\frac{H_N(\tilde t)}{\bar N}\right] = \mathbb{E}\!\left[\frac{H_N(0)}{\bar N}\right] \\
&= \int_{\mathbb{T}^3\times\mathbb{R}^3} |v|^2 \tilde f_1(0)\,dz \le \int_{\mathbb{T}^3\times\mathbb{R}^3} |v|^2 n_0\,dz = \int_{\mathbb{T}^3\times\mathbb{R}^3} |v|^2 n(\tilde t)\,dz.
\end{aligned}
\]
For any cutoff radius $V_{\mathrm{cut}} \ge 1$, subtracting $\int_{|v|\le V_{\mathrm{cut}}} |v|^2 \tilde f_1(\tilde t)$ from both sides yields the tail bound
\[
\int_{|v| > V_{\mathrm{cut}}} |v|^2 \tilde f_1(\tilde t)\,dz \le \int_{|v| > V_{\mathrm{cut}}} |v|^2 n(\tilde t)\,dz + V_{\mathrm{cut}}^2 \|\tilde f_1(\tilde t) - n(\tilde t)\|_{L^1}.
\]
Consequently,
\[
\int_{\mathbb{T}^3\times\mathbb{R}^3} |v|^2 |\tilde f_1(\tilde t) - n(\tilde t)|\,dz \le 2 V_{\mathrm{cut}}^2 \|\tilde f_1(\tilde t) - n(\tilde t)\|_{L^1} + 2\int_{|v| > V_{\mathrm{cut}}} |v|^2 n(\tilde t)\,dz.
\]
Since $n(\tilde t, \tilde x, v) \le C e^{-2\beta_{\mathrm{DHM}}|v|^2}$, we have $\int_{|v|>V_{\mathrm{cut}}} |v|^2 n(\tilde t)\,dz \le C V_{\mathrm{cut}}^3 e^{-2\beta_{\mathrm{DHM}} V_{\mathrm{cut}}^2}$. Choosing $V_{\mathrm{cut}} := \sqrt{\frac{\theta}{\beta_{\mathrm{DHM}}}|\log\varepsilon_{\mathrm{HS}}|}$ (so $e^{-2\beta_{\mathrm{DHM}} V_{\mathrm{cut}}^2} = \varepsilon_{\mathrm{HS}}^{2\theta}$ and $V_{\mathrm{cut}}^3 e^{-2\beta_{\mathrm{DHM}} V_{\mathrm{cut}}^2} = O(|\log\varepsilon_{\mathrm{HS}}|^{3/2}\varepsilon_{\mathrm{HS}}^{2\theta}) \ll \varepsilon_{\mathrm{HS}}^\theta$) and applying~\eqref{eq:sec5-excl} at $s = 1$ gives~\eqref{eq:sec5-mom1}.

\medskip
\noindent\textbf{Step 3: Second-moment upgrade from $\widetilde H_N(\tilde t)^2 = \widetilde H_N(0)^2$.}
Define the almost-surely conserved microscopic quantity $\widetilde H_N(\tilde t) := \sum_{j=1}^N (1 + |v_j(\tilde t)|^2) = N + H_N(\tilde t) = \widetilde H_N(0)$. Using $\widetilde H_N(\tilde t)^2 = \widetilde H_N(0)^2$ together with~\eqref{eq:sec5-emp-id}, \eqref{eq:sec5-gc-dom} at $s = 1, 2$, and conservation of mass and kinetic energy for $n(\tilde t)$ gives
\[
\begin{aligned}
\frac{1}{\bar N}\int (1 + |v|^2)^2 \tilde f_1(\tilde t)\,dz &+ \iint (1 + |v_1|^2)(1 + |v_2|^2) \tilde f_2(\tilde t)\,dz_1\,dz_2 \\
&= \mathbb{E}\!\left[\frac{\widetilde H_N(\tilde t)^2}{\bar N^2}\right] = \mathbb{E}\!\left[\frac{\widetilde H_N(0)^2}{\bar N^2}\right] \\
&= \frac{1}{\bar N}\int (1 + |v|^2)^2 \tilde f_1(0)\,dz + \iint (1 + |v_1|^2)(1 + |v_2|^2) \tilde f_2(0)\,dz_1\,dz_2 \\
&\le \frac{C_4}{\bar N} + \left(\int (1 + |v|^2) n_0\,dz\right)^2 \\
&= \frac{C_4}{\bar N} + \iint (1 + |v_1|^2)(1 + |v_2|^2) n(\tilde t)^{\otimes 2}\,dz_1\,dz_2.
\end{aligned}
\]
Let $B_{\mathrm{cut}} := \{|v| \le V_{\mathrm{cut}}\}$ with the same $V_{\mathrm{cut}} = \sqrt{\frac{\theta}{\beta_{\mathrm{DHM}}}|\log\varepsilon_{\mathrm{HS}}|}$. Subtracting $\iint_{B_{\mathrm{cut}} \times B_{\mathrm{cut}}} (1 + |v_1|^2)(1 + |v_2|^2) \tilde f_2(\tilde t)$ from both sides gives
\[
\begin{aligned}
\frac{1}{\bar N}\int (1 + |v|^2)^2 \tilde f_1(\tilde t)\,dz &+ \iint_{(B_{\mathrm{cut}}\times B_{\mathrm{cut}})^c} (1 + |v_1|^2)(1 + |v_2|^2) \tilde f_2(\tilde t)\,dz_1\,dz_2 \\
&\le \frac{C_4}{\bar N} + \iint_{(B_{\mathrm{cut}}\times B_{\mathrm{cut}})^c} (1 + |v_1|^2)(1 + |v_2|^2) n(\tilde t)^{\otimes 2}\,dz_1\,dz_2 \\
&\quad + (1 + V_{\mathrm{cut}}^2)^2 \bigl\|\tilde f_2(\tilde t) - n(\tilde t)^{\otimes 2}\bigr\|_{L^1(\mathbb{T}^6\times\mathbb{R}^6)}.
\end{aligned}
\]
Since $\alpha = \bar M L/\varepsilon \ge \bar\rho/2$ (as $L \ge 1$ and $\varepsilon \le 1$) and we may take $\theta \in (0, 1]$ without loss of generality, $\bar N^{-1} = \varepsilon_{\mathrm{HS}}^2/\alpha \le (2/\bar\rho)\varepsilon_{\mathrm{HS}}^2 \ll \varepsilon_{\mathrm{HS}}^\theta$, while the Gaussian tail on $(B_{\mathrm{cut}}\times B_{\mathrm{cut}})^c$ is $O(|\log\varepsilon_{\mathrm{HS}}|^{3/2}\varepsilon_{\mathrm{HS}}^{2\theta}) \ll \varepsilon_{\mathrm{HS}}^\theta$. Hence every term on the right-hand side is bounded by $C |\log\varepsilon_{\mathrm{HS}}|^2 \varepsilon_{\mathrm{HS}}^\theta$ by~\eqref{eq:sec5-excl} at $s = 2$. Since both terms on the left-hand side are nonnegative (and $1 + |v|^4 \le (1 + |v|^2)^2$), this simultaneously yields~\eqref{eq:sec5-diag} and the $(1 + |v_1|^2)(1 + |v_2|^2)$ tail control on $(B_{\mathrm{cut}}\times B_{\mathrm{cut}})^c$, which together with the bound on $B_{\mathrm{cut}} \times B_{\mathrm{cut}}$ directly proves~\eqref{eq:sec5-mom2}.
\end{proof}

\begin{proposition}[Empirical fluid fields and projected empirical entropy production]\label{prop:emp-fields}
Under Theorem~\ref{thm:large-box} (or Theorem~\ref{thm:unit-torus}, with $L = 1$):
\begin{enumerate}
\item[\textup{(i)}] Uniformly in $t \in [0, T]$ and bounded measurable $\psi : \mathbb{T}^3_L \to \mathbb{R}$, the untruncated empirical fluid fields~\eqref{eq:emp-fields} satisfy
\begin{equation}\label{eq:sec5-emp-L2}
\mathbb{E}\!\left[\left|U_{\mathrm{em}}(t)[\psi] - \frac{1}{L^3}\int_{\mathbb{T}^3_L} \psi(x)\,\mathcal{M} F^{\varepsilon,\mathrm{per}}(t, x_1)\,dx\right|^2\right] \le C\,\|\psi\|_\infty^2\,|\log\varepsilon_{\mathrm{HS}}|^2\,\varepsilon_{\mathrm{HS}}^\theta.
\end{equation}
In particular,~\eqref{eq:moment-large}, \eqref{eq:emp-conv-large}, and Theorem~\ref{thm:unit-torus}\textup{(ii)} hold.
\item[\textup{(ii)}] For any \emph{fixed} $T > 0$ and \emph{fixed} domain $\Omega_x \in \{\mathbb{T}^1_L, \mathbb{T}^1\}$, define the mesoscopically spatially coarse-grained empirical fluid field on $\Omega_x$ via periodic convolution (identifying $x_1 - x_{j,1}(t)$ in $(-L/2, L/2]$ modulo $L$ for $\eta_1 < L/2$),
\[
\hat U_{N,\eta_1}(t, x_1) := \frac{\bar M L}{\bar N}\sum_{j=1}^N \phi_{\eta_1}^{\mathrm{per}}(x_1 - x_{j,1}(t))\begin{pmatrix} 1 \\ v_{j,1}(t) \\ \frac{1}{2}|v_j(t)|^2 \end{pmatrix}, \qquad \eta_1 := \varepsilon_{\mathrm{HS}}^{\theta/6}.
\]
Then $\mathbb{E}\bigl[\|\hat U_{N,\eta_1} - U\|_{L^1([0, T]\times\Omega_x)}\bigr] \to 0$. Moreover, letting $\Pi_{\delta_{\mathrm{st}}}$ denote the nearest-point Euclidean projection onto a compact convex ball $\mathcal{U}_{\delta_{\mathrm{st}}} = \{V : |V - \bar U| \le \delta_{\mathrm{st}}\}$ containing the range of $U$ (on which $\rho,\theta > 0$ and $(\eta, q)$ are smooth), for every $\chi \in C^1([0, T]\times\Omega_x)$,
\begin{equation}\label{eq:sec5-proj-emp-ent}
\begin{aligned}
\mathbb{E}\!\biggl[\biggl|&\int_{\Omega_x}\bigl(\chi(0)\eta(\Pi_{\delta_{\mathrm{st}}}\hat U_{N,\eta_1}(0)) - \chi(T)\eta(\Pi_{\delta_{\mathrm{st}}}\hat U_{N,\eta_1}(T))\bigr)\,dx_1 \\
&\quad + \int_0^T\!\!\int_{\Omega_x}\bigl(\partial_t\chi\,\eta(\Pi_{\delta_{\mathrm{st}}}\hat U_{N,\eta_1}) + \partial_{x_1}\chi\,q(\Pi_{\delta_{\mathrm{st}}}\hat U_{N,\eta_1})\bigr)\,dx_1\,dt - \int_{[0,T]\times\Omega_x}\chi\,d\mathcal{P}\biggr|\biggr] \longrightarrow 0.
\end{aligned}
\end{equation}
Notice that $\eta(\Pi_{\delta_{\mathrm{st}}}\hat U_{N,\eta_1})$ and $q(\Pi_{\delta_{\mathrm{st}}}\hat U_{N,\eta_1})$ form a purely macroscopic empirical fluid entropy pair (distinct from the one-particle kinetic $H$-functional $\mathcal{H}_1[\widehat f_1]$ of Theorem~\ref{thm:micro-entropy}\textup{(i)}), so~\eqref{eq:sec5-proj-emp-ent} captures the positive-time shock measure $\mathcal{P}$ without an initial kinetic-layer atom $H_0(x_1)\,dx_1\,\delta_0(dt)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:emp-fields}\textup{(i)}]
For any component $\varphi(v) \in \{1, v_1, \frac{1}{2}|v|^2\}$, write $a(\tilde x, v) := \bar M \psi(L\tilde x)\varphi(v)$ and
\[
\mu_n := \int_{\mathbb{T}^3\times\mathbb{R}^3} a\,n(\tilde t)\,dz = \frac{1}{L^3}\int_{\mathbb{T}^3_L} \psi(x)\,\langle \varphi, F^{\varepsilon,\mathrm{per}}(t, x_1)\rangle\,dx.
\]
By~\eqref{eq:sec5-emp-id}, the exact variance identity reads
\[
\begin{aligned}
\mathbb{E}\!\left[\left(\frac{1}{\bar N}\sum_{j=1}^N a(z_j(\tilde t)) - \mu_n\right)^2\right]
&= \frac{1}{\bar N}\int a^2 \tilde f_1(\tilde t)\,dz + \iint a(z_1)a(z_2)\bigl(\tilde f_2(\tilde t) - n(\tilde t)^{\otimes 2}\bigr)\,dz_1\,dz_2 \\
&\quad - 2\mu_n\int a\bigl(\tilde f_1(\tilde t) - n(\tilde t)\bigr)\,dz.
\end{aligned}
\]
Substituting the three bounds~\eqref{eq:sec5-mom1}--\eqref{eq:sec5-mom2} directly yields~\eqref{eq:sec5-emp-L2}. Changing variables $x = L\tilde x$ in~\eqref{eq:sec5-mom1} gives~\eqref{eq:moment-large}. Integrating~\eqref{eq:moment-large} in $x_\perp$ and dividing by $L^2$ bounds $\|L^{-2}\int_{\mathbb{T}^2_L}\mathcal{M} f_1^{\mathrm{phys}}(t, \cdot, x_\perp)\,dx_\perp - \mathcal{M} F^{\varepsilon,\mathrm{per}}(t)\|_{L^1(-L/2, L/2)} \le C L |\log\varepsilon_{\mathrm{HS}}|\varepsilon_{\mathrm{HS}}^\theta$ (without assuming transverse invariance of $f_1^{\mathrm{phys}}$), which vanishes even for growing $L$ because~\eqref{eq:param-window-large} forces $L \le C(\log|\log\varepsilon_{\mathrm{HS}}|)^{1/4}$; adding~\eqref{eq:sec5-kin-to-euler} (noting $\mathcal{M} K_0 \equiv 0$) yields~\eqref{eq:transverse-moment-large} (and unnormalized $L^1([-L/2, L/2]\times\mathbb{T}^2_L)$ convergence at fixed $L$). Finally, combining~\eqref{eq:sec5-emp-L2} with~\eqref{eq:sec5-kin-to-euler} via Chebyshev's inequality yields~\eqref{eq:emp-conv-large} (with the deterministic supremum over $t \in [0, T]$ and $\|\psi\|_\infty \le 1$ outside $\mathbb{P}$) and Theorem~\ref{thm:unit-torus}\textup{(ii)}.

\end{proof}

The proof of Proposition~\ref{prop:emp-fields}\textup{(ii)} (projected empirical fluid entropy) is given in Appendix~\ref{app:micro}.

\subsection{Microscopic-to-Macroscopic Shock Entropy Production and Initial-Layer Separation}\label{subsec:micro-entropy}

We now set up and outline the proof of Theorem~\ref{thm:micro-entropy} (for fixed $T > 0$ and fixed domain $\Omega_x \in \{\mathbb{T}^1_L, \mathbb{T}^1\}$), whose complete verification appears in Appendix~\ref{app:micro}. Let $F_1(t, x_1, v) := L^{-2}\int_{\mathbb{T}^2_L} f_1^{\mathrm{phys}}(t, x_1, x_\perp, v)\,dx_\perp$ be the planarly averaged physical one-particle density on $[0, T] \times \Omega_x \times \mathbb{R}^3$. Changing variables $x_1 = L\tilde x_1$ in~\eqref{eq:sec5-mom1} gives, uniformly in $t \in [0, T]$,
\begin{equation}\label{eq:sec5-F1-mom}
\bigl\|(1 + |v|^2)\bigl(F_1(t) - F^{\varepsilon,\mathrm{per}}(t)\bigr)\bigr\|_{L^1(\Omega_x\times\mathbb{R}^3)} \le C L\,|\log\varepsilon_{\mathrm{HS}}|\,\varepsilon_{\mathrm{HS}}^\theta.
\end{equation}
The next elementary lemma shows that $(1 + |v|^2) L^1$ convergence together with a uniform $L^\infty$ ceiling controls both the Boltzmann entropy density $\int f\log f\,dv$ and its flux $\int v_1 f\log f\,dv$ quantitatively---with \emph{no} $|v|^3$ moment required.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth,height=0.70\textheight,keepaspectratio]{fig3_shock_entropy.pdf}
\caption{Macroscopic shock entropy law recovered in Theorem~\ref{thm:micro-entropy}. Panel~(a): exact Rankine--Hugoniot entropy-jump function $d(R)$ from~\eqref{eq:rh-cubic} plotted against the weak-shock cubic leading law $\frac{16}{25}z^3$, where $z = (R-1)/(R+1)$. Panel~(b): schematic cumulative entropy production on $[0,t]\times\Omega_x$ for smooth compressive macroscopic data $U_0$, comparing a prepared local Maxwellian (case~(a), $H_0\equiv 0$) with a non-equilibrium initial perturbation sharing the same $U_0$ (case~(b), instantaneous initial-layer contribution $\int_{\Omega_x} H_0\,dx_1 > 0$), alongside positive-time shock production $\mathcal{P}$ starting after shock onset $t_{\mathrm{sh}} \in [c_1 r_{\mathrm{phys}}/a, C_0 r_{\mathrm{phys}}/a]$.}
\label{fig:shock-entropy}
\end{figure}

\begin{lemma}[Quantitative stability of Boltzmann entropy and flux]\label{lem:xlogx-stab}
Fix $M_0 \ge 1$. There exists a constant $C = C(M_0) > 0$ such that for any measurable functions $a, b : \Omega_x \times \mathbb{R}^3 \to [0, M_0]$ (or $[0, T]\times\Omega_x\times\mathbb{R}^3 \to [0, M_0]$) with $D := \|(1 + |v|^2)(a - b)\|_{L^1} < \infty$,
\begin{equation}\label{eq:sec5-xlogx-stab}
\int (1 + |v|)\,\bigl|a\log a - b\log b\bigr| \le C\Bigl(D\bigl(1 + |\log D|\bigr) + |\Omega|\,\min(e^{-1}, D)\bigl(1 + |\log\min(e^{-1}, D)|\bigr)\Bigr),
\end{equation}
where $|\Omega|$ is the spatial (or space--time) measure of the domain ($\Omega_x$ or $[0, T]\times\Omega_x$), and $0\log 0 := 0$.
\end{lemma}

We now outline how Lemma~\ref{lem:xlogx-stab}, the moment bound~\eqref{eq:sec5-F1-mom}, the uniform Gaussian lower bound of Lemma~\ref{lem:gauss-lower}, and the periodic dissipation transfer of Corollary~\ref{cor:DH-transfer} combine to prove Theorem~\ref{thm:micro-entropy}. For Part~\textup{(i)}, both the height-truncated density $\bar f_1^{(M_{\mathrm{tr}})}$ and the mesoscopically smoothed density $f_{1,\eta}$ ($\eta = \varepsilon_{\mathrm{HS}}^{\theta/12}$) stay below a uniform ceiling $M_0$. They also converge to $M_U$ in $(1+|v|^2)L^1$ on $[0,T]\times\Omega_x$, and to $F_0$ at $t=0$. Lemma~\ref{lem:xlogx-stab} then passes to $(\eta(U),q(U))$ and separates the time-zero atom $H_0\,dx_1\,\delta_0(dt)$ from $\mathcal{P}$.

For Part~\textup{(ii)}, the regularized dissipation functional~\eqref{eq:reg-DH} is $L^1$-Lipschitz in $f$ with constant $O(R_{\mathrm{cut}}^4/(\varepsilon\lambda))$. When an initial Gaussian lower bound holds, we set $R_{\mathrm{cut}}=\sqrt{\frac{4}{q'}|\log\varepsilon|}$ and $\lambda=\varepsilon^{\frac{8C_1}{q'}+2}$. This choice sends both the cutoff-and-floor error and the hard-sphere-to-Boltzmann error to zero inside~\eqref{eq:param-window-large}--\eqref{eq:param-window-unit}. In the general case, monotone convergence gives the diagonal-scale limit. Finally, Part~\textup{(iii)} inherits the exact Rankine--Hugoniot shock law (Figure~\ref{fig:shock-entropy}), the smooth onset bounds, and the pure-jump Lagrangian mass-path law from~\cite{CK2026}, and we close the microscopic mass-tube integral by the Portmanteau theorem on $K_{T,L}$. Full proofs of Lemma~\ref{lem:xlogx-stab} and Theorem~\ref{thm:micro-entropy} appear in Appendix~\ref{app:micro}.

\section{Discussion}\label{sec:discussion}

Our periodic bridge stops at two clear technical limits. First, lifting finite-horizon periodic data to a finite piece of the whole line forces the initial equilibrium deviation and variation on the fixed unit torus $\mathbb{T}^3$ to shrink like $\delta_0/(C_*(1+T))$. Second, Theorem~\ref{thm:micro-entropy} evaluates the regularized collision dissipation $D_{H,R_{\mathrm{cut}}}^{(\lambda)}(\widehat f_1)$ on the regularized ensemble-averaged one-particle density $\widehat f_1$, not directly on the unregularized binary-collision history of a single particle trajectory. Below we state two conjectures and two open questions that mark what remains open in Hilbert's sixth problem past shock formation.

\begin{conjecture}[Uniform-in-time planar small-BV derivation on the fixed unit torus $\mathbb{T}^3$]\label{conj:uniform-torus}
There exists a threshold $\delta_0 = \delta_0(\bar U,\phi,\ell_0,\beta)>0$ independent of $T$ such that, for every $1$-periodic datum obeying the hypotheses of Theorem~\ref{thm:unit-torus} with right-hand side $\delta_0$ in place of $\delta_0/(C_*(1+T))$, there exists a global $1$-periodic small-BV compressible Euler entropy solution $K_t^{\mathbb{T}^1} U_0$ of uniform-in-time bounded variation, and the planar hard-sphere Boltzmann equation~\eqref{eq:boltz} on $\mathbb{T}^1\times\mathbb{R}^3$ admits a global nonnegative mild solution $F^{\varepsilon,\mathbb{T}^1}$ satisfying $\sup_{t\ge 0}\|w_{q,\bar u}(F^{\varepsilon,\mathbb{T}^1}(t)-\mu)\|_{L^\infty(\mathbb{T}^1\times\mathbb{R}^3)}\le C\delta_0$ and converging uniformly on every $[0,T]$ in $L^1(\mathbb{T}^1;H)$ to $M_{K_t^{\mathbb{T}^1} U_0} + K_0(t/\varepsilon)$. Consequently, Theorem~\ref{thm:unit-torus} holds at fixed small-BV amplitude $\delta_0$ independent of $T$ inside the scaling window~\eqref{eq:param-window-unit}.
\end{conjecture}

The factor $1/(1+T)$ in Theorem~\ref{thm:unit-torus} comes from lifting the data to a $(2M+1)$-period whole-line truncation. Removing it hits both a $3\times 3$ hyperbolic obstruction and a kinetic one. Classical Glimm--Lax $O(1/t)$ periodic decay works for $2\times 2$ genuinely nonlinear systems that have no contact discontinuities. In the $3\times 3$ nonisentropic Euler system on $\mathbb{T}^1$, however, acoustic waves wrap around every $O(1/\bar c)$ time units and keep crossing periodic contact discontinuities, which move at speed $\bar u$ and sit still when $\bar u=0$. Each crossing sends out reflected acoustic waves whose total strength is not obviously summable from $O(1/t)$ decay alone. To prove Conjecture~\ref{conj:uniform-torus}, one needs to close both this $3\times 3$ acoustic--contact interaction balance and the kinetic Bony and Glimm functionals of~\cite{CK2026} directly on $\mathbb{T}^1$.

\begin{conjecture}[Compactly supported repulsive pair potentials with hard-potential scattering]\label{conj:repulsive-potentials}
For deterministic three-dimensional particle systems interacting through a compactly supported, radial, monotonically repulsive ($\Phi'\le 0$) pair potential $\Phi\ge 0$ that is smooth on $(0,1]$, satisfies the no-orbiting scattering hypotheses of~\cite[Chapter~8]{GSRT2014}, and diverges at $r\to 0^+$ (or includes a hard core) so that the resulting Boltzmann--Grad cross-section retains angular-cutoff hard-potential Carleman--Grad bounds, the planar small-BV Euler shock derivation, propagation of chaos, empirical fluid convergence, and regularized one-particle shock entropy emergence of Theorems~\ref{thm:large-box}--\ref{thm:micro-entropy} hold on $\mathbb{T}^3_L$ and $\mathbb{T}^3$ under the corresponding long-time Boltzmann--Grad scaling window.
\end{conjecture}

Whenever the Boltzmann--Grad cross-section keeps hard-potential Carleman--Grad bounds, every step of our periodic Boltzmann bridge carries over: weighted Carleman estimates, kinetic comparison cones, zero-$\varepsilon^{-1}$-loss defect contraction, and smooth partition-of-unity gluing. Smooth bounded potentials with $\Phi(0)<\infty$ behave differently, since fast particles cross the potential barrier with grazing deflections of size $O(\Phi(0)/|v-v_*|^2)$, which weakens large-$|v|$ coercivity and needs a separate argument. On the microscopic side, $\Phi\ge 0$ means the conserved total energy $\frac{1}{2}\sum_{j=1}^N |v_j|^2 + \sum_{i<j}\Phi((x_i-x_j)/\varepsilon_{\mathrm{HS}})$ controls the kinetic energy $\frac{1}{2}\sum_{j=1}^N |v_j|^2$ from above. Under the grand-canonical Gibbs weight $\exp(-\sum_{i<j}\Phi)$, the initial dominance $\tilde f_s(0)\le n_0^{\otimes s}$ still holds, while the initial potential-energy term vanishes like $O(\alpha\varepsilon_{\mathrm{HS}})\to 0$. We can then run the same Scheff\'e moment upgrade as in Proposition~\ref{prop:moment-upgrade} once the whole-line small-BV hydrodynamic limit and the long-time Boltzmann--Grad limit for short-range potentials are both in place.

\begin{question}[Unregularized empirical collision dissipation and $N$-particle correlation transfer]\label{q:empirical-dissipation}
Can one construct an unregularized intrinsic functional of the empirical binary-collision history along a single hard-sphere trajectory that converges in probability to $H_0(x_1)\,dx_1\,\delta_0(dt)+\mathcal{P}$, and quantify how the conserved $N$-particle Gibbs relative entropy migrates from the one-particle marginal into higher-order multi-particle correlations across a shock?
\end{question}

Theorem~\ref{thm:micro-entropy}\textup{(ii)} recovers $H_0(x_1)\,dx_1\,\delta_0(dt)+\mathcal{P}$ from $D_{H,R_{\mathrm{cut}}}^{(\lambda)}(\widehat f_1)$ evaluated on the regularized ensemble-averaged one-particle law. One can get a matching mesoscopically mollified empirical functional on a single trajectory by combining the variance identity of Proposition~\ref{prop:emp-fields} with the $L^1$-Lipschitz bound~\eqref{eq:sec5-DH-lip}. Still, two deeper questions remain open: how to drop the external phase-space mollifiers and regularization floors to work directly with microscopic collision events, and how to track where the missing $\bar N(\int_{\Omega_x} H_0\,dx_1 + \mathcal{P})$ of conserved $N$-particle Liouville relative entropy goes into multi-particle cumulants across a shock.

\begin{question}[Large-variation planar shocks and genuinely multidimensional shocks]\label{q:large-bv-multid}
Can deterministic three-dimensional hard-sphere dynamics be rigorously connected to large-variation one-dimensional compressible Euler shocks (beyond $\delta_0\ll 1$) or to genuinely non-planar multidimensional Euler shocks?
\end{question}

We face two different barriers when we try to push past planar small-BV flows. In one spatial dimension at large variation, vacuum can form, strong shocks interact, and linearization around a single global Maxwellian $\mu$ breaks down. In dimensions $d\ge 2$, curved shocks create vorticity by Crocco's theorem, multidimensional $BV$ well-posedness fails, and weak entropy solutions are not unique in general. Even for spherically or cylindrically symmetric shocks, geometric focusing near $r\to 0$ conflicts with the uniform global $L^\infty_{x,v}(e^{2\beta_{\mathrm{DHM}}|v|^2})$ bound that~\cite{DHM2025} requires.

\appendix

\section{Weighted Carleman--Grad, Bilinear, and \texorpdfstring{$L^\infty_{t,x} V$}{L-infinity V} Uniqueness Estimates}\label{app:carleman}

In this appendix we collect the complete proofs of Lemmas~\ref{lem:nu-bounds}--\ref{lem:V-unique} stated in Section~\ref{subsec:carleman}.

\begin{proof}[Proof of Lemma~\ref{lem:nu-bounds}]
Direct evaluation in spherical coordinates gives $\int_{\mathbb{R}^3}|v_*|\mu(v_*)\,dv_* = \bar\rho\cdot 2\sqrt{2\bar\theta/\pi}$. For the upper bound, $|v-v_*|\le |v|+|v_*|\le\langle v\rangle(1+|v_*|)$, so $\nu(v)\le \pi\langle v\rangle\int(1+|v_*|)\mu(v_*)\,dv_* = \nu_1\langle v\rangle$. For the lower bound, symmetry $\mu(-v_*)=\mu(v_*)$ and the elementary inequality $|v-v_*|+|v+v_*|\ge 2\max(|v|,|v_*|)\ge |v|+|v_*|$ yield
\[
\nu(v) = \frac{\pi}{2}\int_{\mathbb{R}^3}\bigl(|v-v_*| + |v+v_*|\bigr)\mu(v_*)\,dv_* \ge \frac{\pi}{2}\left(\bar\rho|v| + 2\bar\rho\sqrt{\frac{2\bar\theta}{\pi}}\right) \ge \nu_0(1+|v|) \ge \nu_0\langle v\rangle. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:carleman-K}]
We follow the classical Carleman--Grad decomposition~\cite{Carleman1957,Grad1958} as presented in~\cite[\S3.9, eqs.~(3.52)--(3.55)]{CK2026}, verifying every constant explicitly.

\emph{Step 1: Symmetry of the gain term.} For fixed $v\neq v_*$, set $e := (v-v_*)/|v-v_*|$ and introduce spherical coordinates $\omega = (\cos\vartheta)e + (\sin\vartheta)e_\varphi$ on $\mathbb{S}^2$ ($\vartheta\in[0,\pi]$, $\varphi\in[0,2\pi)$). By antipodal invariance $\omega\mapsto-\omega$, the integral over $\mathbb{S}^2$ equals twice the integral over the hemisphere $\vartheta\in(0,\frac{\pi}{2})$. On this hemisphere, the involution $(\vartheta,\varphi)\mapsto (\frac{\pi}{2}-\vartheta,\;\varphi+\pi\bmod 2\pi)$ (shifting the azimuth by $\pi$ so that $e_{\varphi+\pi} = -e_\varphi$) sends $\omega$ to the orthogonal unit vector $\tilde\omega = (\sin\vartheta)e - (\cos\vartheta)e_\varphi$, leaves $|(v-v_*)\cdot\omega|\,d\omega = |v-v_*|\cos\vartheta\sin\vartheta\,d\vartheta\,d\varphi$ identically invariant, and swaps the post-collisional velocities:
\[
v - \bigl((v-v_*)\cdot\tilde\omega\bigr)\tilde\omega = v - |v-v_*|\sin\vartheta\,\tilde\omega = v_* + |v-v_*|\cos\vartheta\,\omega = v_*',
\]
and likewise $v_* + ((v-v_*)\cdot\tilde\omega)\tilde\omega = v'$. Hence $\int_{\mathbb{S}^2}|(v-v_*)\cdot\omega|\,\mu' g_*'\,d\omega = \int_{\mathbb{S}^2}|(v-v_*)\cdot\omega|\,g'\mu_*'\,d\omega$, so with $c_*=1/2$,
\begin{equation}\label{eq:2Qplus-sym}
2Q^+(\mu,g)(v) = \int_{\mathbb{S}^2}\!\int_{\mathbb{R}^3} |(v-v_*)\cdot\omega|\,g(v')\,\mu(v_*')\,dv_*\,d\omega.
\end{equation}

\emph{Step 2: Orthogonal Carleman variables and proof of~\textup{(i)}.} For fixed $v\in\mathbb{R}^3$ and $\omega\in\mathbb{S}^2$, decompose $v_* = v - \alpha\omega + z$ with $\alpha = (v-v_*)\cdot\omega\in\mathbb{R}$ and $z\in\omega^\perp$. Then $dv_* = d\alpha\,dz$, $v' = v - \alpha\omega$, and $v_*' = v_* + \alpha\omega = v + z$. Using $w_q(v)w_q(v_*) = w_q(v')w_q(v_*')$ and noting that $c_q = \frac{1}{2\bar\theta}-q < \frac{1}{4\bar\theta} < q$ (with $c_q = q = \frac{1}{4\bar\theta}$ in the boundary case $w = \mu^{-1/2}$), we obtain
\begin{equation}\label{eq:weight-ratio}
\frac{w_q(v)}{w_q(v')}\,\mu(v_*') = \frac{w_q(v_*')\mu(v_*')}{w_q(v_*)} = \frac{\bar\rho}{(2\pi\bar\theta)^{3/2}}\exp\!\left(-\Bigl(\frac{1}{2\bar\theta}-q\Bigr)|v_*'|^2 - q|v_*|^2\right) \le \frac{\bar\rho}{(2\pi\bar\theta)^{3/2}}\,e^{-c_q(|v_*'|^2 + |v_*|^2)}.
\end{equation}
Writing $v = (v\cdot\omega)\omega + v_\perp$ with $v_\perp\in\omega^\perp$, the parallelogram identity and $z\perp\omega$ give
\begin{equation}\label{eq:carleman-quad}
|v_*'|^2 + |v_*|^2 = |v+z|^2 + |v+z-\alpha\omega|^2 = 2\Bigl|v+z-\frac{\alpha}{2}\omega\Bigr|^2 + \frac{\alpha^2}{2} = \frac{\alpha^2}{2} + 2\Bigl(v\cdot\omega - \frac{\alpha}{2}\Bigr)^2 + 2|v_\perp + z|^2.
\end{equation}
Integrating over $z\in\omega^\perp\cong\mathbb{R}^2$ produces $\int_{\omega^\perp} e^{-2c_q|v_\perp + z|^2}\,dz = \frac{\pi}{2c_q}$, so~\eqref{eq:2Qplus-sym}--\eqref{eq:carleman-quad} yield
\begin{equation}\label{eq:carleman-pre}
w_q(v)\bigl|2Q^+(\mu,g)(v)\bigr| \le \frac{\pi\bar\rho}{2(2\pi\bar\theta)^{3/2}c_q}\int_{\mathbb{S}^2}\!\int_{-\infty}^{\infty} |\alpha|\,e^{-\frac{c_q}{2}\alpha^2}\,e^{-2c_q(v\cdot\omega - \frac{\alpha}{2})^2}\,w_q(v-\alpha\omega)\,|g(v-\alpha\omega)|\,d\alpha\,d\omega.
\end{equation}
Dropping the factor $e^{-2c_q(v\cdot\omega - \alpha/2)^2}\le 1$, folding $\alpha<0$ onto $\alpha>0$ via $(\alpha,\omega)\mapsto(-\alpha,-\omega)$ (which doubles the integral), and changing to spherical coordinates $\zeta = v-\alpha\omega$ ($\alpha = |v-\zeta|>0$, $|\alpha|\,d\alpha\,d\omega = |v-\zeta|^{-1}\,d\zeta$) gives~\eqref{eq:carleman-int}.

\emph{Step 3: Proof of~\textup{(ii)}.} Keep the factor $e^{-2c_q(v\cdot\omega-\alpha/2)^2}$ in~\eqref{eq:carleman-pre} and bound $w_q(v-\alpha\omega)|g(v-\alpha\omega)|\le \|w_q g\|_{L^\infty_v}$. For any $v\in\mathbb{R}^3$ and $\alpha\in\mathbb{R}$,
\[
\int_{\mathbb{S}^2} e^{-2c_q(v\cdot\omega - \frac{\alpha}{2})^2}\,d\omega = 2\pi\int_{-1}^1 e^{-2c_q(|v|u - \frac{\alpha}{2})^2}\,du \le \min\!\left(4\pi,\; \frac{2\pi}{|v|}\sqrt{\frac{\pi}{2c_q}}\right) \le C_1\langle v\rangle^{-1},
\]
uniformly in $\alpha$. Since $\int_{-\infty}^\infty |\alpha|e^{-\frac{c_q}{2}\alpha^2}\,d\alpha = 2/c_q < \infty$, the gain part obeys $w_q(v)|2Q^+(\mu,g)(v)|\le C_2\langle v\rangle^{-1}\|w_q g\|_{L^\infty_v}$. For the loss part $-\nu_g\mu$, Cauchy--Schwarz in $H = L^2(\mu^{-1}dv)$ gives
\begin{equation}\label{eq:nu-g-H}
|\nu_g(v)| \le \pi\int_{\mathbb{R}^3} |v-v_*|\,|g(v_*)|\,dv_* \le \pi\langle v\rangle\,\|g\|_H\left(\int_{\mathbb{R}^3}(1+|v_*|)^2\mu(v_*)\,dv_*\right)^{1/2} \le C_3\langle v\rangle\,\|g\|_H.
\end{equation}
Since $q<\frac{1}{2\bar\theta}$, we have $\sup_v \langle v\rangle^2 w_q(v)\mu(v) < \infty$, hence
\begin{equation}\label{eq:loss-K-H}
w_q(v)\mu(v)|\nu_g(v)| \le C_4\langle v\rangle^{-1}\,\|g\|_H.
\end{equation}
Because $q>\frac{1}{4\bar\theta}$ (i.e.\ $\beta>0$), $\mu^{-1}w_q^{-2} \propto e^{-2\beta|v|^2}\in L^1(\mathbb{R}^3)$, so $\|g\|_H \le C_5\|w_q g\|_{L^\infty_v}$. Combining this with~\eqref{eq:loss-K-H} and the gain bound establishes~\eqref{eq:K-decay}.

\emph{Step 4: Proof of~\textup{(iii)}.} Fix $K\ge 1$. For $|v|\le K$, multiply~\eqref{eq:carleman-int} at $w = \mu^{-1/2}$ by $w_q(v)\mu(v)^{1/2} \le C_{\bar U} e^{\beta K^2}$ and apply Cauchy--Schwarz in $\zeta$, noting that
\[
\int_{\mathbb{R}^3}|v-\zeta|^{-2} e^{-\frac{1}{4\bar\theta}|v-\zeta|^2}\,d\zeta = 4\pi\int_0^\infty e^{-r^2/(4\bar\theta)}\,dr < \infty.
\]
Together with~\eqref{eq:loss-K-H} and $\nu(v)\ge\nu_0$, this yields $\sup_{|v|\le K}\nu(v)^{-1}w_q(v)|K_\mu g(v)|\le C_{q,K}\|g\|_H$. For $|v|>K$, dividing~\eqref{eq:K-decay} by $\nu(v)\ge\nu_0\langle v\rangle$ yields
\[
\sup_{|v|>K}\nu(v)^{-1}w_q(v)|K_\mu g(v)|\le (C_K/\nu_0)\langle K\rangle^{-2}\|w_q g\|_{L^\infty_v}\le C_K' K^{-2}\|w_q g\|_{L^\infty_v}.
\]
This proves~\eqref{eq:K-split}.

\emph{Step 5: Proof of~\textup{(iv)}.} When $0<\beta\le\frac{3\varrho}{2}$ and $\beta<\frac{1}{4\bar\theta}$, we have
\[
w_q(\zeta)\mu(\zeta)^{1/2} e^{-\frac{3\varrho}{2}|\zeta|^2} = \bar\rho^{1/2}(2\pi\bar\theta)^{-3/4}\,e^{-(\frac{3\varrho}{2}-\beta)|\zeta|^2} \le \bar\rho^{1/2}(2\pi\bar\theta)^{-3/4} \qquad \forall\zeta\in\mathbb{R}^3.
\]
Writing
\[
w_q(\zeta)|g(\zeta)| = \bigl(w_q(\zeta)\mu(\zeta)^{1/2}e^{-\frac{3\varrho}{2}|\zeta|^2}\bigr)\bigl(e^{\frac{3\varrho}{2}|\zeta|^2}\mu(\zeta)^{-1/2}|g(\zeta)|\bigr)
\]
inside~\eqref{eq:carleman-int} and applying Cauchy--Schwarz with the finite kernel integral $\int_{\mathbb{R}^3}|v-\zeta|^{-2} e^{-c_q|v-\zeta|^2}\,d\zeta < \infty$ yields $\|w_q\cdot 2Q^+(\mu,g)\|_{L^\infty_v}\le C_q'\|g\|_{H_{3\varrho/2}}$ uniformly in $v\in\mathbb{R}^3$. Combining with~\eqref{eq:loss-K-H} and $\|g\|_H\le \|g\|_{H_{3\varrho/2}}$ yields~\eqref{eq:K-onestep}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:Q-bounds}]
By~\eqref{eq:wq-inv}, $w_q(v)|g_1(v')g_2(v_*')| \le w_q(v_*)^{-1}\|w_q g_1\|_{L^\infty_v}\|w_q g_2\|_{L^\infty_v}$ for a.e.\ $(v,v_*,\omega)$ (and hence, by Fubini's theorem, for a.e.\ $v\in\mathbb{R}^3$ and a.e.\ $(v_*,\omega)$), and the same bound holds for $g_2' g_{1*}'$, while for the loss terms $w_q(v)|g_1(v)g_2(v_*)| \le w_q(v_*)^{-1}\|w_q g_1\|_{L^\infty_v}\|w_q g_2\|_{L^\infty_v}$ and symmetrically for $g_2(v)g_1(v_*)$ for a.e.\ $v$ and a.e.\ $v_*$. Integrating against $\frac{1}{4}|(v-v_*)\cdot\omega|\,d\omega\,dv_*$ (with $\int_{\mathbb{S}^2}|(v-v_*)\cdot\omega|\,d\omega = 2\pi|v-v_*|$) gives, for a.e.\ $v\in\mathbb{R}^3$,
\[
w_q(v)\bigl|Q^\pm(g_1,g_2)(v)\bigr| \le \pi\left(\int_{\mathbb{R}^3} |v-v_*|\,e^{-q|v_*|^2}\,dv_*\right)\|w_q g_1\|_{L^\infty_v}\,\|w_q g_2\|_{L^\infty_v}.
\]
Since $|v-v_*|\le\langle v\rangle(1+|v_*|)$ and $\langle v\rangle\le \nu_0^{-1}\nu(v)$ by Lemma~\ref{lem:nu-bounds}, setting $C_Q := 2\pi\nu_0^{-1}\int_{\mathbb{R}^3}(1+|v_*|)e^{-q|v_*|^2}\,dv_*$ proves~\eqref{eq:Q-gauss-pm}, and the triangle inequality gives~\eqref{eq:Q-gauss}.

For~\eqref{eq:Q-Vprime} (specializing~\cite[eqs.~(3.23)--(3.24)]{CK2026} to $c_*=1/2$, while~\eqref{eq:Q-gauss-pm}--\eqref{eq:Q-gauss} specialize~\cite[\S3.9]{CK2026}), write $Q^\pm(f,g)(v) = \frac{1}{2}\iint \frac{1}{2}|(v-v_*)\cdot\omega|\,(A_1 + A_2)\,d\omega\,dv_*$ (where $(A_1,A_2)=(f'g_*',g'f_*')$ for $Q^+$ and $(f g_*, g f_*)$ for $Q^-$). Applying Cauchy--Schwarz with weight $\mu(v_*)$ and noting $\iint \frac{1}{2}|(v-v_*)\cdot\omega|\,\mu(v_*)\,d\omega\,dv_* = \nu(v)$ yields
\[
\bigl|Q^\pm(f,g)(v)\bigr|^2 \le \nu(v)\cdot\frac{1}{2}\iint_{\mathbb{R}^3\times\mathbb{S}^2} \frac{1}{2}|(v-v_*)\cdot\omega|\,\frac{|A_1|^2 + |A_2|^2}{\mu(v_*)}\,d\omega\,dv_*.
\]
Dividing by $\nu(v)\mu(v)$, integrating over $v\in\mathbb{R}^3$, and using the measure- and $\mu\mu_*$-preserving involutions $(v,v_*)\mapsto(v',v_*')$ and $(v,v_*)\mapsto(v_*,v)$ gives
\[
\bigl\|Q^\pm(f,g)\bigr\|_{V'}^2 \le \pi\iint_{\mathbb{R}^3\times\mathbb{R}^3} |v-v_*|\,\frac{|f(v)|^2}{\mu(v)}\,\frac{|g(v_*)|^2}{\mu(v_*)}\,dv\,dv_*.
\]
Using $|v-v_*|\le |v|+|v_*|\le \nu_0^{-1}(\nu(v)+\nu(v_*))$ yields $\|Q^\pm(f,g)\|_{V'}^2 \le \pi\nu_0^{-1}(\|f\|_V^2\|g\|_H^2 + \|f\|_H^2\|g\|_V^2)$, proving~\eqref{eq:Q-Vprime}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mild-equiv}]
Since $w_q g\in L^\infty$, Lemmas~\ref{lem:nu-bounds}--\ref{lem:Q-bounds} ensure that $\nu g$, $K_\mu g$, and $Q(g,g)$ are bounded by $C\nu(v)w_q(v)^{-1}$ for a.e.\ $(s,x,v)\in[t_0,t_1]\times\mathbb{R}\times\mathbb{R}^3$, hence integrable over $s\in[t_0,t_1]$ along characteristics for a.e.\ $(x,v)$ by Fubini's theorem. Setting $\hat g(t,x',v) := g(t,x'+(t-t_0)v_1,v)$ and using $Q(F,F) = -\nu g + K_\mu g + Q(g,g)$, define the absolutely continuous characteristic representative
\[
\hat g_{\mathrm{ac}}(t,x',v) := g(t_0,x',v) + \frac{1}{\varepsilon}\int_{t_0}^t \bigl(-\nu\hat g + \widehat{K_\mu g} + \widehat{Q(g,g)}\bigr)(s,x',v)\,ds.
\]
If~\eqref{eq:mild-restart} holds at each $t\in[t_0,t_1]$ for a.e.\ $(x,v)$, then $\hat g(t,x',v) = \hat g_{\mathrm{ac}}(t,x',v)$ at each fixed $t\in[t_0,t_1]$ for a.e.\ $(x',v)$, and hence for a.e.\ $(t,x',v)\in[t_0,t_1]\times\mathbb{R}\times\mathbb{R}^3$ by Fubini's theorem. For a.e.\ $(x',v)$, the absolutely continuous function $t\mapsto\hat g_{\mathrm{ac}}(t,x',v)$ therefore obeys $\partial_t\hat g_{\mathrm{ac}} = \varepsilon^{-1}(-\nu\hat g_{\mathrm{ac}} + \widehat{K_\mu g} + \widehat{Q(g,g)})$ for a.e.\ $t\in[t_0,t_1]$; multiplying by $e^{\nu(v)(t-t_0)/\varepsilon}$ and integrating over $[t_0,t]$ yields the right-hand side of~\eqref{eq:mild-exp} for $\hat g_{\mathrm{ac}}(t)$, and shifting back $x' = x-(t-t_0)v_1$ recovers~\eqref{eq:mild-exp} for $g(t)$ at each fixed $t\in[t_0,t_1]$ and a.e.\ $(x,v)$. The converse direction is identical, starting from the absolutely continuous representative defined by the right-hand side of~\eqref{eq:mild-exp}. Finally, splitting $\int_0^t = \int_0^{t_0} + \int_{t_0}^t$ in~\eqref{eq:mild-std} and writing $x-(t-s)v_1 = (x-(t-t_0)v_1) - (t_0-s)v_1$ shows that the first two terms equal $F(t_0,x-(t-t_0)v_1,v)$ for a.e.\ $(x,v)$, yielding~\eqref{eq:mild-restart}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:V-unique}]
By Galilean invariance~\eqref{eq:galilean-boost}, assume $\bar u = 0$; by time translation, assume $[t_0,t_1] = [0,T]$. Set $z := F_1 - F_2$ and $A := \frac{1}{2}(F_1 + F_2) - \mu$, so $\|A\|_{L^\infty([0,T]\times\mathbb{R};V)}\le\eta_0$ and $z$ satisfies $z(t,x,v) = \frac{1}{\varepsilon}\int_0^t 2Q(\mu+A,z)(s,x-(t-s)v_1,v)\,ds$ at each $t\in[0,T]$ and for a.e.\ $(x,v)$. Define the spatial weight $\chi(x) := e^{-\alpha\langle x\rangle}$ with $\langle x\rangle = (1+x^2)^{1/2}$ and $\alpha := \nu_0/4 > 0$, and put $u(t,x,v) := \chi(x)z(t,x,v)$. Since $z\in L^\infty([0,T]\times\mathbb{R};V)$ and $\chi\in L^2(\mathbb{R})$, we have $u\in L^\infty([0,T]; L^2_x V)\subset L^2([0,T];L^2_x V)$.

Let $G := \frac{1}{\varepsilon}(-\nu u + K_\mu u + 2Q(A,u)) + b u$, where $b(x,v) := -\alpha\frac{x v_1}{\langle x\rangle}$. Since $|b(x,v)|\le \alpha|v_1|\le (\alpha/\nu_0)\nu(v) = \frac{1}{4}\nu(v)$ by Lemma~\ref{lem:nu-bounds}, and $\|K_\mu u\|_H \le C_0\|u\|_H$ (since~\eqref{eq:carleman-int} at $w=\mu^{-1/2}$ bounds $\mu^{-1/2}|2Q^+(\mu,u)|$ by convolution with an $L^1(\mathbb{R}^3)$ kernel, giving $\|2Q^+(\mu,u)\|_H\le C\|u\|_H$ by Young's inequality, while~\eqref{eq:nu-g-H} gives $\|\nu_u\mu\|_H \le C_3\|\langle v\rangle\mu^{1/2}\|_{L^2_v}\|u\|_H$), Lemma~\ref{lem:Q-bounds} eq.~\eqref{eq:Q-Vprime} gives at a.e.\ $s\in[0,T]$:
\begin{align*}
\|\nu u(s)\|_{L^2_x V'} &= \|u(s)\|_{L^2_x V}, & \|b u(s)\|_{L^2_x V'} &\le \tfrac{1}{4}\|u(s)\|_{L^2_x V},\\
\|K_\mu u(s)\|_{L^2_x V'} &\le \nu_0^{-1/2} C_0 \|u(s)\|_{L^2_x H}, & \|2Q(A,u)(s)\|_{L^2_x V'} &\le 8 C_V\nu_0^{-1/2}\eta_0 \|u(s)\|_{L^2_x V}
\end{align*}
(using $\|f\|_H \le \nu_0^{-1/2}\|f\|_V$, so $\|2Q(A,u)\|_{V'}\le 4 C_V(\|A\|_V\|u\|_H + \|A\|_H\|u\|_V)\le 8 C_V\nu_0^{-1/2}\eta_0\|u\|_V$). Hence $G\in L^\infty([0,T];L^2_x V')$.

Along characteristics, set $\tilde u(t,x,v) := u(t,x+t v_1,v)$ and $\tilde G(s,x,v) := G(s,x+s v_1,v)$. Because $x\mapsto x+s v_1$ is measure-preserving, $\tilde u\in L^2([0,T];L^2_x V)$ and $\tilde G\in L^2([0,T];L^2_x V')$. On every bounded set $|x|\le M$, $|v|\le M$, $\chi(x+s v_1)$ is bounded below by a positive constant on $[0,T]$, so $s\mapsto 2Q(\mu+A,z)(s,x+s v_1,v)$ belongs to $L^1([0,T])$ for a.e.\ $(x,v)$. Multiplying $z(t,x+t v_1,v) = \frac{1}{\varepsilon}\int_0^t 2Q(\mu+A,z)(s,x+s v_1,v)\,ds$ by the smooth function $t\mapsto\chi(x+t v_1)$ and integrating by parts in $t$ gives $\tilde u(t,x,v) = \int_0^t \tilde G(s,x,v)\,ds$ for every $t\in[0,T]$ and a.e.\ $(x,v)$, hence as a Bochner integral in $L^2_x V'$ by Fubini's theorem. By the standard Gelfand-triple energy identity for $L^2_x V \hookrightarrow L^2_x H \hookrightarrow L^2_x V'$ (and translation invariance of the $L^2_x$ inner product under $x\mapsto x+s v_1$), for all $t\in[0,T]$,
\[
\frac{1}{2}\|u(t)\|_{L^2_x H}^2 + \frac{1}{\varepsilon}\int_0^t \|u(s)\|_{L^2_x V}^2\,ds = \int_0^t \Bigl\langle \frac{1}{\varepsilon}K_\mu u + \frac{2}{\varepsilon}Q(A,u) + b u,\; u\Bigr\rangle_{L^2_x(V',V)}\,ds.
\]
Using $\varepsilon\le 1$, we bound $|\langle b u,u\rangle|\le \frac{1}{4}\|u\|_{L^2_x V}^2 \le \frac{1}{4\varepsilon}\|u\|_{L^2_x V}^2$, $|\langle \frac{2}{\varepsilon}Q(A,u),u\rangle|\le \frac{8 C_V\nu_0^{-1/2}\eta_0}{\varepsilon}\|u\|_{L^2_x V}^2$, and $|\langle \frac{1}{\varepsilon}K_\mu u,u\rangle|\le \frac{C_0}{\varepsilon}\|u\|_{L^2_x H}^2$. Fixing $\eta_0 := (32 C_V \nu_0^{-1/2})^{-1}$ absorbs both $L^2_x V$ terms into the left-hand side, leaving
\[
\|u(t)\|_{L^2_x H}^2 \le \frac{2 C_0}{\varepsilon}\int_0^t \|u(s)\|_{L^2_x H}^2\,ds \qquad \forall t\in[0,T].
\]
Gr\"onwall's inequality gives $u(t)=0$ for all $t\in[0,T]$, hence $F_1(t) = F_2(t)$ a.e.\ on $\mathbb{R}\times\mathbb{R}^3$ for every $t\in[0,T]$.
\end{proof}

\section{Non-Equilibrium Gaussian Upgrade and Proof of Theorem~\ref{thm:kinetic-bridge}\textup{(i)}}\label{app:noneq}

Here we prove Proposition~\ref{prop:noneq-gauss} and combine it with Lemma~\ref{lem:ext-decay} and~\cite[Theorem~10.3]{CK2026} to complete Theorem~\ref{thm:kinetic-bridge}\textup{(i)}.

\begin{proof}[Proof of Proposition~\ref{prop:noneq-gauss}]
We first apply~\cite[Theorem~2.1(i)]{CK2026} in the \emph{laboratory frame}, obtaining $\|G^\varepsilon - \mu\|_{L^\infty_{t,x} H_{3\varrho/2}} \le C_0\delta$. Since $e^{3\varrho|v|^2}\ge 1$ and $\nu(v) \le \nu_1\langle v-\bar u e_1\rangle \le C_{\varrho,\bar U} e^{3\varrho|v|^2}$ for all $v\in\mathbb{R}^3$, this laboratory-frame estimate yields
\[
\|G^\varepsilon - \mu\|_{L^\infty_{t,x} H} \le \|G^\varepsilon - \mu\|_{L^\infty_{t,x} H_{3\varrho/2}} \le C_0\delta, \qquad \|G^\varepsilon - \mu\|_{L^\infty_{t,x} V} \le C_{\varrho,\bar U}\|G^\varepsilon - \mu\|_{L^\infty_{t,x} H_{3\varrho/2}} \le C_{\varrho,\bar U} C_0\delta.
\]
We now pass to the Galilean-boosted frame~\eqref{eq:galilean-boost} ($\bar u = 0$): because $H$, $V$, and $w_{q,\bar u}(v) = w_q(\tilde v)$ are \emph{isometrically invariant} under~\eqref{eq:galilean-boost}, the boosted solution (still denoted $G^\varepsilon$, with reference Maxwellian $\mu$ at $\bar u=0$) satisfies the identical $L^\infty_{t,x} H$, $L^\infty_{t,x} V$, and initial $w_q$ bounds (and we never use boost invariance for $H_{3\varrho/2}$). Notice that $L^\infty_v(w_q)$ embeds continuously into the intermediate weighted Hilbert space $H_{\tilde\beta} \hookrightarrow V$ with $\tilde\beta := \beta/2 > 0$, because
\begin{equation}\label{eq:common-embed}
\|h\|_V^2 \le C_{\tilde\beta}\|h\|_{H_{\tilde\beta}}^2 \le C_{\tilde\beta}\left(\int_{\mathbb{R}^3} e^{2\tilde\beta|v|^2}\mu(v)^{-1} w_q(v)^{-2}\,dv\right)\|w_q h\|_{L^\infty_v}^2 =: C_{V,q}^2\,\|w_q h\|_{L^\infty_v}^2,
\end{equation}
as $2\tilde\beta + \frac{1}{2\bar\theta} - 2q = 2(\tilde\beta - \beta) = -\beta < 0$.

\emph{Step 1: Envelope $M_*$ and smallness threshold $\delta_*$.}
Fix $K\ge 1$ large enough in Lemma~\ref{lem:carleman-K}(iii) so that $C_K' K^{-2} \le \frac{1}{4}$, and write $B_q := C_{q,K}$ (when already in the rest frame $\bar u = 0$ with $0<\beta\le\frac{3\varrho}{2}$, one may instead apply Lemma~\ref{lem:carleman-K}(iv) directly using $B_q := \nu_0^{-1} C_q$, the $H_{3\varrho/2}$ norm $\|G^\varepsilon-\mu\|_{L^\infty_{t,x} H_{3\varrho/2}}$, and zero $K^{-2}$ term). Set
\[
M_* := 2\Bigl(\|w_q(F_0 - \mu)\|_{L^\infty_{x,v}} + B_q\,\|G^\varepsilon - \mu\|_{L^\infty_{t,x} H}\Bigr) \le 2(\delta_q + B_q C_0\delta),
\]
so that $M_* \le C_1(\|w_q(F_0-\mu)\|_{L^\infty_{x,v}} + \|G^\varepsilon-\mu\|_{L^\infty_{t,x} H}) \le C_*(\delta_q + \delta)$ with distinct constants $C_1 := 2\max(1,B_q)$ and $C_* := C_1\max(1, C_0)$. Choose $\delta_* > 0$ sufficiently small that~\cite[Theorem~2.1(i)]{CK2026} applies for $\delta\le\delta_*$, $C_{\varrho,\bar U} C_0\delta_* \le \eta_0$ (where $\eta_0$ is the threshold of Lemma~\ref{lem:V-unique}), and
\begin{equation}\label{eq:Mstar-small}
2 C_{V,q} M_* \le \eta_0, \qquad 8 C_Q M_* \le \frac{1}{4}.
\end{equation}
Put $g := G^\varepsilon - \mu$ and fix the step length $\tau := \varepsilon/(4 C_K) > 0$.

\emph{Step 2: Short-time signed integral solution in $L^\infty_q$ and identification with $G^\varepsilon$.}
If $M_* = 0$, then $F_0 = \mu$ a.e.\ and $G^\varepsilon \equiv \mu$, so~\eqref{eq:noneq-gauss-bound} is trivial; assume henceforth $M_* > 0$. Suppose inductively that at some time $t_0 \ge 0$ we have established the prefix bound $M_q(t_0) := \sup_{t\in[0,t_0]}\|w_q g(t)\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le M_*$ (at $t_0 = 0$ this holds since $\|w_q g(0)\|_{L^\infty_{x,v}} \le \frac{1}{2}M_*$). On the Banach space
\[
E([t_0,t_0+\tau]) := \bigl\{h : \|w_q h\|_{L^\infty([t_0,t_0+\tau]\times\mathbb{R}\times\mathbb{R}^3)} < \infty\bigr\},
\]
consider the closed ball $\mathcal{B} := \{h\in E([t_0,t_0+\tau]) : \|w_q h\|_{L^\infty}\le 2 M_*\}$ and the Duhamel map
\begin{align*}
(\mathcal{S}h)(t,x,v) &:= e^{-\frac{\nu(v)(t-t_0)}{\varepsilon}} g\bigl(t_0,x-(t-t_0)v_1,v\bigr)\\
&\quad + \frac{1}{\varepsilon}\int_{t_0}^t e^{-\frac{\nu(v)(t-s)}{\varepsilon}}\bigl(K_\mu h + Q(h,h)\bigr)\bigl(s,x-(t-s)v_1,v\bigr)\,ds.
\end{align*}
Using Lemmas~\ref{lem:carleman-K}(ii) and~\ref{lem:Q-bounds} eq.~\eqref{eq:Q-gauss} (via the $(s,y,v)$ null-set shear of Lemma~\ref{lem:ext-decay}), together with $\frac{1}{\varepsilon}\int_{t_0}^t e^{-\nu(t-s)/\varepsilon}\,ds \le \tau/\varepsilon$ and $\frac{1}{\varepsilon}\int_{t_0}^t e^{-\nu(t-s)/\varepsilon}\nu\,ds \le 1$, for every $h\in\mathcal{B}$ we have
\begin{align*}
\|w_q(\mathcal{S}h)\|_{L^\infty} &\le \|w_q g(t_0)\|_{L^\infty} + \frac{C_K\tau}{\varepsilon}\|w_q h\|_{L^\infty} + C_Q\|w_q h\|_{L^\infty}^2\\
&\le M_* + \frac{1}{4}(2M_*) + 4 C_Q M_*^2 \le \frac{13}{8}M_* < 2M_*,
\end{align*}
and for $h_1,h_2\in\mathcal{B}$ (using $Q(h_1,h_1)-Q(h_2,h_2) = Q(h_1+h_2,h_1-h_2)$),
\begin{align*}
\|w_q(\mathcal{S}h_1 - \mathcal{S}h_2)\|_{L^\infty} &\le \left(\frac{C_K\tau}{\varepsilon} + 4 C_Q M_*\right)\|w_q(h_1-h_2)\|_{L^\infty}\\
&\le \left(\frac{1}{4}+\frac{1}{8}\right)\|w_q(h_1-h_2)\|_{L^\infty} = \frac{3}{8}\|w_q(h_1-h_2)\|_{L^\infty}.
\end{align*}
By Banach's fixed-point theorem, $\mathcal{S}$ admits a unique fixed point $h\in\mathcal{B}$, whose Duhamel representation $\mathcal{S}h$ satisfies $\|w_q h(t)\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)}\le 2M_*$ in essential supremum over $(x,v)$ at each $t\in[t_0,t_0+\tau]$. By Lemma~\ref{lem:mild-equiv}, $\widetilde{F} := \mu + h$ is a \emph{signed integral solution} of~\eqref{eq:boltz} on $[t_0,t_0+\tau]$ with initial trace $G^\varepsilon(t_0)$, and by~\eqref{eq:common-embed}--\eqref{eq:Mstar-small}, $\|\widetilde{F}-\mu\|_{L^\infty([t_0,t_0+\tau]\times\mathbb{R};V)}\le C_{V,q}(2M_*)\le \eta_0$. Since the nonnegative mild solution $G^\varepsilon$ also satisfies~\eqref{eq:mild-restart} on $[t_0,t_0+\tau]$ with trace $G^\varepsilon(t_0)$ and $\|G^\varepsilon-\mu\|_{L^\infty_{t,x}V}\le C_{\varrho,\bar U} C_0\delta\le\eta_0$, Lemma~\ref{lem:V-unique} implies $G^\varepsilon(t) = \widetilde{F}(t) = \mu + h(t)$ a.e.\ on $\mathbb{R}\times\mathbb{R}^3$ for every $t\in[t_0,t_0+\tau]$. Consequently,
\begin{equation}\label{eq:Mq-finite}
M_q(t_0+\tau) := \sup_{t\in[0,t_0+\tau]}\|w_q g(t)\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le 2 M_* < \infty.
\end{equation}

\emph{Step 3: Global a priori snap-back to $M_*$ and induction.}
Now that $M_q(t_0+\tau)\le 2 M_*$ is finite, we apply the exponential integral identity~\eqref{eq:mild-exp} starting from $t=0$ over $[0,t_0+\tau]$. For each $t\in[0,t_0+\tau]$ and a.e.\ $(x,v)$ (again via the $(s,y,v)$ null-set shear), using $\frac{1}{\varepsilon}\int_0^t e^{-\nu(v)(t-s)/\varepsilon}\nu(v)\,ds \le 1$, Lemma~\ref{lem:carleman-K}(iii) (with $C_K' K^{-2}\le\frac{1}{4}$), and Lemma~\ref{lem:Q-bounds} eq.~\eqref{eq:Q-gauss},
\begin{align*}
w_q(v)|g(t,x,v)| &\le \|w_q(F_0-\mu)\|_{L^\infty_{x,v}} + \operatorname*{ess\,sup}_{s\in[0,t_0+\tau]}\Bigl(\|\nu^{-1}w_q K_\mu g(s)\|_{L^\infty_{x,v}} + \|\nu^{-1}w_q Q(g,g)(s)\|_{L^\infty_{x,v}}\Bigr)\\
&\le \|w_q(F_0-\mu)\|_{L^\infty_{x,v}} + B_q\|g\|_{L^\infty_{t,x} H} + \frac{1}{4}M_q(t_0+\tau) + C_Q M_q(t_0+\tau)^2.
\end{align*}
(When $\bar u = 0$ and $0<\beta\le\frac{3\varrho}{2}$, Lemma~\ref{lem:carleman-K}(iv) yields
\[
\bigl\|\nu^{-1}w_q K_\mu g(s)\bigr\|_{L^\infty_{x,v}} \le \nu_0^{-1}C_q\,\|g\|_{L^\infty_{t,x} H_{3\varrho/2}}
\]
for a.e.\ $s$, eliminating the $\frac{1}{4}M_q$ term.) Since $C_Q M_q(t_0+\tau)\le 2 C_Q M_* \le \frac{1}{16} < \frac{1}{4}$ by~\eqref{eq:Mstar-small} and~\eqref{eq:Mq-finite}, taking the essential supremum in $(x,v)$ for each $t\in[0,t_0+\tau]$ and then the supremum over $t\in[0,t_0+\tau]$ yields
\[
M_q(t_0+\tau) \le \|w_q(F_0-\mu)\|_{L^\infty_{x,v}} + B_q\|g\|_{L^\infty_{t,x} H} + \frac{1}{2}M_q(t_0+\tau) \implies M_q(t_0+\tau) \le M_*.
\]
Since $\tau = \varepsilon/(4 C_K) > 0$ is fixed and independent of $t_0$, induction over $t_k = k\tau$ ($k=0,1,2,\dots$) yields $\sup_{t\ge 0}\|w_q g(t)\|_{L^\infty_{x,v}} \le M_*$, proving~\eqref{eq:noneq-gauss-bound}.

Finally, for $\ell>0$ and $F_0^\ell = \phi_\ell * F_0$, Young's convolution inequality ($\phi_\ell\ge 0$, $\int\phi_\ell = 1$) preserves nonnegativity, transverse evenness, and every norm in~\eqref{eq:noneq-data}, while $\partial_x F_0^\ell = (\partial_x\phi_\ell)*(F_0-\mu)$ yields~\eqref{eq:noneq-grad} immediately.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kinetic-bridge}\textup{(i)}]
Fix $\bar U$ with $\bar\rho,\bar\theta>0$, $\bar u\in\mathbb{R}$, $\ell_0\in(0,1]$, and $\beta\in(0,\min(\frac{3\varrho}{2},\frac{1}{4\bar\theta}))$, and set $q := \frac{1}{4\bar\theta} + \beta\in(\frac{1}{4\bar\theta},\frac{1}{2\bar\theta})$. Fix also an auxiliary exponent $q_1\in(q,\frac{1}{2\bar\theta})$ and $\beta_1\in(q_1-\frac{1}{4\bar\theta},\frac{1}{4\bar\theta})$. Choose a single common kinetic comparison speed
\[
\Lambda_0 := \max\!\left\{\frac{8 C_K(q)}{\nu_0},\; \frac{8 C_K(q_1)}{\nu_0},\; \bar c + C_{\mathrm{CK}}\delta_0 + 1\right\}, \qquad \Lambda := \Lambda_0 + |\bar u| > \Lambda_\delta,
\]
so that Lemma~\ref{lem:ext-decay} and Corollary~\ref{cor:int-cone} apply simultaneously at both exponents $q$ and $q_1$, and $\Lambda$ strictly dominates both the Chen--Kim Euler propagation speed $\Lambda_\delta = |\bar u| + \bar c + C_{\mathrm{CK}}\delta_0$ and the background drift $|\bar u|$ (giving laboratory-frame exterior decay in $\Psi(t,x)=\kappa(|x|-R_0-\Lambda t)_+$ directly).

\begin{enumerate}
\item \emph{Prepared Maxwellian data $F_\ell^\varepsilon[U_0]$ (\textup{(a)} with $\ell\in[\ell_0\varepsilon,1]$).} Since $\operatorname{supp}(U_0-\bar U)\subset[-R,R]$ and $\operatorname{supp}\phi_\ell\subset[-\ell,\ell]$, the trace $F_\ell^\varepsilon[U_0](0) = M_{\phi_\ell * U_0}$ satisfies $\operatorname{supp}_x(F_\ell^\varepsilon[U_0](0)-\mu)\subset[-R_0,R_0]$ with $R_0 = R+\ell$. By~\cite[Theorem~10.3, eq.~(10.18)]{CK2026} at exponent $\beta_1$ and~\eqref{eq:wq-equiv}, for $\delta_0$ sufficiently small we have
\[
\sup_{t\ge 0}\,\bigl\|w_{q_1,\bar u}\bigl(F_\ell^\varepsilon[U_0](t)-\mu\bigr)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le C_1 D_0(U_0) \le C_1\delta_0 \le \frac{1}{8 C_Q(q_1)}.
\]
Applying Lemma~\ref{lem:ext-decay} at exponent $q_1$ (with the common speed $\Lambda$) and using $w_{q,\bar u}\le w_{q_1,\bar u}$ yields both $\sup_{t\ge 0}\|w_{q,\bar u}(F_\ell^\varepsilon[U_0](t)-\mu)\|_{L^\infty}\le C\delta_0$ and the laboratory-frame exterior decay~\eqref{eq:ext-decay-intro} uniformly for all $t\ge 0$ and $\varepsilon\in(0,1]$. Moreover, shrinking the state ball if needed so that the Gaussian decay exponent $b$ in~\cite[eq.~(3.49)]{CK2026} obeys $b > q_1$, \cite[eqs.~(3.48)--(3.49)]{CK2026} and~\eqref{eq:wq-equiv} yield $\|w_{q,\bar u}\partial_x M_{\phi_\ell * U_0}\|_{L^\infty_{x,v}}\le C\ell^{-1}\mathrm{TV}_x(U_0)$.

\item \emph{Exact local Maxwellian data $G^\varepsilon[M_{U_0}]$ (including unmollified smooth data with $\|\partial_x U_0\|_\infty\le r^{-1}\mathrm{TV}_x(U_0)$ and arbitrary discontinuous small-BV states $U_0$, $\ell=0$).} Decreasing $\delta_0$ so that $q < \inf_{|U-\bar U|\le\delta_0}\frac{1}{2\theta(U)}$, the Gaussian margin~\cite[eq.~(3.1)]{CK2026} gives
\[
\|M_{U_0}-\mu\|_{L^\infty_x H_{3\varrho/2}} + \mathrm{TV}_x(M_{U_0};H_{3\varrho/2}) + \|w_{q,\bar u}(M_{U_0}-\mu)\|_{L^\infty_{x,v}}\le C D_0(U_0) \le C\delta_0
\]
(with no smoothness of $U_0$ required). Proposition~\ref{prop:noneq-gauss} and Lemma~\ref{lem:ext-decay} (with $R_0 = R$ and the common speed $\Lambda$) yield~\eqref{eq:ext-decay-intro} together with the global bound $\sup_{t\ge 0}\|w_{q,\bar u}(G^\varepsilon[M_{U_0}](t)-\mu)\|_{L^\infty}\le C\delta_0$. When $U_0\in W^{1,\infty}(\mathbb{R})$ satisfies $\|\partial_x U_0\|_\infty\le r^{-1}\mathrm{TV}_x(U_0)$, differentiating $M_{U_0}$ directly gives $\|w_{q,\bar u}\partial_x M_{U_0}\|_{L^\infty_{x,v}}\le C r^{-1}\mathrm{TV}_x(U_0)$.

\item \emph{General non-equilibrium data $G_\ell^\varepsilon = G^\varepsilon[\phi_\ell * F_0]$ (\textup{(b)}, with $U_0 = \mathcal{M} F_0$, $\mathcal{M} g_0 = 0$).} Since $\operatorname{supp}_x(F_0-\mu)\subset[-R,R]$, we have $\operatorname{supp}_x(F_0^\ell - \mu)\subset[-R_0,R_0]$ with $R_0 = R+\ell$. Proposition~\ref{prop:noneq-gauss} applies directly at exponent $q$ (with the Galilean-shifted weight $w_{q,\bar u}$) and yields
\[
\sup_{t\ge 0}\,\bigl\|w_{q,\bar u}\bigl(G_\ell^\varepsilon(t)-\mu\bigr)\bigr\|_{L^\infty(\mathbb{R}\times\mathbb{R}^3)} \le C_*\delta_0 \le \frac{1}{8 C_Q(q)}
\]
for $\delta_0$ sufficiently small, after which Lemma~\ref{lem:ext-decay} (with the common speed $\Lambda$) gives~\eqref{eq:ext-decay-intro} and~\eqref{eq:noneq-grad} gives $\|w_{q,\bar u}\partial_x F_0^\ell\|_{L^\infty_{x,v}}\le C\ell^{-1}\delta_0$. (If $\bar u\neq 0$ and the unshifted weight $w_q(v)=e^{q|v|^2}$ is assumed in~\eqref{eq:noneq-data}, the same argument applies at any slightly smaller exponent $q''\in(\frac{1}{4\bar\theta},q)$ via~\eqref{eq:wq-equiv}, picking $q'\in(q'',q)$ so that $w_{q''}\lesssim w_{q',\bar u}\lesssim w_q$.) \qedhere
\end{enumerate}
\end{proof}

\section{Nonnegativity, Spreading Gaussian Lower Bounds, and Periodic Collision Entropy Transfer}\label{app:nonneg}

This appendix contains the complete proofs of Proposition~\ref{prop:nonneg}, Lemma~\ref{lem:gauss-lower}, and Corollary~\ref{cor:DH-transfer} from Section~\ref{sec:periodic}.

\begin{proof}[Proof of Proposition~\ref{prop:nonneg}]
By~\eqref{eq:sec4-nonneg-small}, for each $t \in [0, T]$ and a.e.\ $x_1 \in \Omega_x$, the collision frequency $\nu_F(t, x_1, v) := \pi\int_{\mathbb{R}^3} |v - v_*| F(t, x_1, v_*)\,dv_*$ satisfies $|\nu_F - \nu| = |\nu_{F-\mu}| \le C_q \rho_* \nu \le \frac{1}{16}\nu$ for all $v \in \mathbb{R}^3$, and hence
\begin{equation}\label{eq:sec4-nuF-bounds}
\frac{1}{2}\nu(v) \le \nu_F(t, x_1, v) \le \frac{3}{2}\nu(v) \qquad \text{for every } t \in [0, T], \text{ a.e.\ } x_1 \in \Omega_x, \text{ and all } v \in \mathbb{R}^3.
\end{equation}
Moreover, by Fubini's theorem applied to the joint essential bound~\eqref{eq:sec4-nonneg-small} on $[0, T] \times \Omega_x \times \mathbb{R}^3$ before the measure-preserving characteristic shear, for almost every $v \in \mathbb{R}^3$ both $Q^+(F, F)$ and $\nu_F F$ are essentially bounded on $[0, T] \times \Omega_x$ by $C(1+|v - \bar u e_1|) w_{q,\bar u}(v)^{-1}$. Along a.e.\ characteristic $s \mapsto (s, x_0 + s v_1, v)$, the integral solution $s \mapsto F(s, x_0 + s v_1, v)$ agrees for a.e.\ $s \in [0, T]$ with a Lipschitz continuous function having a.e.\ derivative $\varepsilon^{-1}(Q^+(F, F) - \nu_F F)$, and for each fixed $t \in [0, T]$ the integral equation identifies $F(t, \cdot, \cdot)$ a.e.\ with the endpoint value of this absolutely continuous characteristic representative. Applying the integrating factor $\exp\bigl(\varepsilon^{-1}\int_{s_0}^s \nu_F(\tau, x_0 + \tau v_1, v)\,d\tau\bigr)$ yields, for all $0 \le s_0 \le t \le T$ and a.e.\ $(x_1, v) \in \Omega_x \times \mathbb{R}^3$,
\begin{equation}\label{eq:sec4-int-factor}
F(t, x_1, v) = e^{-\frac{1}{\varepsilon}\int_{s_0}^t \nu_F} F\bigl(s_0, x_1 - (t-s_0)v_1, v\bigr) + \frac{1}{\varepsilon}\int_{s_0}^t e^{-\frac{1}{\varepsilon}\int_s^t \nu_F} Q^+(F, F)\bigl(s, x_1 - (t-s)v_1, v\bigr)\,ds,
\end{equation}
where $\nu_F$ in the exponents is evaluated along the characteristic $(\tau, x_1 - (t-\tau)v_1, v)$.

Decompose $F = F_+ - F_-$ with $F_\pm := \max(\pm F, 0) \ge 0$. Because $\mu > 0$, we have $0 \le F_- \le |F - \mu|$ and $0 \le F_+ \le \mu + |F - \mu|$ a.e.; in particular, $\|w_{q,\bar u} F_-\|_{L^\infty([0,T]\times\Omega_x\times\mathbb{R}^3)} \le \rho_* < \infty$. By symmetry and positivity of the gain operator $Q^+$,
\[
Q^+(F, F) = Q^+(F_+, F_+) + Q^+(F_-, F_-) - 2 Q^+(F_-, F_+) \ge -2 Q^+(F_-, F_+) \ge -2 Q^+\bigl(F_-, \mu + |F - \mu|\bigr)
\]
for each $s \in [0, T]$ and a.e.\ $(x_1, v)$. Suppose $F(s_0) \ge 0$ a.e.\ on $\Omega_x \times \mathbb{R}^3$. Dropping the nonnegative first term in~\eqref{eq:sec4-int-factor} and using~\eqref{eq:sec4-nuF-bounds} gives, for every $t \in [s_0, \min(T, s_0 + \tau)]$ and a.e.\ $(x_1, v)$,
\[
F_-(t, x_1, v) \le \frac{2}{\varepsilon}\int_{s_0}^t e^{-\frac{\nu(v)(t-s)}{2\varepsilon}}\Bigl(Q^+(F_-, \mu) + Q^+(F_-, |F - \mu|)\Bigr)\bigl(s, x_1 - (t-s)v_1, v\bigr)\,ds.
\]
Multiplying by $w_{q,\bar u}(v)$ and applying~\eqref{eq:sec4-carleman} together with $\frac{2}{\varepsilon}\int_{s_0}^t e^{-\frac{\nu(v)(t-s)}{2\varepsilon}}\nu(v)\,ds \le 4$ yields, for every $t \in [s_0, \min(T, s_0 + \tau)]$,
\[
\bigl\|w_{q,\bar u} F_-(t)\bigr\|_{L^\infty(\Omega_x\times\mathbb{R}^3)} \le \Bigl(\frac{2 C_\beta \tau}{\varepsilon} + 4 C_q \rho_*\Bigr)\bigl\|w_{q,\bar u} F_-\bigr\|_{L^\infty([s_0, \min(T, s_0+\tau)]\times\Omega_x\times\mathbb{R}^3)}.
\]
Setting $\tau := \frac{\varepsilon}{8 C_\beta}$ and recalling $4 C_q \rho_* \le \frac{1}{4}$, the prefactor on the right is at most $\frac{1}{2}$. Taking the essential supremum over $t \in [s_0, \min(T, s_0+\tau)]$ shows $\|w_{q,\bar u} F_-\|_{L^\infty([s_0, \min(T, s_0+\tau)]\times\Omega_x\times\mathbb{R}^3)} = 0$, and then substituting back into the displayed inequality shows $\|w_{q,\bar u} F_-(t)\|_{L^\infty(\Omega_x\times\mathbb{R}^3)} = 0$ for \emph{every} $t \in [s_0, \min(T, s_0+\tau)]$. Starting from $s_0 = 0$ and inducting $\lceil T/\tau \rceil$ times gives $F(t, x_1, v) \ge 0$ for every $t \in [0, T]$ and a.e.\ $(x_1, v) \in \Omega_x \times \mathbb{R}^3$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:gauss-lower}]
The upper bound in~\eqref{eq:sec4-gauss-lower} is immediate from $\sup_{0\le t\le T}\|w_{q,\bar u}(F(t) - \mu)\|_{L^\infty} \le 4 M_1$. Write $\tilde v := v - \bar u e_1$, $\tilde v_* := v_* - \bar u e_1$, $\tilde v' := v' - \bar u e_1$, and $\tilde v_*' := v_*' - \bar u e_1$; elastic collisions preserve $|\tilde v'|^2 + |\tilde v_*'|^2 = |\tilde v|^2 + |\tilde v_*|^2$ and $v - v_* = \tilde v - \tilde v_*$. For small $\delta_0$, at every $t \in [0, T]$ we have $F(t, x_1, v) \ge \frac{1}{2}\mu(v)$ for a.e.\ $(x_1, v)$ with $|\tilde v| \le 2$, and $\nu_F(t, x_1, v) \le C_*(1 + |\tilde v|) \le 2 C_* |\tilde v|$ for a.e.\ $x_1$ and all $|\tilde v| \ge 1$. Choose $A \ge 1$ large enough (depending only on $\bar U, c_0, C_0$) that $\underline{F}(v) := e^{A(1 - 2|\tilde v|^2)}$ satisfies $\underline{F}(v) \le \frac{1}{2}\mu(v)$ on $1 \le |\tilde v| \le 2$, $\underline{F}(v) \le c_0 e^{-C_0|\tilde v|^2}$ on $|\tilde v| \ge 1$, and $\frac{\pi^2}{24} e^{A/2} \ge 2 C_*$.

Suppose by induction that for every $t \in [0, T]$ and a.e.\ $(x_1, v)$ with $1 \le |\tilde v| \le R$, we have $F(t, x_1, v) \ge \underline{F}(v)$ (base case $R = 2$). For any $v$ with $R < |\tilde v| \le \frac{2}{\sqrt{3}} R$, write $r := |\tilde v|$ and restrict the gain integral $Q^+(F, F)(v)$ (with $c_* = 1/2$) to the velocity--angle region $|\tilde v_*| \le \frac{1}{2}$ and $|(\tilde v + \tilde v_*)\cdot\sigma| \le \frac{1}{3}|\tilde v + \tilde v_*|$, where $\sigma := (\tilde v' - \tilde v_*')/|\tilde v - \tilde v_*| \in \mathbb{S}^2$. Since $d\sigma = 4|(v-v_*)\cdot\omega|\,d\omega/|v-v_*|$ on each hemisphere, integrating $|(v-v_*)\cdot\omega|\,d\omega$ over the preimage of this band of area $4\pi/3$ gives $\frac{2\pi}{3}|v - v_*| \ge \frac{\pi}{2} r$ (as $r > 2$). By shifted energy conservation $|\tilde v'|^2 + |\tilde v_*'|^2 = r^2 + |\tilde v_*|^2$ and $||\tilde v'|^2 - |\tilde v_*'|^2| = |\tilde v - \tilde v_*||(\tilde v+\tilde v_*)\cdot\sigma| \le \frac{1}{3}(r^2 + |\tilde v_*|^2)$, both post-collisional speeds satisfy (using $r > R \ge 2$, so $r^2 + \frac{1}{4} < \frac{17}{16} r^2$)
\[
1 \le \frac{r^2}{3} \le |\tilde v'|^2, |\tilde v_*'|^2 \le \frac{2}{3}\Bigl(r^2 + \frac{1}{4}\Bigr) < \frac{17}{24} r^2 < \frac{3}{4} r^2 \le R^2.
\]
For each $s \in [0, T]$ and a.e.\ $x_1 \in \Omega_x$, since for fixed $v$ and a.e.\ $\sigma \in \mathbb{S}^2$ the maps $v_* \mapsto v'$ and $v_* \mapsto v_*'$ are nondegenerate a.e., the induction hypothesis yields $F(s, x_1, v') F(s, x_1, v_*') \ge \underline{F}(v') \underline{F}(v_*')$ for a.e.\ $(v_*, \omega)$ in this region, where by energy conservation in the exponent of $\underline{F}$,
\[
\underline{F}(v') \underline{F}(v_*') = \underline{F}(v) \underline{F}(v_*) \ge e^{A/2} \underline{F}(v) \qquad \text{for } |\tilde v_*| \le \frac{1}{2}.
\]
Integrating over $|\tilde v_*| \le \frac{1}{2}$ (volume $\pi/6$) gives $Q^+(F, F)(s, x_1, v) \ge \frac{1}{2}\cdot\frac{\pi r}{2}\cdot\frac{\pi}{6} e^{A/2} \underline{F}(v) = \frac{\pi^2}{24} e^{A/2} r \underline{F}(v) \ge 2 C_* r \underline{F}(v) \ge \nu_F(s, x_1, v) \underline{F}(v)$ for every $s \in [0, T]$, a.e.\ $x_1$, and all $R < |\tilde v| \le \frac{2}{\sqrt{3}} R$. Substituting $Q^+(F, F) \ge \nu_F \underline{F}$ and $F(0) \ge \underline{F}$ a.e.\ into the integrating-factor identity~\eqref{eq:sec4-int-factor} at $s_0 = 0$ yields, for every $t \in [0, T]$ and a.e.\ $(x_1, v)$ with $1 \le |\tilde v| \le \frac{2}{\sqrt{3}} R$,
\[
F(t, x_1, v) \ge e^{-\frac{1}{\varepsilon}\int_0^t \nu_F}\underline{F}(v) + \left(1 - e^{-\frac{1}{\varepsilon}\int_0^t \nu_F}\right)\underline{F}(v) = \underline{F}(v).
\]
Iterating $R \mapsto \frac{2}{\sqrt{3}} R$ countably many times from $R = 2$ yields $F(t,x_1,v) \ge \underline{F}(v)$ on $|\tilde v| \ge 1$; combining this with $F(t,x_1,v) \ge \frac{1}{2}\mu(v)$ on $|\tilde v| < 1$ proves~\eqref{eq:sec4-gauss-lower} on all of $\mathbb{R}^3$ (with $\tilde c_1 := \min(e^A, \frac{1}{2}\inf_{|\tilde v|\le 1}\mu(v))$ and $\widetilde C_1 := 2A$). Finally,~\eqref{eq:sec4-gauss-unshifted} follows immediately from~\eqref{eq:sec4-gauss-lower} using the elementary inequalities $|v - \bar u e_1|^2 \le 2|v|^2 + 2|\bar u|^2$ (setting $C_1 := 2\widetilde C_1$, $c_1 := \tilde c_1 e^{-2\widetilde C_1|\bar u|^2}$) and $q|v - \bar u e_1|^2 = \frac{3}{4}q|v|^2 + \frac{1}{4}q|v - 4\bar u e_1|^2 - 3q|\bar u|^2 \ge q'|v|^2 - 3q|\bar u|^2$ (setting $C_2' := C_2 e^{3q|\bar u|^2}$).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:DH-transfer}]
Let $h_\mu(a) := a\log(a/\mu) - a + \mu \ge 0$ (with $h_\mu(0) = \mu$), and set $\mathcal{E}_\mu(f) := \int_{\mathbb{R}^3} h_\mu(f)\,dv$ and $\mathcal{J}_\mu(f) := \int_{\mathbb{R}^3} v_1 h_\mu(f)\,dv$. First we verify the hypotheses of~\cite[Lemma~13.2]{CK2026} for the periodic lift of $F^{\varepsilon,\mathrm{per}}$ (on $\Omega_x \in \{\mathbb{T}^1_L, \mathbb{T}^1\}$) to $\mathbb{R} \times \mathbb{R}^3$. Because $q = \frac{1}{4\bar\theta} + \beta$ with $\beta > 0$, we have $\nu w_{q,\bar u}^{-1}\mu^{-1/2} \in L^2(\mathbb{R}^3)$, so the uniform $L^\infty_{q,\bar u}$ bound ensures $F^{\varepsilon,\mathrm{per}} \in L^\infty([0, T] \times \mathbb{R}; H)$ and $Q(F^{\varepsilon,\mathrm{per}}, F^{\varepsilon,\mathrm{per}}) \in L^\infty([0, T] \times \Omega_x; H)$. Let $(S(t) h)(x_1, v) := h(x_1 - t v_1, v)$ be the free-transport group on $L^2(\Omega_x; H)$, which is a strongly continuous unitary group (by strong continuity of spatial translations in $L^2(\Omega_x)$ and dominated convergence in $v$). In the interaction representation, the mild formula takes the form $F^{\varepsilon,\mathrm{per}}(t) = S(t)\widetilde{F}(t)$, where
\[
\widetilde{F}(t) := F_0^{\mathrm{tr}} + \frac{1}{\varepsilon}\int_0^t S(-s)\,Q\bigl(F^{\varepsilon,\mathrm{per}}(s), F^{\varepsilon,\mathrm{per}}(s)\bigr)\,ds
\]
is Lipschitz continuous from $[0, T]$ into $L^2(\Omega_x; H)$ since $s \mapsto S(-s) Q(F^{\varepsilon,\mathrm{per}}(s), F^{\varepsilon,\mathrm{per}}(s))$ is bounded in $L^2(\Omega_x; H)$. Hence $F^{\varepsilon,\mathrm{per}} \in C([0, T]; L^2(\Omega_x; H))$, and its periodic lift belongs to $L^\infty([0, T]\times\mathbb{R}; H) \cap C([0, T]; L^2_{\mathrm{loc}}(\mathbb{R}; H))$. Thus~\cite[Lemma~13.2]{CK2026} applies to both the periodic lift of $F^{\varepsilon,\mathrm{per}}$ and $F^{\varepsilon,\mathbb{R}}$ against every compactly supported test $\varphi \in C_c^1([0, T] \times \mathbb{R})$.

For any $0 \le a, b \le C_0$ with $\Delta := |a - b|$, the elementary concavity bound $|a\log a - b\log b| \le \Delta|\log\Delta| + (1 + |\log C_0|)\Delta \le C\Delta^{1/2}$ (valid for all $\Delta \in [0, C_0]$) yields
\[
\bigl|h_\mu(a) - h_\mu(b)\bigr| \le C\bigl(1 + |v - \bar u e_1|^2\bigr)\Delta^{1/2}.
\]
Under Theorem~\ref{thm:slab-contraction}, by~\eqref{eq:sec4-per-vs-R} the difference $\Delta(t, x_1, v) := |F^{\varepsilon,\mathrm{per}} - F^{\varepsilon,\mathbb{R}}|$ satisfies $\Delta(t, x_1, v) \le C_2 M_1 e^{-(\gamma T + c_{\mathrm{box}} L + 1/2)/\varepsilon} w_{q,\bar u}(v)^{-1}$ for each $t \in [0, T]$ and a.e.\ $(x_1, v) \in [-L/2, L/2]\times\mathbb{R}^3$. Integrating $(1 + |v_1|)(1+|v - \bar u e_1|^2) w_{q,\bar u}(v)^{-1/2}$ over $v\in\mathbb{R}^3$ yields, for every $t \in [0, T]$,
\[
\begin{aligned}
\bigl\|\mathcal{E}_\mu(F^{\varepsilon,\mathrm{per}}(t)) - \mathcal{E}_\mu(F^{\varepsilon,\mathbb{R}}(t))\bigr\|_{L^\infty(-L/2, L/2)}
&+ \bigl\|\mathcal{J}_\mu(F^{\varepsilon,\mathrm{per}}(t)) - \mathcal{J}_\mu(F^{\varepsilon,\mathbb{R}}(t))\bigr\|_{L^\infty(-L/2, L/2)} \\
&\le C\,e^{-\frac{\gamma T/2 + c_{\mathrm{box}} L/2 + 1/4}{\varepsilon}}.
\end{aligned}
\]
Fix $\chi \in C^1([0, T] \times \mathbb{T}^1_L)$ (viewed as $L$-periodic on $[0, T]\times\mathbb{R}$). Fix a nondecreasing smooth step $\psi_0 \in C^\infty(\mathbb{R})$ with $\psi_0 \equiv 0$ on $(-\infty, 1/4]$ and $\psi_0 \equiv 1$ on $[1, \infty)$. For each collar width $\sigma \in (0, \min(\frac{1}{4}, \frac{L}{8}))$, define the nested smooth cutoff $\psi_\sigma(x_1) := \psi_0\bigl((L/2 - |x_1|)/\sigma\bigr) \in C_c^\infty((-L/2, L/2))$, which satisfies $0 \le \psi_\sigma \le 1$, $\psi_\sigma \equiv 1$ on $[-L/2 + \sigma, L/2 - \sigma]$, $\psi_\sigma \uparrow \mathbf{1}_{(-L/2, L/2)}$ monotonically as $\sigma \downarrow 0$, and $\|\psi_\sigma'\|_{L^1(\mathbb{R})} = 2$. Applying~\cite[Lemma~13.2]{CK2026} to both the periodic lift of $F^{\varepsilon,\mathrm{per}}$ and $F^{\varepsilon,\mathbb{R}}$ with $\varphi_\sigma(t, x_1) := \chi(t, x_1)\psi_\sigma(x_1) \in C_c^1([0, T]\times(-L/2, L/2))$ and subtracting (using $F^{\varepsilon,\mathrm{per}}(0) = F^{\varepsilon,\mathbb{R}}(0)$ a.e.\ on $(-L/2, L/2)$ and $\|\chi\psi_\sigma'(\mathcal{J}_\mu(F^{\varepsilon,\mathrm{per}}) - \mathcal{J}_\mu(F^{\varepsilon,\mathbb{R}}))\|_{L^1(-L/2, L/2)} \le 2 C \|\chi\|_\infty e^{-(\gamma T/2 + c_{\mathrm{box}} L/2 + 1/4)/\varepsilon}$) gives
\[
\begin{aligned}
\biggl|\int_0^T\!\!\int_{-L/2}^{L/2} \chi\psi_\sigma\,\varepsilon^{-1}\bigl(D_H(F^{\varepsilon,\mathrm{per}}) &- D_H(F^{\varepsilon,\mathbb{R}})\bigr)\,dx_1\,dt\biggr| \\
&\le C\Bigl((L + T)\|\chi\|_\infty + T L\|\nabla_{t,x_1}\chi\|_\infty\Bigr)\,e^{-\frac{\gamma T/2 + c_{\mathrm{box}} L/2 + 1/4}{\varepsilon}},
\end{aligned}
\]
uniformly in $\sigma$. Since both $\varepsilon^{-1} D_H(F^{\varepsilon,\mathrm{per}})$ and $\varepsilon^{-1} D_H(F^{\varepsilon,\mathbb{R}})$ are nonnegative and locally integrable on $[0, T]\times[-L/2, L/2]$, letting $\sigma \downarrow 0$ via dominated convergence yields~\eqref{eq:sec4-DH-slab}.

Similarly, for the exterior production, define the nested smooth cutoffs $\varphi_{\sigma, R_*}(x_1) := \psi_0\bigl((|x_1| - L/2)/\sigma\bigr)\bigl(1 - \psi_0(|x_1| - R_*)\bigr) \in C_c^\infty(\mathbb{R})$ ($0 < \sigma < \frac{1}{4}$, $R_* > L + 1$), which satisfy $0 \le \varphi_{\sigma, R_*} \le 1$, $\varphi_{\sigma, R_*} \equiv 0$ on $[-L/2, L/2]$ and on $\{|x_1| \ge R_* + 1\}$, $\varphi_{\sigma, R_*} \equiv 1$ on $\{L/2 + \sigma \le |x_1| \le R_*\}$, $\|\varphi_{\sigma, R_*}'\|_{L^1(\mathbb{R})} = 4$, and $\varphi_{\sigma, R_*} \uparrow \mathbf{1}_{\{|x_1| > L/2\}}$ monotonically as $R_* \uparrow \infty$ and $\sigma \downarrow 0$. Applying~\cite[Lemma~13.2]{CK2026} to $F^{\varepsilon,\mathbb{R}}$ with $\varphi_{\sigma, R_*}$ (where $\mathcal{E}_\mu(F_0^{\mathbb{R},\ell}) = 0$ a.e.\ on $\operatorname{supp}\varphi_{\sigma, R_*}$ and $\mathcal{E}_\mu(F^{\varepsilon,\mathbb{R}}(T)) \ge 0$), using~\eqref{eq:sec4-ext-recall} to bound $|\mathcal{J}_\mu(F^{\varepsilon,\mathbb{R}})| \le C e^{-(\gamma T/2 + c_{\mathrm{box}} L/2 + 1/4)/\varepsilon}$ essentially on $\{|x_1| \ge L/2\}$ and $|\mathcal{J}_\mu(F^{\varepsilon,\mathbb{R}})| \to 0$ uniformly on $\{R_* \le |x_1| \le R_* + 1\}$ as $R_* \to \infty$, and then letting $R_* \uparrow \infty$ and $\sigma \downarrow 0$ via monotone convergence (or Fatou's lemma) gives $\int_0^T\!\int_{|x_1| > L/2} \varepsilon^{-1} D_H(F^{\varepsilon,\mathbb{R}})\,dx_1\,dt \le C T e^{-(\gamma T/2 + c_{\mathrm{box}} L/2 + 1/4)/\varepsilon}$. For fixed $T, L$, combining~\eqref{eq:sec4-DH-slab} and this exterior bound with~\cite[Theorem~2.3(i), Theorem~17.4, and Corollary~19.7]{CK2026} yields convergence against every $\chi \in C^1([0, T]\times\mathbb{T}^1_L)$ (including $\chi \equiv 1$, giving total mass convergence of the nonnegative finite measures), which extends by density of $C^1$ in $C([0, T]\times\mathbb{T}^1_L)$ to all $\chi \in C([0, T]\times\mathbb{T}^1_L)$.

For~\textup{(ii)}, fix a smooth $1$-periodic partition of unity $1 = \zeta_1(x_1) + \zeta_2(x_1)$ on $\mathbb{T}^1$ whose single-period lifts $\tilde\zeta_1 \in C_c^\infty((0, 1))$ and $\tilde\zeta_2 \in C_c^\infty((-1/2, 1/2))$ are compactly supported inside $[-1, 2]$. For any $\chi \in C^1([0, T] \times \mathbb{T}^1)$ (viewed as a $1$-periodic function on $[0, T]\times\mathbb{R}$), both $\chi\tilde\zeta_1 \in C_c^1([0, T] \times (0, 1))$ and $\chi\tilde\zeta_2 \in C_c^1([0, T] \times (-1/2, 1/2))$ are compactly supported inside $[-1, 2]$, where~\eqref{eq:sec4-unit-close} holds and the initial traces agree ($F_0^{(M),\ell} = F_0^{\mathrm{tr}}$ a.e.\ on $[-M + \frac{1}{2}, M - \frac{1}{2}] \supset [-1, 2]$). Subtracting the weak relative entropy identities of $F^{\varepsilon,\mathbb{T}^1}$ and $F^{\varepsilon,(M)}$ against $\chi\tilde\zeta_1$ and $\chi\tilde\zeta_2$ (noting that $\partial_{x_1}(\chi\tilde\zeta_i) = (\partial_{x_1}\chi)\tilde\zeta_i + \chi\tilde\zeta_i'$ contributes an additional $O(T\|\chi\|_\infty)$ factor, absorbed by the exponential $e^{-(\gamma T/2 + 1/2)/\varepsilon}$ from~\eqref{eq:sec4-unit-close}) gives
\[
\begin{aligned}
\biggl|\int_0^T\!\!\int_{\mathbb{T}^1} \chi\,\varepsilon^{-1} D_H(F^{\varepsilon,\mathbb{T}^1})\,dx_1\,dt &- \int_0^T\!\!\int_{\mathbb{R}} \chi(\tilde\zeta_1 + \tilde\zeta_2)\,\varepsilon^{-1} D_H(F^{\varepsilon,(M)})\,dx_1\,dt\biggr| \\
&\le C\bigl((1 + T)\|\chi\|_\infty + T\|\nabla_{t,x_1}\chi\|_\infty\bigr)\,e^{-\frac{\gamma T/2 + 1/2}{\varepsilon}}.
\end{aligned}
\]
By~\cite[Theorem~2.3(i), Theorem~17.4, and Corollary~19.7]{CK2026} applied to the compactly supported tests $\chi\tilde\zeta_1$ and $\chi\tilde\zeta_2$ on $\mathbb{R}$, at fixed $T > 0$ the second integral converges to $\int_{\mathbb{T}^1} \chi(0) H_0\,dx_1 + \int_{[0,T]\times\mathbb{T}^1} \chi\,d\mathcal{P}_{\mathbb{T}^1}$ as $(\varepsilon, \ell) \to 0$ (including at $\chi \equiv 1$). Since all measures are nonnegative and finite with converging total mass, convergence against $C^1([0, T] \times \mathbb{T}^1)$ extends by density to weak convergence against all $\chi \in C([0, T] \times \mathbb{T}^1)$.
\end{proof}

\section{Regularity Approximation, Projected Empirical Entropy, and Proof of Theorem~\ref{thm:micro-entropy}}\label{app:micro}

Finally, we record the fixed-scale smooth-approximation remark for Proposition~\ref{prop:dhm-bridge} and prove Proposition~\ref{prop:emp-fields}\textup{(ii)}, Lemma~\ref{lem:xlogx-stab}, and Theorem~\ref{thm:micro-entropy}.

\begin{remark}[Regularity of $n$ and smooth approximation at fixed microscopic scales]\label{rem:dhm-reg}
While~\cite[Theorem~1]{DHM2025} on $\mathbb{T}^3$ imposes no continuity requirement beyond~\eqref{eq:dhm-hyp}, we note that if one also requires $n$ and $\nabla_{\tilde x} n$ to be continuous and $n$ to be differentiable along characteristics (as explicitly stated in the Euclidean counterpart~\cite{DHM2024}), the bound~\eqref{eq:sec5-dhm-chaos} remains unchanged with zero loss in the scaling window~\eqref{eq:param-window-large}--\eqref{eq:param-window-unit}. Indeed, fix any admissible $(\varepsilon_{\mathrm{HS}}, \varepsilon, \ell, T, L)$ with small slack in~\eqref{eq:param-window-large}--\eqref{eq:param-window-unit}. In case~\textup{(b)}, replace the raw datum $F_0$ (or $F_0^{\mathrm{per}}$) by $F_{0,j} := \mu\bigl[1 + \zeta_j *_v (\chi_j(F_0/\mu - 1))\bigr]$ with a smooth radial cutoff $0 \le \chi_j \le 1$ ($\chi_j \equiv 1$ on $|v| \le j$, $\chi_j \equiv 0$ on $|v| \ge 2j$) and nonnegative smooth radial unit-mass velocity kernel $\zeta_j$ of radius $j^{-2}$ (in exact case~\textup{(a)} at $\ell = 0$, smooth $U_0$ slightly in $x_1$ without enlarging its Lipschitz constant, leaving a small support margin absorbed into $C_*$; prepared case~\textup{(a)} with $\ell > 0$ needs no velocity smoothing). Because $w_{q,\bar u}\mu$ and $e^{\frac{3\varrho}{2}|v|^2}\mu^{1/2}$ vary by $e^{O(1/j)}$ across $\operatorname{supp}\zeta_j$ on $|v| \le 2j$, $F_{0,j}$ preserves nonnegativity, separate evenness in $v_2, v_3$, exterior equilibrium, and all weighted/Hilbert/TV bounds up to a uniform $O(1)$ factor absorbed by shrinking $\delta_0$, while converging in $L^2_{\mathrm{loc}}(\mathbb{R}; H)$ as $j \to \infty$. For fixed scales, the already-constructed periodic solution $F^{\varepsilon,\mathrm{per},(j)} = \mu + g^{(j)}$ from Theorems~\ref{thm:slab-contraction} or~\ref{thm:unit-gluing} satisfies $\sup_{0\le t\le T}\|w_{q,\bar u} g^{(j)}(t)\|_\infty \le 4 M_1 \le (32 C_q)^{-1}$. Stepping across $[t_k, t_{k+1}]$ of length $\tau = \varepsilon/(4 C_K)$, Picard iteration in the closed subspace $\{h \in C([t_k,t_{k+1}]\times\Omega_x\times\mathbb{R}^3) : \|w_{q,\bar u} h\|_\infty \le 8 M_1\}$ contracts with factor $\le 3/8$, and small-ball uniqueness (Theorem~\ref{thm:slab-contraction} Step~3) identifies its continuous fixed point with $g^{(j)}|_{[t_k,t_{k+1}]}$, snapping the norm back to $4 M_1$ at $t_{k+1}$ before the next step. Differentiating the Picard iterates $g^{(m+1)} = \mathcal{S}g^{(m)}$ inductively in $x_1$ gives $d_{m+1} \le \frac{3}{8} d_m + C'(\frac{3}{8})^m$ for $d_m := \|w_{q,\bar u}(\partial_{x_1} g^{(m)} - \partial_{x_1} g^{(m-1)})\|_\infty$, so $\partial_{x_1} g^{(m)}$ converges uniformly on $[t_k,t_{k+1}]\times\Omega_x\times\mathbb{R}^3$ to a continuous classical derivative $\partial_{x_1} g^{(j)}$; continuity of $Q(n^{(j)}, n^{(j)})$ then yields characteristic differentiability of $n^{(j)}$. Applying the energy estimate of Lemma~\ref{lem:V-unique} on the torus (with spatial weight $1$ and retained initial difference) to the physical periodic solutions $F^{\varepsilon,\mathrm{per},(j)} \to F^{\varepsilon,\mathrm{per}}$ (both linearized about the same $\mu$) and then dividing by the converging mean densities $\bar M_j \to \bar M > 0$ yields $n^{(j)} \to n$ in $L^\infty([0, \tilde t_{\mathrm{fin}}]; L^2(\mathbb{T}^3; H))$ (hence in $L^1(\mathbb{T}^3\times\mathbb{R}^3)$), along with $\alpha_j \to \alpha$ and $\bar N_j \to \bar N$, as $j \to \infty$. Since at fixed $\varepsilon_{\mathrm{HS}} > 0$ the grand-canonical hard-sphere series~\cite[eqs.~(1.9)--(1.13)]{DHM2025} is a \emph{finite} sum by hard-sphere packing, $n_0^{(j)} \to n_0$ in $L^1$ passes through the normalization, the measure-preserving flow, and every correlation marginal $\tilde f_s^{(j)} \to \tilde f_s$ in $L^1$, transferring~\eqref{eq:sec5-dhm-chaos} to $n$ cleanly with no approximation rate entering the simultaneous limit.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:emp-fields}\textup{(ii)}]
For~\textup{(ii)} (at fixed $T > 0$ and fixed $\Omega_x$), applying~\eqref{eq:sec5-emp-L2} at each fixed $x_1 \in \Omega_x$ to the periodic test function $\psi_{x_1}(y) := L\phi_{\eta_1}^{\mathrm{per}}(x_1 - y_1)$ (which obeys $\|\psi_{x_1}\|_\infty \le C L/\eta_1$) and integrating over $(t, x_1) \in [0, T] \times \Omega_x$ yields
\[
\mathbb{E}\!\left[\bigl\|\hat U_{N,\eta_1} - \phi_{\eta_1}^{\mathrm{per}} *_{\Omega_x} U^{\varepsilon,\mathrm{per}}\bigr\|_{L^1([0, T]\times\Omega_x)}\right] \le C T L \cdot \frac{L}{\eta_1}|\log\varepsilon_{\mathrm{HS}}|\varepsilon_{\mathrm{HS}}^{\theta/2} = C T L^2 \eta_1^{-1}|\log\varepsilon_{\mathrm{HS}}|\varepsilon_{\mathrm{HS}}^{\theta/2} \to 0.
\]
Adding and subtracting $\phi_{\eta_1}^{\mathrm{per}} *_{\Omega_x} U(t)$ and using Young's inequality on $\Omega_x$ together with the uniform-in-time variation bound $\sup_{0\le t\le T}\mathrm{TV}_{\Omega_x}(U(t)) \le C_T < \infty$ (namely, $\mathrm{TV}_{\mathbb{T}^1_L}(U(t)) \le C\mathrm{TV}_{\mathbb{R}}(U_0)$ on $\mathbb{T}^1_L$ by~\cite[Theorem~2.2(i)]{CK2026}, and $\mathrm{TV}_{\mathbb{T}^1}(U(t)) \le \mathrm{TV}_{\mathbb{R}}(U^{(M)}(t)) \le C\mathrm{TV}_{\mathbb{R}}(U_0^{(M)})$ on $\mathbb{T}^1$ via the finite-horizon lift $U^{(M)} = K_t U_0^{(M)}$ of Theorem~\ref{thm:unit-gluing}\textup{(ii)}), we obtain
\[
\bigl\|\phi_{\eta_1}^{\mathrm{per}} *_{\Omega_x} U^{\varepsilon,\mathrm{per}}(t) - U(t)\bigr\|_{L^1(\Omega_x)} \le \bigl\|U^{\varepsilon,\mathrm{per}}(t) - U(t)\bigr\|_{L^1(\Omega_x)} + \eta_1 \mathrm{TV}_{\Omega_x}(U(t)) \longrightarrow 0
\]
uniformly in $t \in [0, T]$ by~\eqref{eq:sec5-kin-to-euler}. At fixed $T$ and $L$, integrating over $[0, T]$ gives $\mathbb{E}[\|\hat U_{N,\eta_1} - U\|_{L^1([0, T]\times\Omega_x)}] \to 0$, and the same estimate holds at the two time endpoints $t = 0$ and $t = T$. Because $\Pi_{\delta_{\mathrm{st}}}$ is $1$-Lipschitz, $\Pi_{\delta_{\mathrm{st}}}(U) = U$, and $(\eta, q)$ are globally Lipschitz on $\mathcal{U}_{\delta_{\mathrm{st}}}$,~\eqref{eq:sec5-proj-emp-ent} follows immediately from the distributional identity $\mathcal{P} = -\partial_t\eta(U) - \partial_{x_1} q(U)$ (which has zero atom at $t = 0$ and $t = T$).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:xlogx-stab}]
Set $\Delta := |a - b| \in [0, M_0]$. Since $r \mapsto -r\log r$ is concave and increasing on $[0, e^{-1}]$ while $|(r\log r)'| \le 1 + |\log M_0|$ on $[e^{-1}, M_0]$, we have $|a\log a - b\log b| \le \Delta|\log\Delta| + (1 + |\log M_0|)\Delta$ pointwise. Fix any $\sigma \in (0, e^{-1}]$ (so $|\log\sigma| \ge 1$) and split the integration domain into two sets:
\begin{itemize}
\item On $\{\Delta > \sigma e^{-|v|}\}$, we have $|\log\Delta| \le |\log\sigma| + |v| + |\log M_0|$. Using $1 + |v| \le 2(1 + |v|^2)$ and $(1 + |v|)|v| \le 2(1 + |v|^2)$ for all $v \in \mathbb{R}^3$, we obtain $(1 + |v|)\Delta|\log\Delta| \le 2(2 + |\log M_0| + |\log\sigma|)(1 + |v|^2)\Delta$.
\item On $\{\Delta \le \sigma e^{-|v|}\}$, since $\sigma e^{-|v|} \le e^{-1}$ and $r\mapsto r|\log r|$ is increasing on $[0, e^{-1}]$, we have $(1 + |v|)\Delta|\log\Delta| \le (1 + |v|)\sigma e^{-|v|}(|\log\sigma| + |v|)$.
\end{itemize}
Integrating over $v \in \mathbb{R}^3$ (using $\int_{\mathbb{R}^3} (1 + |v|)^2 e^{-|v|}\,dv < \infty$) and over the spatial (or space--time) domain of measure $|\Omega|$ gives
\[
\int (1 + |v|)\,\bigl|a\log a - b\log b\bigr| \le C(M_0)\Bigl((1 + |\log\sigma|) D + |\Omega|\,\sigma(1 + |\log\sigma|)\Bigr).
\]
Choosing $\sigma := \min(e^{-1}, D)$ (assuming $D > 0$; the case $D = 0$ is trivial) yields~\eqref{eq:sec5-xlogx-stab}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:micro-entropy}]
Fix $T > 0$ and the domain $\Omega_x \in \{\mathbb{T}^1_L, \mathbb{T}^1\}$.

\medskip
\noindent\textbf{Part~\textup{(i)}: Convergence of one-particle entropy density, flux, and distributional balance.}
We treat both $\widehat f_1 = \bar f_1^{(M_{\mathrm{tr}})}$ and $\widehat f_1 = f_{1,\eta}$ ($\eta = \varepsilon_{\mathrm{HS}}^{\theta/12}$) simultaneously. For sufficiently small $\delta_0$, Theorem~\ref{thm:kinetic-bridge}\textup{(ii)}--\textup{(iii)} leaves a strict margin below $2\|\mu\|_{L^\infty}$, namely $0 \le F^{\varepsilon,\mathrm{per}}(t) \le \frac{3}{2}\|\mu\|_{L^\infty}$ a.e.\ for every $t \in [0, T]$. Set $M_0 := \max(1, M_{\mathrm{tr}}, 2\|\mu\|_{L^\infty})$.
\begin{itemize}
\item For $\widehat f_1 = \bar f_1^{(M_{\mathrm{tr}})} = \min(F_1, M_{\mathrm{tr}})$: since $0 \le F^{\varepsilon,\mathrm{per}} \le \frac{3}{2}\|\mu\|_{L^\infty} < M_{\mathrm{tr}}$, we have $|\bar f_1^{(M_{\mathrm{tr}})} - F^{\varepsilon,\mathrm{per}}| \le |F_1 - F^{\varepsilon,\mathrm{per}}|$ a.e., so~\eqref{eq:sec5-F1-mom} gives
\[
\sup_{t\in[0, T]} \bigl\|(1 + |v|^2)\bigl(\bar f_1^{(M_{\mathrm{tr}})}(t) - F^{\varepsilon,\mathrm{per}}(t)\bigr)\bigr\|_{L^1(\Omega_x\times\mathbb{R}^3)} \le C L\,|\log\varepsilon_{\mathrm{HS}}|\,\varepsilon_{\mathrm{HS}}^\theta.
\]
\item For $\widehat f_1 = f_{1,\eta} = \Phi_\eta *_{x_1, v} F_1$ (with periodic spatial convolution on $\Omega_x$ and $\eta = \varepsilon_{\mathrm{HS}}^{\theta/12}$): by Young's inequality and~\eqref{eq:sec5-F1-mom},
\[
\begin{aligned}
\bigl\|f_{1,\eta}(t) - \Phi_\eta * F^{\varepsilon,\mathrm{per}}(t)\bigr\|_{L^\infty(\Omega_x\times\mathbb{R}^3)}
&\le \|\Phi_\eta\|_{L^\infty}\,\|F_1(t) - F^{\varepsilon,\mathrm{per}}(t)\|_{L^1} \\
&\le C \eta^{-4} L |\log\varepsilon_{\mathrm{HS}}|\varepsilon_{\mathrm{HS}}^\theta \le C \varepsilon_{\mathrm{HS}}^{\theta/2} \to 0,
\end{aligned}
\]
so for $\varepsilon_{\mathrm{HS}}$ sufficiently small (so that $C\varepsilon_{\mathrm{HS}}^{\theta/2} \le \frac{1}{2}\|\mu\|_{L^\infty}$ and $\eta \le 1/\sqrt{3}$), we have $0 \le f_{1,\eta} \le \frac{3}{2}\|\mu\|_{L^\infty} + \frac{1}{2}\|\mu\|_{L^\infty} = 2\|\mu\|_{L^\infty} \le M_0$ automatically with zero truncation. Moreover, since $\operatorname{supp}_v \Phi_\eta \subset [-\eta, \eta]^3$ implies $|w| \le \sqrt{3}\,\eta \le 1$, we have $1 + |v|^2 \le 1 + 2|v - w|^2 + 2|w|^2 \le 4(1 + |v - w|^2)$ on the support of $\Phi_\eta$, and hence for every $t \in [0, T]$,
\begin{equation}\label{eq:sec5-feta-tri}
\begin{aligned}
\bigl\|(1+|v|^2)\bigl(f_{1,\eta}(t) - M_{U(t)}\bigr)\bigr\|_{L^1(\Omega_x\times\mathbb{R}^3)}
&\le 4\bigl\|(1+|v|^2)\bigl(F_1(t) - F^{\varepsilon,\mathrm{per}}(t)\bigr)\bigr\|_{L^1} \\
&\quad + 4\bigl\|(1+|v|^2)\bigl(F^{\varepsilon,\mathrm{per}}(t) - M_{U(t)}\bigr)\bigr\|_{L^1} \\
&\quad + \bigl\|(1+|v|^2)\bigl(\Phi_\eta * M_{U(t)} - M_{U(t)}\bigr)\bigr\|_{L^1}.
\end{aligned}
\end{equation}
The first term is $O(L|\log\varepsilon_{\mathrm{HS}}|\varepsilon_{\mathrm{HS}}^\theta)$ by~\eqref{eq:sec5-F1-mom}. Because $v \mapsto M_U(v)$ is smooth uniformly in $U$ near $\bar U$ and $\sup_{0\le t\le T}\mathrm{TV}_{\Omega_x}(U(t)) \le C_T < \infty$, the third term is at most $C(\eta\,\mathrm{TV}_{\Omega_x}(U(t)) + L\eta) \to 0$. For the middle term,~\eqref{eq:sec5-kin-to-euler} together with $\int_0^T \|(1+|v|^2) K_0(t/\varepsilon)\|_{L^1(\Omega_x\times\mathbb{R}^3)}\,dt \le C \varepsilon L \delta_0$ (and at $t = T$, $\|(1+|v|^2)K_0(T/\varepsilon)\|_{L^1} \le C L e^{-cT/\varepsilon}$) shows that for fixed $T, L$,
\[
\bigl\|(1 + |v|^2)\bigl(\widehat f_1 - M_U\bigr)\bigr\|_{L^1([0, T]\times\Omega_x\times\mathbb{R}^3)} \longrightarrow 0,
\qquad
\bigl\|(1 + |v|^2)\bigl(\widehat f_1(T) - M_{U(T)}\bigr)\bigr\|_{L^1(\Omega_x\times\mathbb{R}^3)} \longrightarrow 0.
\]
At $t = 0$, the exact same comparison against the raw datum $F_0$ (with $F_0 = M_{U_0}$ in case~\textup{(a)}, and $F_0 = M_{U_0} + g_0$ with $U_0 = \mathcal{M} F_0$ in case~\textup{(b)}) uses: in case~\textup{(a)}, Maxwellian Lipschitz continuity in $(1 + |v|^2)L^1_v$ on the small state ball and the BV translation estimate $\|(1+|v|^2)(M_{\phi_\ell * U_0} - M_{U_0})\|_{L^1(\Omega_x\times\mathbb{R}^3)} \le C\|\phi_\ell * U_0 - U_0\|_{L^1(\Omega_x)} \le C\ell\,\mathrm{TV}_{\Omega_x}(U_0) \to 0$ (and identically zero in the exact smooth case $\ell = 0$); in case~\textup{(b)}, $\|(1+|v|^2)(\phi_\ell * F_0 - F_0)\|_{L^1(\Omega_x\times\mathbb{R}^3)} \le C\|\phi_\ell * F_0 - F_0\|_{L^1(\Omega_x; H)} \le C\ell\,\mathrm{TV}_{\Omega_x}(F_0; H_{3\varrho/2}) \to 0$; together with continuity of phase-space translation in $L^1(\Omega_x\times\mathbb{R}^3; (1+|v|^2)\,dv\,dx_1)$ for the fixed initial datum $F_0$ as $\eta \to 0$. Thus
\[
\bigl\|(1 + |v|^2)\bigl(\widehat f_1(0) - F_0\bigr)\bigr\|_{L^1(\Omega_x\times\mathbb{R}^3)} \longrightarrow 0.
\]
\end{itemize}
Applying Lemma~\ref{lem:xlogx-stab} at fixed $T, L$ immediately yields~\eqref{eq:H-J-L1}, namely $(\mathcal{H}_1[\widehat f_1], \mathcal{J}_1[\widehat f_1]) \to (\eta(U), q(U))$ in $L^1([0, T] \times \Omega_x)$, together with $\mathcal{H}_1[\widehat f_1](T) \to \eta(U(T))$ and $\mathcal{H}_1[\widehat f_1](0) \to \int_{\mathbb{R}^3} F_0\log F_0\,dv = \eta(U_0) + H_0$ in $L^1(\Omega_x)$ (where the last identity holds because $U_0 = \mathcal{M} F_0$ and $\log M_{U_0}$ is a linear combination of $(1, v_1, |v|^2)$). Substituting these $L^1$ limits into the distributional pairing against any $\chi \in C^1([0, T] \times \Omega_x)$ (in particular any $\chi \in C_c^1([0, T) \times \Omega_x)$) gives
\[
\begin{aligned}
\int_{\Omega_x} \chi(0)\,\mathcal{H}_1[\widehat f_1](0)\,dx_1
&- \int_{\Omega_x} \chi(T)\,\mathcal{H}_1[\widehat f_1](T)\,dx_1
+ \int_0^T\!\!\int_{\Omega_x} \bigl(\partial_t\chi\,\mathcal{H}_1[\widehat f_1] + \partial_{x_1}\chi\,\mathcal{J}_1[\widehat f_1]\bigr)\,dx_1\,dt \\
&\longrightarrow \int_{\Omega_x} \chi(0)\bigl(\eta(U_0) + H_0\bigr)\,dx_1 - \int_{\Omega_x} \chi(T)\,\eta(U(T))\,dx_1 \\
&\qquad + \int_0^T\!\!\int_{\Omega_x} \bigl(\partial_t\chi\,\eta(U) + \partial_{x_1}\chi\,q(U)\bigr)\,dx_1\,dt \\
&= \int_{\Omega_x} \chi(0, x_1)\,H_0(x_1)\,dx_1 + \int_{[0, T]\times\Omega_x} \chi\,d\mathcal{P},
\end{aligned}
\]
proving~\eqref{eq:micro-ent-dist} and~\eqref{eq:micro-ent-init} (convergence of the distributional one-particle entropy balance against the specified $C^1$ tests with zero defect measure, without asserting a prelimit sign on that distribution).

\medskip
\noindent\textbf{Part~\textup{(ii)}: Regularized microscopic collision dissipation.}
Recall from Corollary~\ref{cor:DH-transfer} and~\cite[eqs.~(13.4) and~(13.6)]{CK2026} that with $c_* = 1/2$, the exact hard-sphere collision dissipation is $D_H(f) = \frac{1}{8}\iiint |(v-v_*)\cdot\omega|\,\Phi_0(f'f_*', ff_*)\,d\omega\,dv_*\,dv$ (using the~\cite[eq.~(13.4)]{CK2026} conventions at zeros when $\lambda = 0$). For any regularization floor $\lambda \ge 0$ and cutoff $R_{\mathrm{cut}} > 0$, recall from~\eqref{eq:reg-DH} the nonnegative regularized dissipation functional evaluated on the averaged one-particle law $\widehat f_1$ (not on the empirical binary collision process):
\begin{equation}\label{eq:sec5-DH-reg}
D_{H, R_{\mathrm{cut}}}^{(\lambda)}(f)(t, x_1) := \frac{1}{8}\iint_{|v|,|v_*| \le R_{\mathrm{cut}}}\!\int_{\mathbb{S}^2} |(v - v_*)\cdot\omega|\,\Phi_\lambda(f' f_*', f f_*)\,d\omega\,dv_*\,dv \ge 0,
\end{equation}
where $\Phi_\lambda(a, b) := (a - b)\log\frac{a + \lambda}{b + \lambda} \ge 0$ for $\lambda > 0$. Notice that for $\lambda > 0$, $\Phi_\lambda$ is smooth on $[0, M_0^2]^2$ with $|\nabla \Phi_\lambda(a, b)| \le C(M_0)/\lambda$. For any two measurable functions $g_1, g_2 : [0, T]\times\Omega_x\times\mathbb{R}^3 \to [0, M_0]$, expanding the product differences pointwise gives
\[
\bigl|\Phi_\lambda(g_1' g_{1*}', g_1 g_{1*}) - \Phi_\lambda(g_2' g_{2*}', g_2 g_{2*})\bigr| \le \frac{C(M_0)}{\lambda}\Bigl(|g_1' - g_2'| + |g_{1*}' - g_{2*}'| + |g_1 - g_2| + |g_{1*} - g_{2*}|\Bigr).
\]
Under the unit-Jacobian pre/post-collisional involution $(v, v_*, \omega) \mapsto (v', v_*', \omega)$, the cutoff region $\{|v|, |v_*| \le R_{\mathrm{cut}}\}$ maps into the enlarged region $\{|v'|, |v_*'| \le \sqrt{2}\,R_{\mathrm{cut}}\}$ (by $|v'|^2 + |v_*'|^2 = |v|^2 + |v_*|^2 \le 2 R_{\mathrm{cut}}^2$), with collision kernel $|(v' - v_*')\cdot\omega| = |(v - v_*)\cdot\omega| \le 2\sqrt{2}\,R_{\mathrm{cut}}$. For each of the four linear difference terms above, keeping the single difference variable in its full $L^1(\mathbb{R}^3)$ norm and integrating only the \emph{other} velocity variable over the ball of radius $\sqrt{2}\,R_{\mathrm{cut}}$ (whose three-dimensional volume is $O(R_{\mathrm{cut}}^3)$) times the $O(R_{\mathrm{cut}})$ kernel factor yields the $L^1$ Lipschitz estimate
\begin{equation}\label{eq:sec5-DH-lip}
\int_0^T\!\!\int_{\Omega_x} \varepsilon^{-1}\bigl|D_{H, R_{\mathrm{cut}}}^{(\lambda)}(g_1) - D_{H, R_{\mathrm{cut}}}^{(\lambda)}(g_2)\bigr|\,dx_1\,dt \le C(M_0)\,\frac{R_{\mathrm{cut}}^4}{\varepsilon\lambda}\,\bigl\|g_1 - g_2\bigr\|_{L^1([0, T]\times\Omega_x\times\mathbb{R}^3)}.
\end{equation}
For fixed $T > 0$ and fixed domain $\Omega_x$, we establish convergence in two complementary regimes:
\begin{enumerate}
\item \emph{Explicit scaling window~\eqref{eq:param-window-large}--\eqref{eq:param-window-unit} (for $\bar f_1^{(M_{\mathrm{tr}})}$ under $F_0^{\mathrm{tr}} \ge c_0 e^{-C_0|v - \bar u e_1|^2}$ a.e., including all of case~\textup{(a)}):} By~\eqref{eq:sec4-gauss-unshifted} of Lemma~\ref{lem:gauss-lower}, with the intermediate unshifted exponent $q' := \frac{3}{4}q \in (\frac{q}{2}, q)$ we have $c_1 e^{-C_1|v|^2} \le F^{\varepsilon,\mathrm{per}}(t, x_1, v) \le C_2' e^{-q'|v|^2}$ for every $t \in [0, T]$ and a.e.\ $(x_1, v)$, uniformly in $\varepsilon, \ell, L, T$ (valid for arbitrary $\bar u \in \mathbb{R}$). Set explicitly
\[
R_{\mathrm{cut}} := \sqrt{\frac{4}{q'}|\log\varepsilon|}, \qquad \lambda := \varepsilon^{\frac{8 C_1}{q'} + 2}.
\]
We bound the three parts of $\varepsilon^{-1}|D_{H, R_{\mathrm{cut}}}^{(\lambda)}(\bar f_1^{(M_{\mathrm{tr}})}) - D_H(F^{\varepsilon,\mathrm{per}})|$:
\begin{itemize}
\item \emph{Velocity tail:} On $\{|v| > R_{\mathrm{cut}}\} \cup \{|v_*| > R_{\mathrm{cut}}\}$, by energy conservation $|v'|^2 + |v_*'|^2 = |v|^2 + |v_*|^2$ and~\eqref{eq:sec4-gauss-unshifted}, we have $0 \le \Phi_0(F' F_*', F F_*) \le C(1 + |v|^2 + |v_*|^2) e^{-q'(|v|^2 + |v_*|^2)}$, hence
\[
\int_0^T\!\!\int_{\Omega_x} \varepsilon^{-1}\bigl(D_H(F^{\varepsilon,\mathrm{per}}) - D_{H, R_{\mathrm{cut}}}^{(0)}(F^{\varepsilon,\mathrm{per}})\bigr)\,dx_1\,dt \le C T L\,\varepsilon^{-1} e^{-\frac{q'}{2} R_{\mathrm{cut}}^2} = C T L\,\varepsilon \longrightarrow 0.
\]
\item \emph{Floor removal:} On $|v|, |v_*| \le R_{\mathrm{cut}}$, by energy conservation $|v'|^2 + |v_*'|^2 = |v|^2 + |v_*|^2 \le 2 R_{\mathrm{cut}}^2$ and~\eqref{eq:sec4-gauss-unshifted}, both $F' F_*'$ and $F F_*$ are bounded below by $c_1^2 e^{-2 C_1 R_{\mathrm{cut}}^2} = c_1^2 \varepsilon^{8 C_1 / q'}$, so $|\log\frac{a}{b} - \log\frac{a+\lambda}{b+\lambda}| \le \lambda/\min(a,b) \le c_1^{-2}\varepsilon^2$. Moreover, by~\eqref{eq:sec4-gauss-unshifted} and energy conservation, $|F' F_*' - F F_*| \le 2(C_2')^2 e^{-q'(|v|^2 + |v_*|^2)}$, so the weighted Gaussian majorant $\iiint_{\mathbb{R}^3\times\mathbb{R}^3\times\mathbb{S}^2} |(v - v_*)\cdot\omega|\,|F' F_*' - F F_*|\,d\omega\,dv_*\,dv \le C(\bar U, q)$ is bounded uniformly in $R_{\mathrm{cut}}$ and $\varepsilon$. Multiplying by $\varepsilon^{-1} \cdot c_1^{-2}\varepsilon^2$ gives
\[
\int_0^T\!\!\int_{\Omega_x} \varepsilon^{-1}\bigl(D_{H, R_{\mathrm{cut}}}^{(0)}(F^{\varepsilon,\mathrm{per}}) - D_{H, R_{\mathrm{cut}}}^{(\lambda)}(F^{\varepsilon,\mathrm{per}})\bigr)\,dx_1\,dt \le C T L\,\varepsilon^{-1} \cdot \varepsilon^2 = C T L\,\varepsilon \longrightarrow 0.
\]
\item \emph{Particle-to-Boltzmann comparison:} Applying~\eqref{eq:sec5-DH-lip} to $g_1 = \bar f_1^{(M_{\mathrm{tr}})}$ and $g_2 = F^{\varepsilon,\mathrm{per}}$ with~\eqref{eq:sec5-excl} at $s = 1$ (which gives $\|F_1(t) - F^{\varepsilon,\mathrm{per}}(t)\|_{L^1(\Omega_x\times\mathbb{R}^3)} \le C L \varepsilon_{\mathrm{HS}}^\theta$ with no logarithmic factor) yields
\[
\int_0^T\!\!\int_{\Omega_x} \varepsilon^{-1}\bigl|D_{H, R_{\mathrm{cut}}}^{(\lambda)}(\bar f_1^{(M_{\mathrm{tr}})}) - D_{H, R_{\mathrm{cut}}}^{(\lambda)}(F^{\varepsilon,\mathrm{per}})\bigr|\,dx_1\,dt \le C T L^2 |\log\varepsilon|^2\,\varepsilon^{-(\frac{8 C_1}{q'} + 3)}\,\varepsilon_{\mathrm{HS}}^\theta \longrightarrow 0,
\]
which vanishes \emph{automatically} inside the exact scaling windows~\eqref{eq:param-window-large}--\eqref{eq:param-window-unit} because $\varepsilon^{-1} \ll (\log|\log\varepsilon_{\mathrm{HS}}|)^{1/2}$ implies every polynomial power $\varepsilon^{-P}$ is dominated by $\varepsilon_{\mathrm{HS}}^{-\theta/2}$.
\end{itemize}
\item \emph{General nonnegative data (possibly with zeros) and untruncated $f_{1,\tilde\eta}$:} For fixed $(T, L, F_0)$ and any given $(\varepsilon, \ell)$, because $0 \le \Phi_\lambda(F'F_*', FF_*)\mathbf{1}_{|v|,|v_*|\le R_{\mathrm{cut}}} \uparrow \Phi_0(F'F_*', FF_*)$ monotonically as $\lambda \downarrow 0$ and $R_{\mathrm{cut}} \uparrow \infty$ (with total dissipation finite by~\cite[Lemma~13.2]{CK2026} and Corollary~\ref{cor:DH-transfer}), the monotone convergence theorem gives scales $\lambda = \lambda(\varepsilon, \ell, F_0, T, L) \in (0, \varepsilon]$ and $R_{\mathrm{cut}} = R_{\mathrm{cut}}(\varepsilon, \ell, F_0, T, L) \ge \varepsilon^{-1}$ (guaranteeing $\lambda \downarrow 0$ and $R_{\mathrm{cut}} \uparrow \infty$ as $\varepsilon \to 0$) such that
\[
\int_0^T\!\!\int_{\Omega_x} \varepsilon^{-1}\bigl|D_H(F^{\varepsilon,\mathrm{per}}) - D_{H, R_{\mathrm{cut}}}^{(\lambda)}(F^{\varepsilon,\mathrm{per}})\bigr|\,dx_1\,dt \le \varepsilon.
\]
Next, by continuity of phase-space translation in $L^1([0, T]\times\Omega_x\times\mathbb{R}^3)$, there exists $\tilde\eta_0 = \tilde\eta_0(\varepsilon, \ell, F_0, T, L) \in (0, 1/\sqrt{3}]$ (separate from the fixed schedule $\eta = \varepsilon_{\mathrm{HS}}^{\theta/12}$ used in Part~\textup{(i)}) such that setting $\tilde\eta := \min(\varepsilon, \tilde\eta_0)$ (so $\tilde\eta \downarrow 0$ with $\varepsilon$),~\eqref{eq:sec5-DH-lip} bounds the mollification error
\[
\int_0^T\!\!\int_{\Omega_x} \varepsilon^{-1}\bigl|D_{H, R_{\mathrm{cut}}}^{(\lambda)}(\Phi_{\tilde\eta} * F^{\varepsilon,\mathrm{per}}) - D_{H, R_{\mathrm{cut}}}^{(\lambda)}(F^{\varepsilon,\mathrm{per}})\bigr|\,dx_1\,dt \le \varepsilon.
\]
Finally, taking $\varepsilon_{\mathrm{HS}}$ sufficiently small relative to $(\varepsilon, \ell, \lambda, R_{\mathrm{cut}}, \tilde\eta, F_0, T, L)$ inside~\eqref{eq:param-window-large}--\eqref{eq:param-window-unit} so that $(C L \varepsilon_{\mathrm{HS}}^\theta)^{1/4} \le \tilde\eta$ (ensuring $\|f_{1,\tilde\eta}\|_{L^\infty} \le 2\|\mu\|_{L^\infty}$) and $C(M_0) C' T L^2 R_{\mathrm{cut}}^4 (\varepsilon\lambda)^{-1}\varepsilon_{\mathrm{HS}}^\theta \le \varepsilon$ (absorbing the constant $C'$ from $\|F_1 - F^{\varepsilon,\mathrm{per}}\|_{L^1} \le C' L\varepsilon_{\mathrm{HS}}^\theta$),~\eqref{eq:sec5-DH-lip} yields
\[
\int_0^T\!\!\int_{\Omega_x} \varepsilon^{-1}\bigl|D_{H, R_{\mathrm{cut}}}^{(\lambda)}(f_{1,\tilde\eta}) - D_H(F^{\varepsilon,\mathrm{per}})\bigr|\,dx_1\,dt \le 3\varepsilon \longrightarrow 0
\]
(and the exact same holds for $\bar f_1^{(M_{\mathrm{tr}})}$ without the $\tilde\eta$ step).
\end{enumerate}
In both regimes (at fixed $T, L$), combining this $L^1$ convergence with Corollary~\ref{cor:DH-transfer} and~\cite[Theorem~2.3(i), Theorem~17.4, and Corollary~19.7]{CK2026} gives weak convergence of the nonnegative measures $\varepsilon^{-1} D_{H, R_{\mathrm{cut}}}^{(\lambda)}(\widehat f_1)\,dx_1\,dt \rightharpoonup H_0(x_1)\,dx_1\,\delta_0(dt) + \mathcal{P}$ against all $\chi \in C([0, T] \times \Omega_x)$ (including $\chi \equiv 1$, ruling out any hidden defect measure).

\medskip
\noindent\textbf{Part~\textup{(iii)}: Exact Rankine--Hugoniot law (with cubic leading behavior), shock onset, and microscopic Lagrangian mass paths.}
The characterization~\eqref{eq:rh-cubic} of $\mathcal{P}$ (carried by the shock set, which is countable on a.e.\ time slice $t \in [0, T]$) and the vanishing of entropy production on contact discontinuities and diffuse derivatives follow directly from~\cite[Theorem~2.3(ii) and Theorem~18.2]{CK2026} once the limiting measure is identified as $H_0\delta_0 + \mathcal{P}$ in Parts~\textup{(i)}--\textup{(ii)}. Likewise, for the smooth compressive constant-temperature initial Maxwellians $U_0^{a,r_{\mathrm{phys}}} = (\bar\rho, \bar\rho v_{a,r_{\mathrm{phys}}}, \frac{3}{2}\bar\rho\bar\theta + \frac{1}{2}\bar\rho v_{a,r_{\mathrm{phys}}}^2)^{\mathsf{T}}$ of~\cite[eq.~(20.1), Theorem~20.1, and Corollary~20.2]{CK2026} (in the rest frame $\bar u = 0$, with half-length $L_0$, amplitude $0 < a < a_0$ shrunk to fit our small-BV radius, physical smoothing length $0 < r_{\mathrm{phys}} < L_0/4$, effective gradient scale $r_{\mathrm{eff}} := \min(1, r_{\mathrm{phys}}/C_\psi)$ so $\|\partial_x U_0^{a,r_{\mathrm{phys}}}\|_\infty \le r_{\mathrm{eff}}^{-1}\mathrm{TV}_x(U_0^{a,r_{\mathrm{phys}}})$, support $[-L_0-r_{\mathrm{phys}}, L_0+r_{\mathrm{phys}}] \subset [-\frac{5}{4}L_0, \frac{5}{4}L_0]$, observation horizon $C_0 r_{\mathrm{phys}}/a \le T < L_0/(2\Lambda_{\mathrm{Eu}})$ embedded in a fixed large periodic box $\mathbb{T}^3_L$ with $L \ge C_*(T + \frac{5}{4}L_0 + 1)$, using the exact unmollified trace $\ell = 0$), \cite[Theorem~20.1, eqs.~(20.2)--(20.4), and Corollary~20.2]{CK2026} yield the exact integral onset bounds $\mathcal{P}([0, t]\times\Omega_x) = 0$ for all $0 \le t \le c_1 r_{\mathrm{phys}}/a$, $|\mathcal{P}([s, t]\times\Omega_x) - (t - s)J(a)| \le C a^2 r_{\mathrm{phys}}$ for $0 \le s \le t \le T$ (with $J(a) := 2 j_0 d(R)$ as in~\cite[eq.~(18.24)]{CK2026}), and $\mathcal{P}([T/2, T]\times\Omega_x) \ge c_2 T a^3 > 0$, with onset time $\inf\{t > 0 : \mathcal{P}([0, t]\times\Omega_x) > 0\} \in [c_1 r_{\mathrm{phys}}/a, C_0 r_{\mathrm{phys}}/a]$ (the upper bound following directly by applying~\cite[eq.~(20.4)]{CK2026} at $T = C_0 r_{\mathrm{phys}}/a$, and no time slice is charged).

For the Eulerian-to-Lagrangian pure-jump law on $(0, T)$, on the whole line (and hence on $(-L/2, L/2)$ in the large-box setting) this is~\cite[Theorem~2.3(iv) and Theorem~21.1, eq.~(21.2)]{CK2026}. In the unit-torus setting $\Omega_x = \mathbb{T}^1$, lift $U_{\mathrm{per}}$ $1$-periodically to $[0, T] \times \mathbb{R}$ and construct its global Lipschitz mass potential $Y_{\mathrm{per}}$ as in~\cite[eq.~(21.1)]{CK2026} ($Y_{\mathrm{per},x_1} = \rho_{\mathrm{per}}$, $Y_{\mathrm{per},t} = -m_{\mathrm{per}}$, $Y_{\mathrm{per}}(0, 0) = 0$). For each integer $k \in \mathbb{Z}$, on the translated agreement strip $[0, T] \times (k - 1, k + 2)$ where $U_{\mathrm{per}}(t, x_1) = U^{(M)}(t, x_1 - k)$ by Theorem~\ref{thm:unit-gluing}\textup{(ii)}, $Y_{\mathrm{per}}(t, x_1)$ and the shifted whole-line potential $Y^{(M)}(t, x_1 - k)$ have identical partial derivatives and hence differ by a constant $c_k \in \mathbb{R}$. Shifting the exceptional null set of mass labels for $Y^{(M)}$ by $c_k$ and taking the countable union over $k \in \mathbb{Z}$ leaves a single null set outside which every open time interval of a mass path $X_{\mathrm{per}}(\cdot, y)$ lying in $(k - 1, k + 2)$ inherits the exact pure-jump derivative identity~\cite[eq.~(21.2)]{CK2026}; since these open strips cover $\mathbb{R}$, the pure-jump law holds on $(0, T)$ for a.e.\ $y \in \mathbb{R}$.

Finally, extending the whole-line kinetic mass-interval recovery of~\cite[Theorem~21.2]{CK2026} to the hard-sphere one-particle correlation observable, we prove the microscopic Lagrangian mass-path entropy convergence in the \emph{fixed large periodic box $\mathbb{T}^3_L$ in the rest frame $\bar u = 0$} (where $U(t, x_1) = \bar U$ and hence $m(t, x_1) = 0$ on a neighborhood of the cut $x_1 = \pm L/2$ for all $t \in [0, T]$). Define the Euler mass coordinate on $K_{T,L} := [0, T] \times [-L/2, L/2]$ directly via the cut primitive
\[
Y(t, x_1) := -\int_{-L/2}^0 \rho_0(z)\,dz + \int_{-L/2}^{x_1} \rho(t, z)\,dz,
\]
which by $\partial_t\rho + \partial_{x_1} m = 0$ and $m \equiv 0$ near $-L/2$ satisfies $Y_{x_1} = \rho$, $Y_t = -m$, and $Y(0, 0) = 0$, and therefore coincides on $K_{T,L}$ with the Lipschitz mass potential of~\cite[Theorem~2.3(iv) and Theorem~21.1, eq.~(21.1)]{CK2026} (with spatial inverse $X(t, \cdot) = Y(t, \cdot)^{-1}$). Define the corresponding microscopic one-particle cut primitive
\[
Y_1(t, x_1) := -\int_{-L/2}^0 \rho_1(0, z)\,dz + \int_{-L/2}^{x_1} \rho_1(t, z)\,dz, \qquad \rho_1(t, x_1) := \int_{\mathbb{R}^3} F_1(t, x_1, v)\,dv.
\]
By~\eqref{eq:sec5-F1-mom} and~\eqref{eq:sec5-kin-to-euler},
\[
\delta_Y := \sup_{(t, x_1)\in K_{T,L}} \bigl|Y_1(t, x_1) - Y(t, x_1)\bigr| \le 2\sup_{t\in[0,T]} \|\rho_1(t) - \rho(t)\|_{L^1(-L/2, L/2)} \longrightarrow 0.
\]
Fix any mass-label interval $I = [a, b] \subset (Y(0, -L/2), Y(0, L/2))$ compactly inside the box's mass range, write $\Omega_1(I) := \{(t, x_1) \in K_{T,L} : Y_1(t, x_1) \in I\}$, and note that since $F_0 = \mu$ and $U = \bar U$ on a neighborhood of $\pm L/2$, the limiting measure $\mu_{\mathrm{lim}} := H_0(x_1)\,dx_1\,\delta_0(dt) + \mathcal{P}$ assigns zero mass to the cut boundary $[0, T] \times \{\pm L/2\}$; hence $\widetilde{\mathcal{P}}_{\mathrm{mic}} := \varepsilon^{-1} D_{H, R_{\mathrm{cut}}}^{(\lambda)}(\widehat f_1)\,dx_1\,dt \rightharpoonup \mu_{\mathrm{lim}}$ weakly on the compact metric space $K_{T,L}$ as well.

Because $(t, x_1) \mapsto Y(t, x_1)$ is jointly Lipschitz continuous on $K_{T,L}$, for any $a' < b'$ the set $U_{\mathrm{open}}(a', b') := \{a' < Y < b'\}$ is relatively open in $K_{T,L}$ and $C_{\mathrm{closed}}(a', b') := \{a' \le Y \le b'\}$ is relatively closed in $K_{T,L}$. Their difference $\{Y \in \{a', b'\}\}$ has $\mu_{\mathrm{lim}}$-measure zero: at $t = 0$, $Y(0, \cdot)$ is strictly increasing ($\rho_0 \ge \bar\rho/2 > 0$), so $\{x_1 : Y(0, x_1) = a'\}$ contains at most one point; on $(0, T]$,~\cite[Theorem~2.3(iv) and Theorem~21.1, eq.~(21.4)]{CK2026} (valid for all $0 \le s_1 \le s_2 \le T$ and all Borel mass sets) give $\mathcal{P}(\{Y = a'\}) = \int_{\{a'\}}(s_L(T, y) - s_L(0, y))\,dy = 0$. Moreover, changing variables $y = Y(0, x_1)$ ($dy = \rho_0(x_1)\,dx_1$) at $t = 0$ and applying~\cite[Theorem~2.3(iv) and eq.~(21.4)]{CK2026} on $(0, T]$ gives
\[
\mu_{\mathrm{lim}}\bigl(U_{\mathrm{open}}(a', b')\bigr) = \mu_{\mathrm{lim}}\bigl(C_{\mathrm{closed}}(a', b')\bigr) = \int_{a'}^{b'} \left(\frac{H_0(X(0, y))}{\rho_0(X(0, y))} + s_L(T, y) - s_L(0, y)\right)dy.
\]
If $a < b$, then for any $\eta' > 0$ small enough that $[a - \eta', b + \eta'] \subset (Y(0, -L/2), Y(0, L/2))$ and $a + \eta' < b - \eta'$, once $\delta_Y < \eta'$ we have $U_{\mathrm{open}}(a + \eta', b - \eta') \subset \Omega_1(I) \subset C_{\mathrm{closed}}(a - \eta', b + \eta')$, and applying the Portmanteau theorem to $\widetilde{\mathcal{P}}_{\mathrm{mic}} \rightharpoonup \mu_{\mathrm{lim}}$ on $K_{T,L}$ and letting $\eta' \downarrow 0$ yields~\eqref{eq:sec5-lagrangian} (while if $I = \{a\}$ is a singleton, nonnegativity and the outer bound $\Omega_1(\{a\}) \subset C_{\mathrm{closed}}(a - \eta', a + \eta')$ immediately give $\widetilde{\mathcal{P}}_{\mathrm{mic}}(\Omega_1(\{a\})) \to 0$, matching the zero integral on the right-hand side of~\eqref{eq:sec5-lagrangian}):
\begin{equation}\label{eq:sec5-lagrangian}
\begin{aligned}
\iint_{\{(t, x_1)\in K_{T,L} : Y_1(t, x_1) \in I\}} &\varepsilon^{-1} D_{H, R_{\mathrm{cut}}}^{(\lambda)}(\widehat f_1)(t, x_1)\,dx_1\,dt \\
&\longrightarrow \int_I \left(\frac{H_0(X(0, y))}{\rho_0(X(0, y))} + s_L(T, y) - s_L(0, y)\right)dy,
\end{aligned}
\end{equation}
where by~\cite[Theorem~2.3(iv) and Theorem~21.1]{CK2026}, for a.e.\ mass label $y$, $s_L(\cdot, y)$ is a nondecreasing pure-jump function whose jumps equal the exact Rankine--Hugoniot shock entropy increments $d(R(\tau, X(\tau, y)))$ at the countable set of shock-crossing times $\tau \in \mathcal{T}_y$. This completes the proof of Theorem~\ref{thm:micro-entropy}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{25}

\bibitem{BB2005}
Stefano Bianchini and Alberto Bressan, \emph{Vanishing viscosity solutions of
  nonlinear hyperbolic systems}, Ann. of Math. (2) \textbf{161} (2005), no.~1,
  223--342; \href{https://doi.org/10.4007/annals.2005.161.223}{doi:10.4007/annals.2005.161.223}

\bibitem{BGSR2016}
Thierry Bodineau, Isabelle Gallagher, and Laure Saint-Raymond, \emph{The
  {B}rownian motion as the limit of a deterministic system of hard-spheres},
  Invent. Math. \textbf{203} (2016), no.~2, 493--553;
  \href{https://doi.org/10.1007/s00222-015-0593-9}{doi:10.1007/s00222-015-0593-9}

\bibitem{BGSRS2023}
Thierry Bodineau, Isabelle Gallagher, Laure Saint-Raymond, and Sergio
  Simonella, \emph{Dynamics of dilute gases: a statistical approach},
  Proceedings of the International Congress of Mathematicians 2022, Vol.~2
  (Plenary Lectures), EMS Press, Berlin, 2023, pp.~750--795;
  \href{https://doi.org/10.4171/ICM2022/130}{doi:10.4171/ICM2022/130}

\bibitem{Boltzmann1872}
Ludwig Boltzmann, \emph{Weitere {S}tudien \"uber das {W}\"armegleichgewicht
  unter {G}asmolek\"ulen}, Sitzungsber. Akad. Wiss. Wien \textbf{66} (1872),
  275--370.

\bibitem{Caflisch1980}
Russel~E. Caflisch, \emph{The fluid dynamic limit of the nonlinear {B}oltzmann
  equation}, Comm. Pure Appl. Math. \textbf{33} (1980), no.~5, 651--666;
  \href{https://doi.org/10.1002/cpa.3160330506}{doi:10.1002/cpa.3160330506}

\bibitem{Carleman1957}
Torsten Carleman, \emph{Probl\`emes math\'ematiques dans la th\'eorie
  cin\'etique des gaz}, Publications Scientifiques de l'Institut
  Mittag-Leffler, vol.~2, Almqvist \& Wiksells, Uppsala, 1957.

\bibitem{CK2026}
Hongxu Chen and Chanwoo Kim, \emph{Gas dynamics from the {B}oltzmann equation},
  Preprint, 2026, \href{https://arxiv.org/abs/2612.37304v1}{arXiv:2612.37304v1}

\bibitem{DHM2024}
Yu~Deng, Zaher Hani, and Xiao Ma, \emph{Long time derivation of the {B}oltzmann
  equation from hard sphere dynamics}, Preprint, 2024,
  \href{https://arxiv.org/abs/2408.07818}{arXiv:2408.07818}

\bibitem{DHM2025}
Yu~Deng, Zaher Hani, and Xiao Ma, \emph{Hilbert's sixth problem: Derivation of
  fluid equations via {B}oltzmann's kinetic theory}, Preprint, 2025,
  \href{https://arxiv.org/abs/2503.01800}{arXiv:2503.01800}

\bibitem{Gallagher2019}
Isabelle Gallagher, \emph{From {N}ewton to {N}avier--{S}tokes, or how to
  connect fluid mechanics equations from microscopic to macroscopic scales},
  Bull. Amer. Math. Soc. (N.S.) \textbf{56} (2019), no.~1, 65--85;
  \href{https://doi.org/10.1090/bull/1650}{doi:10.1090/bull/1650}

\bibitem{GSRT2014}
Isabelle Gallagher, Laure Saint-Raymond, and Benjamin Texier, \emph{From
  {N}ewton to {B}oltzmann: Hard spheres and short-range potentials}, Zurich
  Lectures in Advanced Mathematics, vol.~18, European Mathematical Society,
  Z\"urich, 2014; \href{https://doi.org/10.4171/129}{doi:10.4171/129}

\bibitem{Glimm1965}
James Glimm, \emph{Solutions in the large for nonlinear hyperbolic systems of
  equations}, Comm. Pure Appl. Math. \textbf{18} (1965), no.~4, 697--715;
  \href{https://doi.org/10.1002/cpa.3160180408}{doi:10.1002/cpa.3160180408}

\bibitem{Golse2005}
Fran\c{c}ois Golse, \emph{The {B}oltzmann equation and its hydrodynamic
  limits}, Handbook of Differential Equations: Evolutionary Equations, vol.~2,
  Elsevier/North-Holland, Amsterdam, 2005, pp.~159--301;
  \href{https://doi.org/10.1016/S1874-5717(06)80006-X}{doi:10.1016/S1874-5717(06)80006-X}

\bibitem{Grad1958}
Harold Grad, \emph{Principles of the kinetic theory of gases}, Handbuch der
  Physik, vol.~12, Springer, Berlin, 1958, pp.~205--294;
  \href{https://doi.org/10.1007/978-3-642-45892-7_3}{doi:10.1007/978-3-642-45892-7\_3}

\bibitem{GJJ2009}
Yan Guo, Juhi Jang, and Ning Jiang, \emph{Local {H}ilbert expansion for the
  {B}oltzmann equation}, Kinet. Relat. Models \textbf{2} (2009), no.~1,
  205--214; \href{https://doi.org/10.3934/krm.2009.2.205}{doi:10.3934/krm.2009.2.205}

\bibitem{Hilbert1902}
David Hilbert, \emph{Mathematische {P}robleme}, Nachr. Kgl. Ges. Wiss.
  G\"ottingen (1900), 253--297; English translation by M.~W. Newson,
  \emph{Mathematical problems}, Bull. Amer. Math. Soc. \textbf{8} (1902),
  no.~10, 437--479;
  \href{https://doi.org/10.1090/S0002-9904-1902-00923-3}{doi:10.1090/S0002-9904-1902-00923-3}

\bibitem{Lanford1975}
Oscar~E. Lanford, III, \emph{Time evolution of large classical systems},
  Dynamical Systems, Theory and Applications (J.~Moser, ed.), Lecture Notes in
  Physics, vol.~38, Springer, Berlin, 1975, pp.~1--111;
  \href{https://doi.org/10.1007/3-540-07171-7_1}{doi:10.1007/3-540-07171-7\_1}

\bibitem{Nishida1978}
Takaaki Nishida, \emph{Fluid dynamical limit of the nonlinear {B}oltzmann
  equation to the level of the compressible {E}uler equation}, Comm. Math.
  Phys. \textbf{61} (1978), no.~2, 119--148;
  \href{https://doi.org/10.1007/BF01609490}{doi:10.1007/BF01609490}

\bibitem{PS2017}
Mario Pulvirenti and Sergio Simonella, \emph{The {B}oltzmann--{G}rad limit of
  a hard sphere system: analysis of the correlation error}, Invent. Math.
  \textbf{207} (2017), no.~3, 1135--1237;
  \href{https://doi.org/10.1007/s00222-016-0682-4}{doi:10.1007/s00222-016-0682-4}

\bibitem{SR2009}
Laure Saint-Raymond, \emph{Hydrodynamic limits of the {B}oltzmann equation},
  Lecture Notes in Mathematics, vol.~1971, Springer, Berlin, 2009;
  \href{https://doi.org/10.1007/978-3-540-92847-8}{doi:10.1007/978-3-540-92847-8}

\bibitem{Villani2002}
C\'edric Villani, \emph{Limites hydrodynamiques de l'\'equation de
  {B}oltzmann (d'apr\`es {C}.~{B}ardos, {F}.~{G}olse, {C}.~{D}.~{L}evermore,
  {P}.-{L}.~{L}ions, {N}.~{M}asmoudi, {L}.~{S}aint-{R}aymond)}, S\'eminaire
  Bourbaki, Vol.~2000/2001, Exp.~893, Ast\'erisque \textbf{282} (2002),
  365--405.

\bibitem{Yu2005}
Shih-Hsien Yu, \emph{Hydrodynamic limits with shock waves of the {B}oltzmann
  equation}, Comm. Pure Appl. Math. \textbf{58} (2005), no.~3, 409--443;
  \href{https://doi.org/10.1002/cpa.20027}{doi:10.1002/cpa.20027}

\end{thebibliography}
\end{document}